\documentclass[11pt]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,enumitem,tabularx,graphicx}
\usepackage{tikz}
\usepackage{placeins}

\usepackage[hidelinks]{hyperref}
\usepackage[capitalise]{cleveref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\Law}{\mathrm{Law}}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\MI}{\mathrm{MI}}
\newcommand{\Lin}{\mathrm{Lin}}
\newcommand{\tri}{\mathrm{tri}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\1}{\mathbf 1}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Sst}{\mathbb{S}}
\newcommand{\Y}{\mathcal{Y}}
\newcommand{\PY}{P_Y}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\fj}{\mathfrak{j}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cD}{\mathcal{D}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\bI}{\mathbf{I}}
\newcommand{\bX}{\mathbf{X}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fr}{\mathfrak{r}}
\newcommand{\bomega}{\bar\omega}
\newcommand{\bpi}{\bar\pi}
\newcommand{\ftil}{\tilde f}
\newcommand{\aY}{a^{Y}}
\newcommand{\bY}{b^{Y}}
\newcommand{\sY}{\sigma^{Y}}
\newcommand{\gbar}{\bar\gamma}
\title{A convergent Markov chain approximation for calibrated local-stochastic volatility models}

\author{Peter K.~Friz\thanks{Institut f\"ur Mathematik, Technische Universit\"at Berlin, Germany.
Email: \texttt{friz@math.tu-berlin.de}. PKF acknowledges funding by the Deutsche
Forschungsgemeinschaft (DFG, German Research Foundation) --- CRC/TRR 388
``Rough Analysis, Stochastic Dynamics and Related Fields'' --- Project ID
516748464.}
\and
Christoph Reisinger\thanks{Mathematical Institute and Oxford-Man Institute of Quantitative Finance,
University of Oxford, United Kingdom. Email: \texttt{christoph.reisinger@maths.ox.ac.uk}. Both authors
are supported by the German Science Foundation (DFG) Berlin--Oxford IRTG 2544,
``Stochastic Analysis in Interaction'' --- Project ID 410208580.}}

\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We propose a numerical scheme for the calibration of local-stochastic volatility (LSV) models in which
the stochastic volatility is a bounded, strictly positive function of a scalar diffusion factor, and prove
that it converges. This in particular implies existence of a weak solution;
a contemporaneous independent preprint \cite{Duf26} proves weak existence by a different Galerkin method
under partly more general coefficient assumptions.
The scheme is the forward equation of a nonlinear continuous-time Markov chain for the joint law of spot and factor
on a lattice, a system of ordinary differential equations.
It has the following properties:
its solution is a probability law at every mesh;
the spot marginal solves a linear chain which approximates
Dupire's local volatility model; and, for every correlation $|\rho|<1$ between the spot and the factor and for every initial law with finite
second moments of the log-spot and of the factor, including deterministic starting points,
the chains converge in law along subsequences, and the corresponding leverage functions converge in $L^1_{loc}$,
to a calibrated LSV model.
No condition on the range of the volatility function is required.
The proof relies on an inequality for the relative entropy of the joint law with respect to the product of the
Dupire marginal and the stationary law of the factor, in which the term that forces range conditions
in energy estimates cancels exactly.
In numerical tests the leverage function converges with second order in the mesh width, also for a large vol-of-vol,
and at equal computing time it is more accurate than that of a standard particle method by one to two orders of magnitude for typical examples.


\end{abstract}

\section{Introduction}\label{sec:intro}

We study the calibration of the local-stochastic volatility (LSV) model, which leads to the singular
McKean--Vlasov equation
\begin{align}
\label{eq:LSVspot}
\dd S_t&=\sigma_{\rm Dup}(t,S_t)\,\frac{f(Y_t)}{\sqrt{\E[f^2(Y_t)\mid S_t]}}\,S_t\dd W_t, \\
\dd Y_t&=b(Y_t)\dd t+\xi(Y_t)\dd B_t,\qquad \dd\langle W,B\rangle_t=\rho\dd t,
\label{eq:LSVfactor}
\end{align}
where $(W,B)$ is a two-dimensional Brownian motion with correlation $\rho$, $f$, $b$, $\xi$, and Dupire's local volatility $\sigma_{\rm Dup}$ are given functions with certain regularity and non-degeneracy conditions, all to be specified in detail later
(see \cref{sec:mainresult}).
Here $S$ is the price of an underlying financial asset in a market with zero interest rates and no dividends, and $Y$ is a stochastic volatility factor.
We construct a Markov chain approximation of \eqref{eq:LSVspot}, \eqref{eq:LSVfactor} which can be computed by standard solvers for
ordinary differential equations, and prove that it converges, along subsequences, to a solution. 
This shows in particular existence of a (weak) solution
for continuous-factor calibrated LSV models, which had remained open until the contemporaneous works \cite{Duf26} and the present paper.

\subsection{The calibration problem}\label{sec:problem}

Given a sufficiently regular arbitrage-free price surface of call options on an asset with price process
$\bar{S}$, Dupire's formula \cite{Dup94} produces a function $\sigma_{\rm Dup}$ of time and spot such that the local volatility model
\begin{equation}\label{eq:LVspot}
\dd\bar S_t=\sigma_{\rm Dup}(t,\bar S_t)\,\bar S_t\dd\bar W_t
\end{equation}
for a standard Brownian motion $\bar W$ reproduces exactly the corresponding prices under risk-neutral valuation.

The local-stochastic volatility model \emph{a priori}
replaces $\sigma_{\rm Dup}$ in \eqref{eq:LVspot} by $\ell(t,S_t)f(Y_t)$, where $f$ is a chosen function of a
stochastic volatility factor $Y$ and
$\ell$ is a \emph{leverage function} that is to be determined by calibration.
Introduced in \cite{JHW99} and later in a PDE formulation in \cite{L02}, it has become widespread in equity and foreign exchange markets.
The stochastic factor allows for a more realistic joint dynamics between spot and volatility moves, while the freedom to choose $\ell$ enables calibration to the whole call price surface.

Given a local volatility that is consistent with market prices, the calibration problem for the LSV model reduces to equality of the one-dimensional marginals $\Law(S_t)$ and $\Law(\bar S_t)$ for $t\ge0$.
By Gyöngy's mimicking theorem \cite{Gyo86}, in the form of Brunick and Shreve \cite{BS13}, an Itô process $\dd S_t=\mathsf v_t\dd W_t+\mathsf b_t\dd t$ (with suitably integrable adapted $\mathsf v,\mathsf b$) has the same one-dimensional marginals as $\bar S$, with $S_0\sim\bar S_0$, as soon as $\E[\mathsf v_t^2\mid S_t]=\sigma_{\rm Dup}^2(t,S_t)S_t^2$ and $\E[\mathsf b_t\mid S_t]=0$ for a.e.\ $t$, and \eqref{eq:LVspot} is well posed. With $g:=f^2$ and a Borel function $\eta^S$ such that $\eta^S(t,S_t)=\E[g(Y_t)\mid S_t]$, the matching of the conditional variance requires $\ell=\sigma_{\rm Dup}/\sqrt{\eta^S}$ (for positive leverage), and the calibrated model is the system \eqref{eq:LSVspot}.

The coefficients depend on the \emph{conditional} law of $Y_t$ given $S_t$, so \eqref{eq:LSVspot} is nonlinear in the sense of McKean--Vlasov, and the dependence is singular: joint laws may converge weakly while the conditional expectations do not converge.
This is the central difficulty behind practical and theoretical questions on \eqref{eq:LSVspot}:
how to compute the embedded leverage function $\ell$ and whether \eqref{eq:LSVspot} has a solution
in the first place.
Neither of these is answered by the standard theory of McKean--Vlasov equations and of their approximations;
we refer the reader to \cite{Szn91, Mel96} for classical work on the theory and to \cite{BT97}
on numerical approximations.

\subsection{Numerical methods}\label{sec:literature-num}

Two families of methods are used in practice for the numerical approximation of \eqref{eq:LSVspot}.

\emph{Particle methods.} 
Particle methods in which the coefficients depend on conditional expectations given the particle 
position, estimated from the particles by local averaging or least-squares splines 
\cite[Section 6.7]{Pop85} and later by kernel regression \cite[Section 4.2]{Pop94},
originate in Lagrangian density methods for turbulent flows.
A propagation of chaos result for such a system is proved in \cite{BJT11}.
Guyon and Henry-Labord\`ere \cite{GHL12,GHL13}, following \cite{HL09}, simulate $N$ interacting copies of \eqref{eq:LSVspot}, \eqref{eq:LSVfactor} by an Euler scheme, and estimate the conditional expectation at every time step by a kernel regression over the particles. The method is simple to implement, it extends straightforwardly to several factors and to hybrid models, for which variance reduction is effective \cite{CMR19}, and it gives the leverage function along the simulated paths. 
Variants replace the kernel estimator \cite{Mug19} or iterate a global regression of the leverage function \cite{BBHS26}. Its analysis is so far restricted to regularised equations. 
For kernel and RKHS regularisations with a fixed parameter, well-posedness and convergence of the particle system are proved in \cite{BBBS24,RT23,RT25}; 
Friz, Jourdain, Wagenhofer and Zhou \cite{FJWZ26} analyse the weak error of a time-discretised scheme without a solution theory for the limiting equation. The error has a statistical part of order $N^{-1/2}$ and a part from the regression, and Guyon and Henry-Labord{\`e}re \cite{GHL12} report that numerical calibration fails for large enough vol-of-vol, and leave open whether this reflects numerical issues or non-existence of a solution.

\emph{Forward equations.} The joint density of $(S_t,Y_t)$ solves a nonlinear Fokker--Planck equation, 
in which the leverage function is a ratio of integrals of the density \cite{L02}. 
Ren, Madan and Qian~Qian \cite{RMQ07} solve the nonlinear, nonlocal PDE by an alternating direction 
finite difference scheme,  with the leverage function taken from the density at the previous time level
to avoid nonlinear discrete equations.
Finite volume schemes, which conserve probability mass, are developed in \cite{EKO21} for the
Heston-based model and by Wyns and Du Toit \cite{WD17}.
Wyns and in~'t~Hout \cite{WH16} construct a semidiscretisation which is calibrated exactly to a
semidiscretised local volatility model, and integrate it in time by an alternating direction scheme
with an inner iteration.
To our knowledge, no convergence result is available for any of these methods, because of several
challenges: the equation is nonlocal and not monotone, the leverage function is not a Lipschitz
function of the density. Positivity of the discrete densities is in general not guaranteed.

Other approaches formulate the calibration as an optimal transport problem \cite{GLW22}
or as an inverse problem \cite{SYZ19}.

\subsection{Existence results}\label{sec:literature}

Despite widespread use in practice and considerable academic interest in \eqref{eq:LSVspot}, existence of a calibrated model does not follow from the usual continuity assumptions for McKean--Vlasov equations, due to the singular measure dependence of the conditional expectation. The results closest to the present work are as follows.

\emph{Short-time PDE methods.}
Abergel and Tachet \cite[Theorem~3.1]{AT10} obtain short-time existence of classical solutions of the nonlinear calibration equation on a bounded domain, by a fixed point in H\"older spaces, for compatible positive smooth data and a small variation of the squared factor.

\emph{Finite-valued factors.} Jourdain and Zhou \cite{JZ20} establish weak existence for a factor taking finitely many values, constant in time or regime switching, by energy estimates for the coupled Fokker--Planck system under a coercivity condition on the range of the squared factor, followed by a superposition argument. Mustapha \cite[Theorem~1.2]{Mus24} obtains strong existence and uniqueness for a time-constant finite-valued factor under a related condition and small $C^{2+\alpha}$ initial densities, for an equation that is still exactly calibrated but whose variance ratio is regularised by a density-dependent term with a parameter $\varepsilon>0$.

\emph{Stationary inversion.} Lacker, Shkolnikov and Zhang \cite[Theorems~1.3--1.4]{LSZ20} prove existence, and in a special case uniqueness, of stationary solutions for time-homogeneous two-dimensional systems driven by independent Brownian motions. Their density transformation exploits a cancellation associated with the conditional expectation rather than treating that nonlinearity as a small perturbation. Our entropy estimate is a time-dependent counterpart, which uses the evolving Dupire marginal as a reference and allows correlation and arbitrary initial laws.

\emph{Nonregular McKean--Vlasov equations.} Djete \cite[Theorem~2.3, Proposition~2.8 and Remark~2.9]{Dje26} proves existence for a general class of distribution-dependent coefficients, which includes a calibrated continuous-factor model with correlated noises and stochastic variance of the form $c+p\,v$, where $p$ is the spot density evaluated at the current spot, $v$ is a function of time, spot and factor, and $c>0$, for regular initial densities and bounded factor drift.

\emph{Continuous factors.} While finalising this work we were made aware of the manuscript \cite{Duf26}.
It claims weak existence under more general assumptions on the coefficients, namely,
the variance function may be unbounded and may depend on time and spot,
the correlation may depend on the state, and no regularity in time is required of the local volatility. 
It also considers positive factors of square-root type, including the Heston-based model under the Feller condition.
The initial law is assumed to have a Gaussian moment in the factor and exponential moments in the log-spot. 
The proof is based on a Fourier--Galerkin approximation of the Fokker--Planck equation and an 
inequality for a conditional entropy, which is close in spirit to the estimate of \cref{sec:cancel}. 
The two works are independent, except that
we have now adopted one step of \cite{Duf26}, a coercivity argument for the factor dissipation, 
to replace a longer argument for singular initial laws from an earlier version of this paper (\cref{sec:MI}).

The obstruction to a compactness argument, for both existence of solutions and convergence of a numerical scheme,
is the singular dependence on the
conditional expectation $\eta^S(t,S_t)=\E[g(Y_t)\mid S_t]$.
One needs spatial regularity of $\eta^S$ that is uniform along the approximation,
without assuming any regularity at the initial time.
The earlier global results obtain such control from $L^2$-type energy estimates for the coupled
Fokker--Planck system \cite{JZ20}, from parabolic H\"older estimates and a fixed point with small
data \cite{Mus24}, or by adding a density-dependent term to the stochastic variance so that the
coefficients become regular \cite{Dje26}.
In an energy estimate the nonlinearity produces a term quadratic in the spatial derivative of
$\log\eta^S$, with the wrong sign, which has to be absorbed by the diffusion. This leads to the
conditions on the range of $f^2$ in \cite{JZ20,Mus24}.
We use a relative entropy instead, where this term cancels; \cref{sec:cancel} illustrates
this mechanism in the continuous setting for motivation.

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{figs/fig_work.pdf}
\caption{Calibration accuracy against computing time for the four examples of \cref{sec:num-example}, which are smoothly truncated exponential--OU LSV models with $\rho=-0.5$ and maturities up to two years
(1: local volatility with skew and term structure; 2: constant local volatility; 3: a smile which turns into a skew within a year; 4: as 1, with twice the vol-of-vol),
by the Markov chain scheme and by the particle method \cite{GHL12}.
Top: maximum error $E_{\rm IV}$ of the implied volatilities, in basis points. Bottom: error of the leverage function relative to $\sigma_{\rm Dup}$, in the maximum norm.
Markov chain scheme with $\theta=0.9$ and mesh widths $h=0.1,0.05,0.025$, and for $E_{\rm IV}$ also $h=0.0125$ where the two-dimensional chain was run: the scheme of \cref{sec:scheme} and,
in Examples 3 and 4, its modifications A and B of \cref{sec:num-mod}, which are not covered by the convergence proof; in Examples 1 and 2 the modifications give the same results.
Particle method with $N=10^4,10^5,10^6$ particles.
The precise definitions are given in \cref{sec:num-example,sec:num-particle}, and the numbers in \cref{tab:conv,tab:mod}.}
\label{fig:work}
\end{figure}

\subsection{Contributions and organisation}\label{sec:contributions}

The scheme of this paper is a forward-equation method. It is the forward equation $\dot p=p\,\LL_t[p]$ of a Markov chain on a lattice
whose jump rates depend on its own law through a discrete conditional expectation; \cref{sec:brief} gives a short description.
The main contributions are the following.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{A positive, exactly calibrated scheme.} The scheme has these properties.
\begin{enumerate}
\item
It is the forward equation of a Markov chain with nonnegative rates, so positivity and conservation of mass are built in.
\item
Its spot marginal solves, at every mesh, a linear chain which is a Markov chain approximation \cite{KD01} of the local volatility model
(\cref{lem:wellposed}). This is a discrete version of Gyöngy's argument, and it remains true after discretisation in time by an explicit Runge--Kutta
method (\cref{prop:rk}); calibration which is exact at the semidiscrete level is also obtained in \cite{WH16}, by a different construction.
\end{enumerate}
\item
\emph{Convergence of the scheme and existence of calibrated solutions.}
\begin{enumerate}
\item
The chains converge in law along subsequences, by \cref{thm:main}, for every correlation $|\rho|<1$, every $f\in C^2_b$ bounded away from zero, 
and every initial joint law with $\E(\log S_0)^2<\infty$ and $\E Y_0^2<\infty$, including Dirac masses
and arbitrary dependence, and without range condition on $G=\sup f^2/\inf f^2$.
\item
The associated leverage functions converge in $L^1_{loc}$ to a weakly differentiable function (\cref{cor:regularity})
that solves the calibration problem.
\end{enumerate}
To our knowledge this is the first convergence result for a numerical method for the calibrated LSV model without regularisation.
\item \emph{An entropy estimate instead of an energy estimate.} The relative entropy with respect to
the product of the calibrated spot marginal and the stationary factor law has an exact cancellation of
the term quadratic in $\partial_z\log\eta$ (\cref{lem:identity,lem:edge}).
This removes the conditions on the range of $f^2$ required by the energy estimates of \cite{JZ20,Mus24},
and the smallness conditions of \cite{AT10}.
\item \emph{Second-order accuracy on a moving mesh.} The scheme uses a Lamperti transform of the spot, which amounts to a mesh that is
equidistributed with respect to the local volatility and moves in time (\cref{sec:num-mesh}).
The velocity of the mesh is discretised by centred differences
as far as positivity of the rates allows, and the entropy estimate is shown to carry over (\cref{lem:edge}). 
For non-zero correlation,
positive rates for joint moves of spot and factor are obtained from a compact stencil if $\rho^2\sqrt G<1$, and from explicit monotone wide stencils
in general (\cref{lem:designs}), related to positive schemes for mixed derivatives \cite{MW53,BZ03,KD01}.
In the examples of \cref{sec:numerics}, the calibration error and the error of the leverage function are of second order in the mesh width, 
as seen in \Cref{fig:work}.
\item \emph{Comparison with the particle method.} \Cref{fig:work} compares the scheme with a plain particle method for four examples, at equal computing time; the numbers are in \cref{tab:conv,tab:mod}.
In three of them, among them one with a vol-of-vol of $100\%$, the leverage function of the chain is more accurate by a factor between $15$ and $120$,
and the calibration error is smaller by a factor between $5$ and $27$.
In the third example where the local volatility surface changes quickly in time, the scheme as analysed is still 
more accurate for the leverage function, but not for the calibration error; the advantage is restored by
two modifications of the drift approximation (\cref{sec:num-mod}).
\end{enumerate}

The convergence proof follows the pattern of numerical analysis: consistency of the generators and a
stability estimate, here a bound on a discrete $H^1$ norm of the leverage function which comes from the dissipation of a relative entropy,
give convergence to the correct limiting object (\cref{prop:limit}).

Since uniqueness for \eqref{eq:LSVspot} is not known, the convergence is along subsequences, and no rate is proved; nor do we analyse the error of the time discretisation.

The rest of the paper is organised as follows.
\Cref{sec:statement} states the assumptions and the main result, describes the scheme,
and describes the structure of the proof section by section. The proof is first given in a
base case, with independent noises and regular initial data
(\cref{sec:change,sec:scheme,sec:dupire,sec:entropy,sec:compact,sec:limit}); \cref{sec:corr,sec:MI} then
remove these two restrictions without repeating its arguments.
\Cref{sec:numerics} discusses the implementation of the scheme and its time discretisation, and contains the numerical tests.
\Cref{sec:conclusion} discusses open problems.
\Cref{sec:cancel} explains the central entropy estimate by a formal computation in the continuum.
\Cref{app:aux} collects auxiliary results and the longer proofs, including the full computation of the entropy
identity (\cref{app:identity}), \cref{app:numerics} contains further numerical results, and
\cref{app:notation} lists the notation.

\section{Main results and structure of the proof}\label{sec:statement}\label{sec:strategy}

In this section, we state and discuss the main result on the convergence of the Markov chain approximation
to solutions of the calibrated LSV model \eqref{eq:LSVspot}, \eqref{eq:LSVfactor}, and describe the scheme. In addition, we give
an outline of the main steps of the proof. A formal explanation of the key entropy estimate is given in \cref{sec:cancel}.

\subsection{Assumptions and main result}
\label{sec:mainresult}

\begin{assumption}\label{ass}
Let $T>0$.
\begin{enumerate}[label=(A\arabic*)]
\item\label{A1} $\sigma_{\rm Dup}:[0,T]\times(0,\infty)\to[\sigma_-,\sigma_+]$ with $\sigma_->0$ is continuous, and its weak derivatives $\partial_t\sigma_{\rm Dup}$, $S\partial_S\sigma_{\rm Dup}$ and $S\partial_S(S\partial_S\sigma_{\rm Dup})$ exist and are bounded on $[0,T]\times(0,\infty)$.
\item\label{A2} $f\in C^2_b(\R)$ with $f\ge f_->0$. Put $f_+:=\sup f$, $g:=f^2$, $g_\pm:=f_\pm^2$ and $G:=g_+/g_-\ge1$.
\item\label{A3} $\xi\in C^2_b(\R)$ with $\xi\ge\xi_->0$; put $\xi_+:=\sup\xi$. The drift $b\in C^1(\R)$ satisfies $|b(y)|\le C_b(1+|y|)$, and the potential
\[
U(y):=\int_0^y\frac{2b(y')}{\xi(y')^2}\dd y'\quad\text{satisfies}\quad U(y)\le C_U-c_Uy^2\qquad(y\in\R)
\]
for some constants $c_U>0$ and $C_U$. Finally, $\rho\in(-1,1)$.
\item\label{A4} $(S_0,Y_0)$ has an arbitrary joint law on $(0,\infty)\times\R$ with $\E(\log S_0)^2<\infty$ and $\E Y_0^2<\infty$.
\end{enumerate}
\end{assumption}

The derivatives $S\partial_S$ in \ref{A1} are derivatives with respect to $\log S$; \ref{A1} says that the local volatility is bounded and nondegenerate, Lipschitz continuous in time, and differentiable in the log-spot with a bounded, Lipschitz continuous derivative. No continuity of $\partial_t\sigma_{\rm Dup}$ or of the second derivative is required; for instance, linear interpolation in time between functions of the spot with bounded first and second logarithmic derivatives is admissible.

\paragraph{The approximation.}\label{sec:brief}
Let $h=h_n\downarrow0$ be a sequence of mesh widths and $\theta\in[0,1)$ a parameter. For each $n$, the scheme is the forward equation
\begin{equation}\label{eq:forward}
\dot p_t=p_t\,\LL^n_t[p_t]
\end{equation}
for a probability vector $p^n_t$ on a finite lattice. It is formulated in the variables $z=\Lambda_t(\log S)$ and $\zeta=\Psi(y)$ of \cref{sec:change}, in which the local volatility model has unit volatility and the variance of the factor is $g(\zeta)$, the value of $f^2$ at the corresponding point. A fixed lattice in $z$ corresponds to a mesh in the log-spot which is equidistributed with respect to the local volatility and moves in time (\cref{sec:num-mesh}). For a probability vector $p$, the matrix $\LL^n_t[p]$ is the generator of a continuous-time Markov chain on the lattice, whose rates depend on $p$ only through the discrete conditional expectation of $f^2$ given the spot. So \eqref{eq:forward} is a system of ordinary differential equations, and at the same time the forward equation of a nonlinear Markov chain.

In the simplest case, which requires $\rho^2\sqrt G<1$ (\cref{rem:schemeB}), the chain lives on $h\Z\times\delta\Z$ with $\delta=(g_+g_-)^{1/4}h$, and from $(z,\zeta)$ it moves to its neighbours as follows, where $\iota=\pm$ and $\varsigma=\sgn\rho$:
\begin{center}\small
\begin{tabular}{lll}
\toprule
move & displacement & rate\\\midrule
pure spot & $(\iota h,0)$ & $s\,\alpha^\iota+\beta^\iota-\Gamma$\\
pure factor & $(0,\iota\delta)$ & $u^\iota-\Gamma$\\
joint & $(\iota h,\iota\varsigma\delta)$ & $\Gamma$\\
\bottomrule
\end{tabular}
\end{center}
Here, for a law $p$ on the lattice with spot marginal $q$,
\[
s:=\frac{g(\zeta)}{\eta(z)},\qquad\eta(z):=\frac1{q(z)}\sum_\zeta g(\zeta)\,p(z,\zeta),\qquad\Gamma:=\frac{|\rho|\,g(\zeta)}{2h\delta\sqrt{\eta(z)}},
\]
\[
\alpha^\iota:=\frac1{2h^2}-\iota\frac{c(t,z)}{4h},\qquad\beta^\iota:=\iota\,\frac{a^{\rm c}(t,z)}{2h}+\frac{(\iota a^{\rm u}(t,z))^+}{h},\qquad u^\iota:=\frac{g(\zeta+\iota\delta/2)}{2\delta^2}\,e^{\frac12(V(\zeta+\iota\delta)-V(\zeta))}.
\]
The functions $c$ and $a$ are explicit in terms of $\sigma_{\rm Dup}$ (\cref{sec:lamperti}); $a$ is, up to a factor, the velocity of the mesh, and $a=a^{\rm c}+a^{\rm u}$ splits it into a part with $|a^{\rm c}|\le\bar a=O(\theta/h)$, which is discretised by centred differences, and a remainder, which is discretised by upwind differences \eqref{eq:beta}. The function $V$ is the logarithm of the stationary density of the transformed factor \eqref{eq:V-def}. The number $\eta(z)$ is the discrete conditional expectation of $f^2(Y)$ given the spot, and the discrete leverage function is $\sigma_{\rm Dup}/\sqrt\eta$ at the corresponding point of the mesh.

For general $|\rho|<1$ the moves extend over several lattice sites (\cref{sec:designs}). For the proofs the lattice is the product of a periodic lattice of mesh $h$ in $z$ and a periodic lattice of mesh $\delta=c_\delta h$ in $\zeta$, with periods which tend to infinity as $n\to\infty$, and the coefficients are cut off far from the origin (\cref{sec:parameters,sec:factorchain}). The rates are defined in \cref{sec:nonlinear} for $\rho=0$ and in \cref{sec:corrchain} in general. The parameter $\theta$ concerns the discretisation of the first-order term with the coefficient $a$ (\cref{sec:spotrates}), by upwind differences for $\theta=0$ and mostly by centred differences for $\theta$ close to one. We write $q^n_t$ for the spot marginal of $p^n_t$, $(S^n,Y^n)$ for the chain in the original variables, a process with c\`adl\`ag paths in $(0,\infty)\times\R$, and $\ell^n$ for its leverage function, a function on $[0,T]\times(0,\infty)$; see \eqref{eq:orig-chain}. 
Exact calibration requires that the total rate of each spot displacement is affine in the variance $s$, as it is for finite differences on a fixed stencil, in these or in other variables. For schemes whose stencil depends on the variance, such as the semi-Lagrangian schemes of \cite{DJ13}, the spot marginal is calibrated only up to the consistency error.
The implementation of the scheme, its discretisation in time and numerical tests are the subject of \cref{sec:numerics}.

\begin{theorem}[Markov chain approximation of the calibrated model]\label{thm:main}
Let \cref{ass} hold and let $\theta\in[0,1)$.
\begin{enumerate}[label=(\alph*)]
\item\label{main-a} \emph{Positivity and exact calibration at every mesh.} For $n$ large, \eqref{eq:forward} has a unique solution $p^n$ which starts from the given initial law, rounded to the lattice. It is a probability vector at every time, strictly positive for $t>0$, and its spot marginal solves the \emph{linear} equation $\dot q_t=q_t\LL^Z_t$, where $\LL^Z_t$ is the generator of a Markov chain approximation of the local volatility model \eqref{eq:LVspot}, which does not depend on $p^n$ (\cref{sec:spotrates}).
\item\label{main-b} \emph{Convergence.} The laws of $(S^n,Y^n)$ are tight in $D([0,T];\R^2)$. Every subsequence has a further subsequence along which $(S^n,Y^n)$ converges in law in $D([0,T];\R^2)$ to a process $(S,Y)$ with continuous paths and $S>0$, and $\ell^n$ converges in $L^1_{loc}((0,T]\times(0,\infty))$ to a function $\ell$, with the following properties. There are a filtered probability space carrying $(S,Y)$ and Brownian motions $W,B$ with $\langle W,B\rangle_t=\rho t$, and a Borel function $\eta^S:(0,T]\times(0,\infty)\to[g_-,g_+]$, such that $(S_0,Y_0)$ has the given law, $\ell=\sigma_{\rm Dup}/\sqrt{\eta^S}$,
\begin{align*}
\dd Y_t&=b(Y_t)\dd t+\xi(Y_t)\dd B_t,\\
\dd S_t&=\sigma_{\rm Dup}(t,S_t)\,\frac{f(Y_t)}{\sqrt{\eta^S(t,S_t)}}\,S_t\dd W_t,
\end{align*}
and, for every $t\in(0,T]$, $\eta^S(t,S_t)=\E[f^2(Y_t)\mid S_t]$ a.s.
\item\label{main-c} \emph{The limit is calibrated.} For every limit $(S,Y)$ in \ref{main-b}:
\begin{enumerate}[label=(\roman*)]
\item\label{price-i} For every $t\in[0,T]$, $\Law(S_t)=\Law(\bar S_t)$, where $\bar S$ is the solution, unique in law, of the local volatility model \eqref{eq:LVspot} with $\bar S_0\sim S_0$; this is exact calibration. For $t>0$ this law has a continuous, strictly positive density on $(0,\infty)$.
\item\label{price-ii} If, in addition, $\E S_0<\infty$, then $S$ and $\bar S$ are martingales, and
\[
\E(S_t-K)^+=\E(\bar S_t-K)^+\qquad\text{for all }K\ge0,\ t\in[0,T].
\]
In particular, if $\sigma_{\rm Dup}$ reproduces a surface of call prices $C$, in the sense that $\E(\bar S_t-K)^+=C(t,K)$ for all $K\ge0$ and $t\in[0,T]$, then $\E(S_t-K)^+=C(t,K)$ for all $K\ge0$ and $t\in[0,T]$.
\end{enumerate}
\end{enumerate}
In particular, under \cref{ass} the calibrated LSV model \eqref{eq:LSVspot}, \eqref{eq:LSVfactor} has a weak solution with the properties \ref{price-i} and \ref{price-ii}.
\end{theorem}

Part \ref{main-a} is \cref{lem:wellposed}. Parts \ref{main-b} and \ref{main-c} follow from the corresponding statement for the log-price (\cref{thm:log} in \cref{sec:logprice}), which is proved in \cref{sec:change,sec:scheme,sec:dupire,sec:entropy,sec:compact,sec:limit,sec:corr,sec:MI}. The central estimate is explained in \cref{sec:cancel}, and the structure of the proof is described in \cref{sec:structure}.

Uniqueness for \eqref{eq:LSVspot} is not known, which is why the convergence in \ref{main-b} is along subsequences; if the solution with the properties stated there is unique in law, the whole sequence converges. In the numerical tests of \cref{sec:numerics} the leverage functions of the whole sequence converge, with first order in $h$ for $\theta=0$ and with second order for $\theta$ close to one.

\Cref{thm:main} concerns the scheme \eqref{eq:forward} with continuous time. If \eqref{eq:forward} is discretised by the explicit Euler method with a step below the reciprocal of the largest total jump rate, the result is a nonlinear Markov chain in discrete time, for which the analogue of \ref{main-a} holds (\cref{prop:rk}). For fixed $n$ its solution converges to that of \eqref{eq:forward} as the time step tends to zero, uniformly on $[0,T]$, and for fixed $n$ and $t_0>0$ the spot marginal $q^n_t$ is bounded below by a positive constant on the lattice, for $t\ge t_0$. So the leverage functions of the fully discrete scheme, and its laws at fixed times, have the limits described in \ref{main-b} and \ref{main-c} if the time steps are chosen small enough, depending on $n$. We do not quantify this; a direct analysis of the fully discrete scheme with a time step of order $h^2$ is left open (\cref{sec:conclusion}).

\begin{remark}[Rates and dividends]\label{rem:rates}
For deterministic, continuous interest rates $r$ and dividend yields $q$,
\cref{thm:main} applies to the forward-normalised price $e^{-\int_0^t(r_u-q_u)\dd u}S_t$,
with local volatility $\sigma_{\rm Dup}\big(t,e^{\int_0^t(r_u-q_u)\dd u}\,\cdot\,\big)$:
conditions \ref{A1} and \ref{A4} are preserved, while \ref{A2} and \ref{A3} are unaffected.
Stochastic or discrete rates and dividends fall outside this framework and would need
extended constructions.
\end{remark}

\begin{remark}[Restrictions]\label{rem:scope}
\begin{enumerate}[label=(\alph*)]
\item The limit is a solution in the weak sense whereby the probability space and the Brownian motions
are defined together with $(S,Y)$.
\item The proof does not apply without boundedness of $f$ above and below. The ratio $G$ enters the constant in the Pinsker-type bound of \cref{lem:edge} and the positivity of the discrete scheme. Unbounded $f$ or $f$ attaining zero, both present in Heston, are not covered; for existence in such cases see \cite{Duf26}.
\item The Ornstein--Uhlenbeck process  $b(y)=\kappa(\bar y-y)$ with $\kappa>0$,
$\bar y\in\R$ and $\xi\equiv\xi_0>0$ falls under \ref{A3}. More generally, every $b\in C^1$ of linear
growth with $b(y)\sgn y\le-c|y|+C$, together with any volatility $\xi\in C^2_b$ bounded away from zero, is covered.
Condition \ref{A3} also allows drifts that are confining only on average.
The properties of the factor process that enter the proof are given by \cref{lem:factorcoef}, as discussed in \cref{rem:factor}.
\item The Lipschitz continuity in time in \ref{A1} is used for the Lamperti transform of the spot (\cref{sec:lamperti}), on which the scheme is built. It excludes local volatilities which are piecewise constant in time, but not those which are piecewise linear in time; see \cref{sec:num-particle}.
\end{enumerate}
\end{remark}

A second conclusion, proved in \cref{cor:regularity}, is that for every limit in \cref{thm:main}\ref{main-b} and every
$0<t_0<T$, the leverage denominator $\eta^S$ and the leverage function
$\ell=\sigma_{\rm Dup}/\sqrt{\eta^S}$ have weak logarithmic derivatives with respect to the spot satisfying
\[
 \int_{t_0}^T\int_0^\infty q_S(t,S)\big(|S\partial_S\log\eta^S(t,S)|^2+|S\partial_S\log\ell(t,S)|^2\big)\dd S\dd t\le C(t_0),
\]
where $q_S(t,\cdot)$ is the density of $S_t$. This weighted spatial regularity holds away
from the initial time even when no initial-time (Sobolev) regularity is assumed. Its discrete counterpart, a bound on a discrete $H^1$ norm of the leverage functions $\ell^n$ which is uniform in the mesh, is the stability estimate behind the convergence in \ref{main-b}.

\subsection{The structure of the proof}\label{sec:structure}

We first prove \cref{thm:main} in a simplified case, in which the noises are independent and
the initial law is regular, and then remove these two restrictions one at a time.
This base case contains the main line of the argument: the exact calibration of the approximating chains,
the cancellation in the entropy estimate,
and the compactness and identification of the leverage function.
Correlation needs an enriched chain with joint moves,
while singular initial laws require an additional estimate for short times. These are modular extensions
to the proof.

\begin{assumption}[Base case]\label{ass:basic}
In addition to \cref{ass}:
\begin{enumerate}[label=(B\arabic*)]
\item\label{B1} $\rho=0$.
\item\label{B2} $\log S_0$ has a density $\varrho^{\log}_0$ that is positive and locally Lipschitz, with $|(\log\varrho^{\log}_0)'(x)|\le L_0(1+|x|)$ for a.e.\ $x$ and some constant $L_0$, and $\E\big[S_0^\kappa+S_0^{-\kappa}\big]<\infty$ for every $\kappa>0$.
\item\label{B3} $S_0$ and $Y_0$ are independent, and $Y_0$ has the stationary law $\gamma^Y_\infty(\dd y)\propto\xi(y)^{-2}e^{U(y)}\dd y$ of the factor.
\end{enumerate}
\end{assumption}

This includes, for instance, the case of lognormal $S_0$.

Three features of the rates of the scheme (\cref{sec:mainresult}) carry the analysis, and they are already present in this base case.
\begin{itemize}[leftmargin=1.5em]
\item The spot variance $s$, the factor variance and the covariance are all proportional to $g(\zeta)$. Joint moves with rates proportional to $g(\zeta)$ can therefore be compensated in the pure moves, and all rates are nonnegative, for every value of $\eta$ between $g_-$ and $g_+$. This is \cref{thm:main}\ref{main-a}, positivity.
\item The total rate of the moves with spot displacement $\iota h$ is $s\alpha^\iota+\beta^\iota$, which is affine in $s$, and $\sum_\zeta p\,s=q$ by the definition of $\eta$. So the flux of the spot marginal from $z$ to $z+\iota h$ is $q(z)(\alpha^\iota+\beta^\iota)$: the marginal solves a linear chain. This is \cref{thm:main}\ref{main-a}, exact calibration; it is the argument of Gy\"ongy on the lattice.
\item The pure factor moves have ``square-root'' rates, which are reversible with respect to the law $\gbar\propto e^V$ on the lattice. The relative entropy of $p_t$ with respect to $q_t\otimes\gbar$ is the Lyapunov functional of \cref{sec:cancel}, and its dissipation gives the stability estimate behind \cref{thm:main}\ref{main-b}.
\end{itemize}

\begin{theorem}[Base case]\label{thm:basic}
Under \cref{ass} and \cref{ass:basic}, the conclusions of \cref{thm:main} hold.
\end{theorem}

The proof of \cref{thm:basic} occupies \cref{sec:change,sec:scheme,sec:dupire,sec:entropy,sec:compact,sec:limit}, 
with one of the following steps in each section, while \cref{sec:corr,sec:MI} give the two extensions.
\begin{enumerate}[label=\arabic*.,leftmargin=1.6em]
\item \emph{Change of variables} (\cref{sec:change}). After passing to the log-price $X=\log S$, the Lamperti transform $Z=\Lambda_t(X)$, $\partial_x\Lambda_t=1/\sigma$ with $\sigma(t,x)=\sigma_{\rm Dup}(t,e^x)$, turns the local volatility model into a diffusion with unit volatility, and the factor transform $\zeta=\Psi(Y)$, $\Psi'=f/\xi$, makes the variance of the factor equal to $g(\zeta)$. Then the spot variance $s=g(\zeta)/\eta$, the factor variance and the covariance are all proportional to $g(\zeta)$ (\cref{lem:change}). This facilitates the construction of approximating chains in the next step.
\item \emph{Exactly calibrated chains} (\cref{sec:scheme}). We construct discrete spot and factor processes on tori, with coefficients cut off so as to be periodic. Pure spot moves have rates $s\alpha+\beta$, where $\alpha,\beta$ are Markov-chain approximation rates for the Dupire diffusion \cite{KD01}; the drift rates $\beta$ combine centred and upwind differences in such a way that $s\alpha+\beta\ge0$ (\cref{sec:spotrates}). Pure factor moves have square-root rates, which make the factor chain reversible with respect to an explicit law $\gbar$ (\cref{lem:factor}). Since $\sum_\zeta p\,s=q$ by the definition of $\eta$, the spot marginal $q_t$ solves a \emph{linear} chain, for every mesh (\cref{lem:wellposed}). Outside the entropy computations, the rates are used only through three properties, \ref{T1}--\ref{T3} of \cref{sec:nonlinear}.
\item \emph{The Dupire marginal} (\cref{sec:dupire}). A Riccati inequality for the $\chi^2$-distance between $q_t$ and its shifts gives the lattice Fisher information bound $\bI\le C(1+t^{-1})$, uniformly in the mesh and in the initial law (\cref{lem:riccati}). The densities of $q_t$ converge to the Dupire density, which is continuous and strictly positive (\cref{prop:dupire}).
\item \emph{The entropy inequality} (\cref{sec:entropy}). With $\cH=H(p\,|\,q\otimes\gbar)$, the lattice version of the computation of \cref{sec:cancel} gives $\dot\cH\le-\frac12D_{KL}-D_Y+C(1+\bI)$ (\cref{prop:ineq-basic}). Here $D_{KL}$ is a sum over spot `edges' $e=(z,z')$, directed pairs of points on the spot torus whose difference is a possible spot displacement; for $\theta=0$ it is $\sum_eq(z)\alpha_e\KL(\nu_z|\nu_{z'})$, and in general the conditional laws are tilted (\cref{lem:edge}). $D_Y$ is the dissipation of the factor moves. The dissipation $D_{KL}$ dominates the energy $\mathsf E=\sum_zq\,|\partial^+_h\eta|^2$ of the leverage denominator \eqref{eq:energy}.
\item \emph{Compactness} (\cref{sec:compact}). Under \ref{B2}--\ref{B3} the entropy inequality can be integrated from $t=0$ (\cref{prop:regular}). The resulting bound on $\int\mathsf E$ is the stability estimate: it controls the leverage functions in a discrete $H^1$ norm in space (\cref{lem:compact}). The paths are tight (\cref{lem:tight}). The convergence of the joint laws at fixed times identifies the limit of the leverage functions as the conditional expectation, and the spatial bound makes the convergence strong in $L^1_{loc}$ (\cref{lem:strong}).
\item \emph{Passage to the limit} (\cref{sec:limit}). Given the bound \eqref{eq:DB} on the energy and the consistency of the generators \eqref{eq:consist-hyp}, every subsequential limit of the chains solves the calibrated system (\cref{prop:limit}). This step holds for every $|\rho|<1$ and every chain with the properties \ref{T1}--\ref{T3}, which makes it directly applicable to the extensions below.
\end{enumerate}
Two compartmentalised extensions then give the general case.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Correlated noises} (\cref{sec:corr}). Joint moves of spot and factor with rates 
proportional to $g(\zeta)$ are added to the chain and subtracted from the pure moves, 
so that \ref{T1}--\ref{T3} are retained. 
Their nonnegativity is expressed by stencil conditions (\cref{def:design}), and a monotone wide stencil
 exists for every $|\rho|<1$ (\cref{lem:designs}). 
 The entropy identity akin to \eqref{eq:entr-sketch} acquires three new terms (\cref{lem:identity-corr}), which are estimated by a summation by parts (\cref{lem:xlin}) and by the joint convexity of relative entropy (\cref{lem:jc}). The above entropy inequality then holds with a dissipation $D_{KL}$ whose weights are reduced by the fraction of the spot variance attributed to joint moves, which is at most $\bomega<1$ (\cref{prop:ineq}).
\item \emph{General initial laws} (\cref{sec:MI}). Without \ref{B2}--\ref{B3}, $\cH^n(0)$ can be of order $\log(1/(h\delta))$ and explode
as $h,\delta \downarrow 0$. Here the factor dissipation $D_Y$ is used: it is coercive, $D_Y\ge c\,e^{2\cH}-1$ (\cref{lem:coercive}), so that the entropy inequality forces $\cH^n(t)\le\frac12\log(K/t)$ for every initial law (\cref{prop:entry}), an argument which we take from \cite{Duf26}. With the Fisher information bound of step 3, this controls the dissipation on $[t_0,T]$ for every $t_0>0$ (\cref{prop:comp}), and \cref{prop:limit} gives \cref{thm:main}. This extension is written for the chain with joint moves, but can be read for $\rho=0$ by ignoring them.
\end{itemize}
For $\rho=0$,
the factor transform, the confining potential and the reversibility of the factor chain 
can be avoided by choice of a different reference measure (\cref{rem:weakfactor}).
We keep a single reference measure throughout to minimise bifurcations between the base case and the general case.

\subsection{Notation}\label{sec:conventions}

The index $n$ labels the approximation; $h=h_n\downarrow0$ is the spot mesh. 
Unless stated otherwise, constants $C,C',c_\star>0$ depend only on the data in \cref{ass}, 
including $T$, on the parameter $\theta$, on the step sets and weights of the chains (\cref{sec:scheme};
for correlated noises, on the stencil of \cref{def:design}) and, where indicated, 
on a time $t_0>0$ or a radius $R$; they \emph{never} depend on $n$, and they may change from line to line.
``For $n$ large'' means for $n\ge n_0$ with $n_0$ depending on the same quantities. 
We write $\iota\in\{+1,-1\}$ for the sign of a move and abbreviate $\iota=\pm$. 
Integrals of periodic discrete quantities without an explicitly specified domain are over one fundamental period; local integrals on the real line use the periodic interpolants. 
The following extra symbols are used:
signs of moves are $\iota$, and $\varsigma:=\sgn\rho$ (with $\varsigma=1$ when $\rho=0$); $\varepsilon$ is the free parameter in Young's inequality (\cref{sec:entropy}), while $\epsilon$ is the width of a mollifier (\cref{sec:dupire,sec:compact}); $\cI$ and $\bI$ are lattice Fisher informations (\cref{sec:dupire}), $\cH$ is the relative entropy of \cref{sec:entropy}, and $\MI$ is mutual information (\cref{rem:weakfactor}).
A complete list of symbols is in \cref{app:notation}.

In the case $G=1$, $f$ is constant, $s\equiv1$ and the spot equation is the Dupire equation, and all results follow directly. In the rest of the proof we may assume $G>1$, although the discrete estimates not involving division by $C_G$ apply unchanged when $G=1$.
\section{Change of variables}\label{sec:change}

The proof is carried out in transformed variables, in which the variances of spot and factor, 
and their covariance, are all proportional to the same function of the factor. 
This significantly simplifies the construction and notation of the approximating Markov chains introduced in \cref{sec:scheme}.

We first state the transformed system and how its solutions give solutions of \cref{thm:main}. 
The definitions and properties of the transformations are collected in 
\cref{sec:logprice,sec:lamperti,sec:factortransform}, and \cref{sec:scheme,sec:dupire,sec:entropy,sec:compact,sec:limit,sec:corr,sec:MI} construct the approximation of the transformed system and prove its convergence.

Put $\sigma(t,x):=\sigma_{\rm Dup}(t,e^x)$ and $X:=\log S$. By It\^o's formula, 
the price SDE of \cref{thm:main} becomes the log-price SDE
\begin{equation}\label{eq:LSV}
\dd X_t=\sigma(t,X_t)\frac{f(Y_t)}{\sqrt{\eta(t,X_t)}}\dd W_t-\frac12\sigma^2(t,X_t)\frac{g(Y_t)}{\eta(t,X_t)}\dd t,\qquad\eta(t,X_t)=\E[g(Y_t)\mid X_t],
\end{equation}
together with the factor equation, where $\eta(t,x)=\eta^S(t,e^x)$; and the local volatility model \eqref{eq:LVspot} becomes
\begin{equation}\label{eq:LV}
\dd\bar X_t=\sigma(t,\bar X_t)\dd \bar W_t-\tfrac12\sigma^2(t,\bar X_t)\dd t.
\end{equation}
We then apply the Lamperti transform $Z=\Lambda_t(X)$ to the log-spot, where $\Lambda_t(x):=\int_0^x\sigma(t,x')^{-1}\dd x'$, and the transform $\zeta=\Psi(Y)$ to the factor, where $\Psi(y):=\int_0^yf(y')/\xi(y')\dd y'$. The spot coefficients $a$, $c$ of the transformed system are explicit functions of $\sigma$ and its derivatives, defined in \cref{sec:lamperti}; the factor coefficients $\bY$, $\sY=\ftil:=f\circ\Psi^{-1}$ and $\aY=(\sY)^2$ are explicit functions of $f$, $\xi$ and $b$, defined in \cref{sec:factortransform}. With a slight abuse of notation, $g(\zeta)$ stands for $g(y)$ when $\zeta=\Psi(y)$.

\begin{lemma}[Change of variables]\label{lem:change}
Let $(Z,\zeta)$ be continuous semimartingales on a filtered probability space carrying Brownian motions $W,B$ with $\langle W,B\rangle_t=\rho t$, such that
\[
\dd Z_t=\sqrt{s_t}\dd W_t+\big(a-\tfrac12s_tc\big)(t,Z_t)\dd t,\qquad\dd\zeta_t=\bY(\zeta_t)\dd t+\sY(\zeta_t)\dd B_t,\qquad s_t=\frac{g(\zeta_t)}{\hat\eta(t,Z_t)},
\]
where $\hat\eta:(0,T]\times\R\to[g_-,g_+]$ is measurable and $\hat\eta(t,Z_t)=\E[g(\zeta_t)|Z_t]$ a.s.\ for every $t\in(0,T]$. Then $X_t:=\Lambda_t^{-1}(Z_t)$ and $Y_t:=\Psi^{-1}(\zeta_t)$ solve \eqref{eq:LSV} and the factor equation, with $\eta(t,x):=\hat\eta(t,\Lambda_tx)$. Consequently, $S_t:=e^{X_t}$ and $Y_t$ solve the system of \cref{thm:main}, with $\eta^S(t,s):=\hat\eta(t,\Lambda_t(\log s))$.
\end{lemma}

The proof by It\^o's formula, using Lemmas \ref{lem:logprice}, \ref{lem:spotcoef} and \ref{lem:factorcoef}, is found in \cref{app:aux}.

In the variables $(z,\zeta)$, the generator of the calibrated system is, for $\eta\in[g_-,g_+]$,
\begin{equation}\label{eq:A-eta}
\cA^\eta_t\phi=\frac g{2\eta}\phi_{zz}+\Big(a-\frac{gc}{2\eta}\Big)\phi_z+\frac{\rho g}{\sqrt\eta}\phi_{z\zeta}+\frac{\aY}2\phi_{\zeta\zeta}+\bY\phi_\zeta,
\end{equation}
where $g=g(\zeta)$, $a=a(t,z)$, $c=c(t,z)$. The cross coefficient is $\rho\sqrt s\,\sY$ with $s=g/\eta$, because $\sqrt s\,\sY=(\ftil/\sqrt\eta)\,\ftil=g/\sqrt\eta$. The Dupire diffusion is $\dd\tilde Z=\dd W+(a-\frac c2)(t,\tilde Z)\dd t$, the case $s\equiv1$ of the spot equation.

\subsection{From prices to log-prices}\label{sec:logprice}

Throughout the rest of the paper,
$X_0:=\log S_0$.

\begin{lemma}[Log-price coefficients]\label{lem:logprice}
Under \cref{ass}:
\begin{enumerate}[label=(L\arabic*)]
\item\label{L1} $\sigma:[0,T]\times\R\to[\sigma_-,\sigma_+]$ with $\sigma_->0$, and the weak derivatives $\partial_t\sigma,\partial_x\sigma,\partial^2_{xx}\sigma$ are bounded; in particular $\sigma$ is Lipschitz in $(t,x)$, and $\partial_x\sigma$ is continuous, Lipschitz in $x$ and H\"older continuous with exponent $\frac12$ in $t$;
\item\label{L2} $(X_0,Y_0)$ has a joint law with $\E X_0^2<\infty$ and $\E Y_0^2<\infty$.
\end{enumerate}
\end{lemma}

This follows from \ref{A1} and \ref{A4} by the chain rule. The H\"older continuity of $\partial_x\sigma$ in $t$ follows from the interpolation inequality $\|u'\|_\infty^2\le2\|u\|_\infty\|u''\|_\infty$ for functions on $\R$, applied to $u=\sigma(t,\cdot)-\sigma(t',\cdot)$, for which $\|u\|_\infty\le\|\partial_t\sigma\|_\infty|t-t'|$ and $\|u''\|_\infty\le2\|\partial^2_{xx}\sigma\|_\infty$.

\begin{theorem}[Log-price coordinates]\label{thm:log}
Under \cref{ass}, let $\bX^n=(\bar Z^n,\bar\zeta^n)$ be the lifted chains of \cref{sec:lift}, for the chain of \cref{sec:corrchain}, and $\bar\eta^n$ the interpolants of their leverage denominators, and put $X^n_t:=\Lambda_t^{-1}(\bar Z^n_t)$ and $Y^n_t:=\Psi^{-1}(\bar\zeta^n_t)$. The laws of $(X^n,Y^n)$ are tight in $D([0,T];\R^2)$. Every subsequence has a further subsequence along which $(X^n,Y^n)$ converges in law in $D([0,T];\R^2)$ to a process $(X,Y)$ with continuous paths, and $(t,x)\mapsto\bar\eta^n(t,\Lambda_tx)$ converges in $L^1_{loc}((0,T]\times\R)$ to a Borel function $\eta:(0,T]\times\R\to[g_-,g_+]$, with the following properties. There is a filtered probability space carrying $(X,Y)$ and Brownian motions $W,B$ with $\langle W,B\rangle_t=\rho t$, such that $\Law(X_0,Y_0)=\Law(\log S_0,Y_0)$,
\begin{align*}
\dd Y_t&=b(Y_t)\dd t+\xi(Y_t)\dd B_t,\\
\dd X_t&=\sigma(t,X_t)\frac{f(Y_t)}{\sqrt{\eta(t,X_t)}}\dd W_t-\frac12\sigma^2(t,X_t)\frac{g(Y_t)}{\eta(t,X_t)}\dd t,
\end{align*}
and, for every $t\in(0,T]$, $\eta(t,X_t)=\E[g(Y_t)\mid X_t]$ a.s. Moreover, for every $t\in[0,T]$, $\Law(X_t)$ equals the time-$t$ law of the local volatility model \eqref{eq:LV} with $\bar X_0\sim X_0$. For $t>0$ this law has a continuous, strictly positive density.
\end{theorem}

\Cref{thm:log} is proved in \cref{sec:change,sec:scheme,sec:dupire,sec:entropy,sec:compact,sec:limit,sec:corr,sec:MI}: every subsequential limit of the approximating chains gives a solution of the transformed system, and \cref{lem:change} gives the solution in log-price coordinates (\cref{prop:limit}). 
 
\Cref{thm:main}\ref{main-b},\ref{main-c} then follow from \cref{thm:log} by straightforward arguments; we include the proof for completeness in \cref{app:prices}.

\subsection{Lamperti transform in the spot}\label{sec:lamperti}
Recall from \cite{Lam64} the Lamperti transform $\Lambda_t(x)=\int_0^x\sigma(t,x')^{-1}\dd x'$. By \ref{L1}, $\partial_x\Lambda_t=1/\sigma$ and $\partial^2_{xx}\Lambda_t=-\partial_x\sigma/\sigma^2$ are continuous in $(t,x)$, and $t\mapsto\Lambda_t(x)$ is Lipschitz, with $\Lambda_t(x)-\Lambda_{t'}(x)=\int_{t'}^t(\partial_r\Lambda_r)(x)\dd r$ and $(\partial_t\Lambda_t)(x):=-\int_0^x(\partial_t\sigma/\sigma^2)(t,x')\dd x'$, by Fubini's theorem. The function $(\partial_t\Lambda_t)(x)$ is defined for almost every $t$ and all $x$, measurable in $t$, and Lipschitz in $x$ on compacts, uniformly in $t$. Since $\sigma_-\le\sigma\le\sigma_+$, each $\Lambda_t$ is increasing and bi-Lipschitz, with $|x|/\sigma_+\le|\Lambda_t(x)|\le|x|/\sigma_-$. Its inverse $\Lambda_t^{-1}(z)$ is twice continuously differentiable in $z$, with derivatives which are continuous in $(t,z)$, it is Lipschitz in $t$, and
\begin{equation}\label{eq:Lambda-inverse}
\partial_z\Lambda_t^{-1}=\sigma\circ\Lambda_t^{-1},\qquad\partial^2_{zz}\Lambda_t^{-1}=(\sigma\,\partial_x\sigma)\circ\Lambda_t^{-1},\qquad\partial_t\Lambda_t^{-1}=-\sigma(t,\Lambda_t^{-1}z)\,a(t,z),
\end{equation}
where
\[
c(t,z):=(\sigma+\partial_x\sigma)(t,\Lambda_t^{-1}z),\qquad a(t,z):=(\partial_t\Lambda_t)(\Lambda_t^{-1}z)=-\int_0^{\Lambda_t^{-1}z}\frac{\partial_t\sigma}{\sigma^2}(t,x')\dd x'.
\]
The function $a(t,\cdot)$ is defined for almost every $t$, and the third identity in \eqref{eq:Lambda-inverse} is understood in the integrated form
\begin{equation}\label{eq:Lambda-inverse-t}
\Lambda_t^{-1}(z)-\Lambda_{t'}^{-1}(z)=-\int_{t'}^t\sigma(r,\Lambda_r^{-1}z)\,a(r,z)\dd r\qquad(z\in\R,\ 0\le t'\le t\le T).
\end{equation}
The first two identities in \eqref{eq:Lambda-inverse} follow by differentiating $\Lambda_t(\Lambda_t^{-1}z)=z$ in $z$. For \eqref{eq:Lambda-inverse-t}, let $x(t):=\Lambda_t^{-1}z$, which is Lipschitz in $t$. Then $0=\big[\Lambda_t(x(t))-\Lambda_{t'}(x(t))\big]+\big[\Lambda_{t'}(x(t))-\Lambda_{t'}(x(t'))\big]$, where the first bracket equals $\int_{t'}^t(\partial_r\Lambda_r)(x(t))\dd r$ and the second equals $(x(t)-x(t'))/\sigma(t',\xi)$ for some $\xi$ between $x(t')$ and $x(t)$. Summing over a partition of $[t',t]$ and refining it gives \eqref{eq:Lambda-inverse-t}, because $\sigma$ and $x(\cdot)$ are continuous and $(\partial_r\Lambda_r)(x)$ is Lipschitz in $x$ on compacts, uniformly in $r$. If $\partial_t\sigma$ is continuous, then $a$ is continuous, $(t,z)\mapsto\Lambda_t^{-1}(z)$ is $C^{1,2}$, and the third identity holds pointwise.

\begin{lemma}[Spot coefficients]\label{lem:spotcoef}
The function $c$ is continuous on $[0,T]\times\R$, and $a$ is measurable in $t$ and continuous in $z$. Moreover $\|c\|_\infty\le\sigma_++\|\partial_x\sigma\|_\infty$, $|a(t,z)|\le C_a|z|$ with $C_a:=\|\partial_t\sigma\|_\infty\sigma_+/\sigma_-^2$, and
\[
\partial_zc=\big(\sigma(\partial_x\sigma+\partial^2_{xx}\sigma)\big)\circ\Lambda_t^{-1},\qquad\partial_za=-\Big(\frac{\partial_t\sigma}{\sigma}\Big)\circ\Lambda_t^{-1}
\]
exist as weak derivatives and are bounded. In particular $z\mapsto a(t,z)-\frac12c(t,z)$ is Lipschitz, uniformly in $t$.
\end{lemma}

\begin{proof}
The continuity of $c$ follows from \ref{L1} and the continuity of $(t,z)\mapsto\Lambda_t^{-1}z$, and the measurability of $a$ in $t$ from Fubini's theorem. The bound on $a$ uses $|\Lambda_t^{-1}z|\le\sigma_+|z|$ and $|\partial_t\sigma/\sigma^2|\le\|\partial_t\sigma\|/\sigma_-^2$. The derivatives follow from the chain rule and $\partial_z\Lambda_t^{-1}=\sigma\circ\Lambda_t^{-1}$.
\end{proof}

\subsection{The factor transform}\label{sec:factortransform}

We perform a generalised Lamperti transform, which maps the factor volatility to $f(Y)$ rather than to 1.
Its role here is to make the spot variance, factor variance and covariance proportional to one function.

Recall $\Psi(y)=\int_0^yf(y')/\xi(y')\dd y'$. By \ref{A2} and \ref{A3}, $\Psi'=f/\xi$ belongs to $C^2_b$, so $\Psi$ is $C^3$ and increasing, $\Psi(0)=0$, and
\begin{equation}\label{eq:Psi-bounds}
\Psi'_-:=\frac{f_-}{\xi_+}\le\Psi'\le\Psi'_+:=\frac{f_+}{\xi_-},\qquad\Psi'_-|y-y'|\le|\Psi(y)-\Psi(y')|\le\Psi'_+|y-y'| .
\end{equation}
Put
\[
\ftil:=f\circ\Psi^{-1}.
\]
With a slight abuse of notation, we write $g(\zeta):=\ftil(\zeta)^2$ for $\zeta\in\R$, so that $g(\zeta)=g(y)$ when $\zeta=\Psi(y)$; it will always be clear from the argument which variable is meant. Define the factor coefficients and the factor potential
\[
\sY:=\ftil=(\Psi'\xi)\circ\Psi^{-1},\qquad\aY:=(\sY)^2=g,\qquad\bY:=\big(\Psi'b+\tfrac12\Psi''\xi^2\big)\circ\Psi^{-1},
\]
\begin{equation}\label{eq:V-def}
V(\zeta):=-\log\aY(\zeta)+\int_0^\zeta\frac{2\bY}{\aY}(y)\dd y .
\end{equation}
Up to normalisation, $e^V$ is the stationary density of $\cA^Y=\frac12\aY\partial^2+\bY\partial$, since $(\frac12\aY e^V)'=\bY e^V$. By It\^o's formula, $\zeta_t=\Psi(Y_t)$ solves $\dd\zeta_t=\bY(\zeta_t)\dd t+\sY(\zeta_t)\dd B_t$ when $Y$ solves the factor equation of \cref{thm:main}; \cref{lem:change} states the converse that we need.

\begin{lemma}[Factor coefficients]\label{lem:factorcoef}
\begin{enumerate}[label=(\roman*)]
\item $\ftil\in C^2_b$. Hence $\aY=g\in C^2_b$ with $g\ge g_-$, and $\bY\in C^1$ with $|\bY(\zeta)|\le C(1+|\zeta|)$.
\item With $U$ from \ref{A3} and $y=\Psi^{-1}(\zeta)$,
\[
V(\zeta)=U(y)-\log\big(\Psi'(y)\xi(y)^2\big)-\log\Psi'(0).
\]
Consequently $V\in C^1$, $|V'(\zeta)|\le C(1+|\zeta|)$, and, with $c_\star:=c_U/(\Psi'_+)^2$,
\begin{equation}\label{eq:V-bounds}
-C(1+\zeta^2)\le V(\zeta)\le C-c_\star\zeta^2\qquad(\zeta\in\R).
\end{equation}
\end{enumerate}
\end{lemma}

The proof is a direct computation with the chain rule and is given in \cref{app:aux}.

\begin{remark}[On the factor assumption]\label{rem:factor}
The factor dynamics enter the rest of the paper only through \cref{lem:factorcoef}: a transformed volatility $\sY=\ftil$, a transformed drift $\bY$ of linear growth, and the bounds \eqref{eq:V-bounds} on the potential. The upper bound in \eqref{eq:V-bounds}, and hence the potential condition in \ref{A3}, is used only in \cref{lem:factor}(iii), to bound the normalisation of the discrete stationary law; the factor moment bounds of \cref{lem:factor}(v) are on the finite horizon and do not use it. 
\end{remark}

\section{The approximating Markov chains}\label{sec:scheme}

Here, we define continuous-time Markov chains that will later be shown to converge weakly to a solution
of the calibrated system as the mesh width goes to zero. We first work on tori in both the spot and factor
directions to avoid tail effects and separately control the error of the implicit truncation.

Throughout this section $n$ is fixed and large; we often drop it from the notation. For a generator (rate matrix) $\LL$ on a finite or countable set we write $(\LL\phi)(x)=\sum_y\LL(x,y)(\phi(y)-\phi(x))$ for its action on functions and $(p\LL)(y)=\sum_xp(x)\LL(x,y)$ for its action on measures, so that $\sum_y(p\LL)(y)\phi(y)=\sum_xp(x)(\LL\phi)(x)$.

\subsection{Parameters and the torus}\label{sec:parameters}
Let $h=h_n\downarrow0$ and put
\[
\delta:=c_\delta h,\qquad N:=\lceil h^{-2}\rceil,\qquad P:=2Nh,\qquad N_Y:=\lceil\delta^{-3/2}\rceil,\qquad\PY:=2N_Y\delta,
\]
with a constant $c_\delta>0$. In the base case any value will do; for correlated noises $c_\delta$ is fixed by the stencil (\cref{def:design}). Then $P\ge2/h$, so $P\to\infty$, and $P/h=2N$ is an even integer. The spot lives on the torus $\T:=h\Z/P\Z$, which has $2N$ points; we identify it with the fundamental domain $h\Z\cap[-P/2,P/2)$ and write $z\bmod P$ for the representative of $z\in h\Z$ in this domain. Note that $|z\bmod P|\le|z|$.

The factor is treated in the same way. We have $2\delta^{-1/2}\le\PY\le2\delta^{-1/2}+2\delta$, so $\PY\to\infty$ and, for $n$ large, $\delta\PY\le3\delta^{1/2}\to0$. The factor lives on the torus $\Y:=\delta\Z/\PY\Z$, which has $2N_Y$ points; we identify it with $\delta\Z\cap[-\PY/2,\PY/2)$ and write $\zeta\bmod\PY$ for the representative of $\zeta$ in $[-\PY/2,\PY/2)$, for $\zeta\in\delta\Z$ and, more generally, for real $\zeta$. For $\zeta\in\Y$, $|\zeta|$ denotes the modulus of the representative, so that $|\zeta|\le\PY/2$; and $|\zeta\bmod\PY|\le|\zeta|$ for $\zeta\in\R$. Shifts $\zeta\mapsto\zeta\pm l\delta$ on $\Y$ are understood mod $\PY$; they are bijections of $\Y$.

With $P\approx2/h$, the mass that the spot torus ``wraps around'' is of order $h^2$ (\cref{lem:lift}), and vanishes in the limit in \cref{sec:limit}. For the factor torus there are two constraints: $\delta\PY\to0$, which keeps the factor rates close to their leading part (\cref{lem:factor}(ii)), and $\PY^{-2}=O(\delta)$, which makes the wrapped mass of order $\delta$ (\cref{lem:lift}(e)). The choice $\PY\approx2\delta^{-1/2}$ satisfies both.

Fix a cut-off $\chi\in C^\infty(\R)$ with $0\le\chi\le1$, $\chi=1$ on $[-\frac14,\frac14]$ and $\chi=0$ off $[-\frac38,\frac38]$, and define for $|z|<P/2$
\[
c_n(t,z):=\chi(z/P)\,c(t,z)+1-\chi(z/P),\qquad a_n(t,z):=\chi(z/P)\,a(t,z).
\]
Since $\chi(z/P)=0$ for $|z|\ge3P/8$, $c_n=1$ and $a_n=0$ near $\pm P/2$, so their $P$-periodic extensions are Lipschitz in $z$; in $t$, $c_n$ is continuous and $a_n$ is measurable. We use the same names for these extensions. Since $a(t,\cdot)$ is defined for almost every $t$ (\cref{sec:lamperti}), so are $a_n$ and the rates below. Statements which are uniform in $t$ are understood for almost every $t$, suprema and minima over $t$ are essential ones, and differential identities and inequalities for the laws of the chains hold for almost every $t$; all functions of $t$ to which they are applied are Lipschitz, or locally Lipschitz on $(0,T]$, so that they can be integrated. If $\partial_t\sigma_{\rm Dup}$ is continuous, these qualifications are not needed.

The properties of these coefficients are collected in \cref{lem:cutoff} (\cref{app:cutoff}): $c_n=c$ and $a_n=a$ on $|z|\le P/4$; $c_n$ is bounded and $|a_n(t,z)|\le C_a|z|$, uniformly in $n$; and $c_n$, $a_n$ are Lipschitz in $z$, uniformly in $n$ and $t$. We write
\[
M:=\sup_n\big(\tfrac14\|\partial_zc_n\|_\infty+\|\partial_za_n\|_\infty\big)<\infty .
\]

\subsection{Spot rates}\label{sec:spotrates}

In the variable $z$, the spot part of the generator \eqref{eq:A-eta} is
\begin{equation}\label{eq:spot-generator}
s\,\Big(\frac12\,\phi_{zz}-\frac c2\,\phi_z\Big)+a\,\phi_z,\qquad s=\frac{g(\zeta)}\eta .
\end{equation}
Its two terms are of a different nature. The first is the diffusion of the spot in the Lamperti variable. It is multiplied by the ratio $s$, which depends on the unknown law through $\eta$, and of which we know a priori only that $1/G\le s\le G$. The second is a transport term. It comes from the dependence of the Lamperti transform on time, that is, from the motion of the mesh in the log-spot (\cref{sec:lamperti}), and it is not multiplied by $s$. For $s\equiv1$, \eqref{eq:spot-generator} is the generator of the Dupire diffusion.

We discretise the two terms separately, on the lattice $h\Z$, with moves to the nearest neighbours $z\pm h$ only, and with the periodic coefficients $c_n$ and $a_n$ of \cref{sec:parameters}. We write $\iota=\pm$ for the direction of a move, and
\[
\partial^\pm_h\phi(z):=\pm\frac{\phi(z\pm h)-\phi(z)}h,\qquad\partial^0_h:=\tfrac12\big(\partial^+_h+\partial^-_h\big),\qquad\partial^+_h\partial^-_h\phi(z)=\frac{\phi(z+h)-2\phi(z)+\phi(z-h)}{h^2}
\]
for the forward and backward, the centred, and the second difference quotients.

\paragraph{The diffusion term: centred differences.}
We discretise $\frac12\phi_{zz}-\frac12c_n\phi_z$ by centred differences:
\begin{equation}\label{eq:alpha}
\frac12\,\partial^+_h\partial^-_h\phi-\frac{c_n}2\,\partial^0_h\phi=\sum_{\iota=\pm}\alpha^\iota\,\big(\phi(z+\iota h)-\phi(z)\big),\qquad\alpha^\pm(t,z):=\frac1{2h^2}\mp\frac{c_n(t,z)}{4h}.
\end{equation}
Since $c_n$ is bounded uniformly in $n$ (\cref{lem:cutoff}), we have $h\|c_n\|_\infty\le1$ for $n$ large, and then $\frac14h^{-2}\le\alpha^\pm\le\frac34h^{-2}$.

\paragraph{The transport term: centred differences up to a cap, upwind differences for the excess.}
Centred differences for $a_n\phi_z$ give $a_n\partial^0_h\phi$, in which $\phi(z\pm h)-\phi(z)$ has the coefficient $\pm a_n/(2h)$. One of the two is negative. In the nonlinear chain, the move from $z$ to $z\pm h$ will have the rate $s\,\alpha^\pm$ plus this coefficient (\cref{sec:nonlinear}), and a rate must not be negative, however small $s\ge1/G$ is. Centred differences are therefore admissible only where $|a_n|/(2h)\le\min(\alpha^+,\alpha^-)/G$, roughly $h|a_n|\le1/G$. This is the usual bound on the mesh P\'eclet number, with the smallest possible value of the diffusion coefficient. But $a_n$ grows linearly, $|a_n(t,z)|\le C_a|z|$, and the bound fails at a distance of order $1/h$ from the origin.
For a scheme that locally switches between upwind and central differences for nonlinear PDEs see \cite{WF08}.

We instead fix a \emph{centring parameter} $\theta\in[0,1)$, define the \emph{cap}
\begin{equation}\label{eq:abar}
\bar a:=\frac\theta G\,\Big(\frac1h-\frac{\|c_n\|_\infty}2\Big),
\end{equation}
and split the drift into its part below the cap and the excess:
\[
a_n=a^{\rm c}+a^{\rm u},\qquad a^{\rm c}:=\max\big(-\bar a,\min(a_n,\bar a)\big),\qquad a^{\rm u}:=a_n-a^{\rm c}.
\]
Thus $a^{\rm c}=a_n$ and $a^{\rm u}=0$ where $|a_n|\le\bar a$. Both parts have the sign of $a_n$, and $|a^{\rm c}|=\min(|a_n|,\bar a)$, $|a^{\rm u}|=(|a_n|-\bar a)^+$. The part $a^{\rm c}$ is discretised by centred differences and the part $a^{\rm u}$ by upwind differences:
\begin{equation}\label{eq:beta}
a^{\rm c}\,\partial^0_h\phi+(a^{\rm u})^+\,\partial^+_h\phi-(a^{\rm u})^-\,\partial^-_h\phi=\sum_{\iota=\pm}\beta^\iota\,\big(\phi(z+\iota h)-\phi(z)\big),\qquad\beta^\pm(t,z):=\pm\frac{a^{\rm c}}{2h}+\frac{(\pm a^{\rm u})^+}h,
\end{equation}
where $x^+=\max(x,0)$ and $x^-=\max(-x,0)$. Written out in the three possible cases (see also \cref{fig:beta}):
\begin{center}
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{lccc}
\toprule
& $|a_n|\le\bar a$ & $a_n>\bar a$ & $a_n<-\bar a$\\
& centred & centred and upwind & centred and upwind\\\midrule
$\beta^+$ & $\dfrac{a_n}{2h}$ & $\dfrac{\bar a}{2h}+\dfrac{a_n-\bar a}h$ & $-\dfrac{\bar a}{2h}$\\
$\beta^-$ & $-\dfrac{a_n}{2h}$ & $-\dfrac{\bar a}{2h}$ & $\dfrac{\bar a}{2h}+\dfrac{|a_n|-\bar a}h$\\[1ex]
\bottomrule
\end{tabular}
\end{center}
For $\theta=0$ the cap is zero and the scheme is the upwind scheme, $\beta^\pm=(\pm a_n)^+/h\ge0$. For $\theta>0$, the coefficient against the direction of the drift is negative, but it is never less than $-\bar a/(2h)$, and by \eqref{eq:abar}
\[
\frac{\bar a}{2h}=\frac\theta G\,\alpha_*\le\frac\theta G\,\alpha^\pm,\qquad\alpha_*:=\min_{\iota,t,z}\alpha^\iota(t,z)=\frac1{2h^2}-\frac{\|c_n\|_\infty}{4h} .
\]
The cap is chosen such that a negative $\beta^\pm$ uses up at most the fraction $\theta$ of the smallest possible diffusion rate $\alpha^\pm/G$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=0.8cm,>=stealth]
\fill[gray!12] (-1,-0.9) rectangle (1,2.9);
\draw[->,gray] (-3.5,0)--(3.7,0) node[right,black]{$a_n$};
\draw[->,gray] (0,-0.9)--(0,1.9);
\draw[gray,densely dotted] (-3.4,-0.5)--(3.4,-0.5);
\node[gray,anchor=west] at (3.4,-0.55) {\small$-\bar a/2$};
\draw (1,0.08)--(1,-0.08); \node[anchor=north west,inner sep=2pt] at (1,-0.52) {\small$\bar a$};
\draw (-1,0.08)--(-1,-0.08); \node[anchor=north east,inner sep=2pt] at (-1,-0.52) {\small$-\bar a$};
\draw[very thick] (-3.3,-0.5)--(-1,-0.5)--(1,0.5)--(3.3,2.8) node[right,inner sep=2pt]{$h\beta^+$};
\draw[very thick,densely dashed] (3.3,-0.5)--(1,-0.5)--(-1,0.5)--(-3.3,2.8) node[left,inner sep=2pt]{$h\beta^-$};
\node at (0,2.5) {\small centred};
\node at (2.35,0.45) {\small slope $1$};
\node at (-2.35,0.45) {\small slope $-1$};
\end{tikzpicture}
\caption{The drift coefficients $h\beta^+$ (solid) and $h\beta^-$ (dashed) as functions of the drift $a_n$. Between $-\bar a$ and $\bar a$ the scheme is centred (slopes $\pm\frac12$); outside, the excess over the cap is treated by upwind differences.}\label{fig:beta}
\end{figure}

\paragraph{The scheme in the spot direction.}
The numbers
\[
\lambda^\iota:=\alpha^\iota+\beta^\iota
\]
are the rates of the moves $z\to z+\iota h$ of a linear chain $\LL^Z_t$ on the lattice, which approximates the Dupire diffusion; in the nonlinear chain these moves will have the rates $s\,\alpha^\iota+\beta^\iota$ (\cref{sec:nonlinear}). Since $x^+\partial^+_h-x^-\partial^-_h=x\,\partial^0_h+\frac12h|x|\,\partial^+_h\partial^-_h$ for every number $x$, the two generators can also be written as
\begin{equation}\label{eq:fd-form}
\sum_{\iota=\pm}\big(s\,\alpha^\iota+\beta^\iota\big)\big(\phi(z+\iota h)-\phi(z)\big)=\frac12\,\Big(s+h\big(|a_n|-\bar a\big)^+\Big)\,\partial^+_h\partial^-_h\phi+\Big(a_n-\frac{s\,c_n}2\Big)\,\partial^0_h\phi ,
\end{equation}
with $s=1$ for the linear chain. In other words, the scheme is the centred scheme for \eqref{eq:spot-generator} with an artificial diffusion $h(|a_n|-\bar a)^+$, which is present only where the drift exceeds the cap. Because $|a_n|\le C_a|z|$, there is none on $|z|\le\bar a/C_a$, an interval whose length is of order $\theta/h$.

The rest of the paper uses the rates through the following properties.

\begin{lemma}[Spot rates]\label{lem:spotrates}
Let $n$ be so large that $h\|c_n\|_\infty\le1$. Then, at all $t$, $z$, $z'$ and for $\iota=\pm$:
\begin{enumerate}[label=(\roman*)]
\item \emph{Drift coefficients.}
\begin{equation}\label{eq:beta-bounds}
|\beta^+|+|\beta^-|=\frac{|a_n|}h,\qquad(\beta^\iota)^-\le\frac{\bar a}{2h}\le\frac{\theta\,\alpha^\iota}G,\qquad|\beta^\iota(t,z)-\beta^\iota(t,z')|\le\frac{|a_n(t,z)-a_n(t,z')|}h .
\end{equation}
\item \emph{Positivity.} For every number $s\ge1/G$,
\begin{equation}\label{eq:lambda-lower}
s\,\alpha^\iota+\beta^\iota\ge(1-\theta)\,s\,\alpha^\iota\ge\frac{(1-\theta)\,s}{4h^2},\qquad\text{in particular}\qquad\lambda^\iota\ge(1-\theta)\,\alpha^\iota\ge\frac{1-\theta}{4h^2}.
\end{equation}
\item \emph{Moments.}
\begin{equation}\label{eq:spot-moments}
\sum_\iota\iota h\,\alpha^\iota=-\tfrac12c_n,\qquad\sum_\iota h^2\alpha^\iota=1,\qquad\sum_\iota\iota h\,\beta^\iota=a_n,\qquad\sum_\iota h^2\beta^\iota=h|a^{\rm u}|\le h|a_n| .
\end{equation}
\item \emph{Lipschitz continuity.} $|\lambda^\iota(t,z)-\lambda^\iota(t,z')|\le M|z-z'|/h$, with the constant $M$ of \cref{lem:cutoff}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $a_n\ge0$ at $(t,z)$; the other case is symmetric. Then $\beta^+=a^{\rm c}/(2h)+a^{\rm u}/h\ge0$ and $\beta^-=-a^{\rm c}/(2h)\le0$, so that $|\beta^+|+|\beta^-|=(a^{\rm c}+a^{\rm u})/h=a_n/h$ and $(\beta^-)^-=a^{\rm c}/(2h)\le\bar a/(2h)$. The bound $\bar a/(2h)\le\theta\alpha^\iota/G$ was shown above. For the last bound, note that the cap $\bar a$ is a constant, and that, as functions of the number $a_n$, $\beta^+$ is nondecreasing and $\beta^-$ is nonincreasing, both piecewise linear with slopes between $-1/h$ and $1/h$ (see the table, or \cref{fig:beta}).

(ii) By (i) and $1/G\le s$, $\beta^\iota\ge-\theta\alpha^\iota/G\ge-\theta s\alpha^\iota$, and $\alpha^\iota\ge\frac14h^{-2}$. The value $s=1$ is admissible because $G\ge1$.

(iii) This is read off from \eqref{eq:alpha} and \eqref{eq:beta}: $h(\alpha^+-\alpha^-)=-\frac12c_n$, $h^2(\alpha^++\alpha^-)=1$, $h(\beta^+-\beta^-)=a^{\rm c}+a^{\rm u}$ and $h^2(\beta^++\beta^-)=h\big((a^{\rm u})^++(a^{\rm u})^-\big)$.

(iv) By \eqref{eq:alpha}, $|\alpha^\iota(t,z)-\alpha^\iota(t,z')|\le\|\partial_zc_n\|_\infty|z-z'|/(4h)$, and by (i), $|\beta^\iota(t,z)-\beta^\iota(t,z')|\le\|\partial_za_n\|_\infty|z-z'|/h$.
\end{proof}

Property (ii) is the reason for the cap: all rates of the nonlinear chain will be nonnegative, with a margin $1-\theta$, whatever the value of $s$. By (iii), the rates are locally consistent in the sense of \cite{KD01} with the drift $a_n-\frac12c_n$ and the variance $1$ of the Dupire diffusion, up to the artificial diffusion $h|a^{\rm u}|$ of \eqref{eq:fd-form}. Property (iv) is used for the regularity of the solution of the linear chain in \cref{sec:dupire}. The lemma and its proof remain valid if the cap $\bar a$ in the definition of $a^{\rm c}$ is replaced by any smaller nonnegative number.

\paragraph{Wider steps.}
\Cref{sec:dupire,sec:entropy,sec:compact,sec:limit} are written for a slightly larger family of rates, which is needed only for the wide stencils of \cref{sec:designs}; on a first reading one may ignore it. There the second difference in \eqref{eq:alpha} is spread over steps of several sizes. Let $\cK\subset\N$ be a finite set with $1\in\cK$, carrying weights $w_k>0$ with $\sum_kw_k=1$, and put $K_1:=\max\cK$. The moves $z\to z+\iota kh$, $k\in\cK$, have the rates $\lambda^\iota_k:=\alpha^\iota_k+\beta^\iota\1_{k=1}$ in the linear chain and $s\,\alpha^\iota_k+\beta^\iota\1_{k=1}$ in the nonlinear chain, where
\begin{gather*}
\alpha^\iota_1(t,z):=\frac{w_1}{2h^2}-\iota\,\frac{c_n(t,z)}{4h},\qquad\alpha^\iota_k:=\frac{w_k}{2k^2h^2}\quad(k\ge2),\\
\bar a:=\frac\theta G\,2h\,\alpha_*,\qquad\alpha_*:=\min_{\iota,t,z}\alpha^\iota_1(t,z)=\frac{w_1}{2h^2}-\frac{\|c_n\|_\infty}{4h},
\end{gather*}
and $\beta^\iota$ is given by \eqref{eq:beta} as before. This section is the case $\cK=\{1\}$, $w_1=1$. For $n$ so large that $h\|c_n\|_\infty\le w_1$, \cref{lem:spotrates} holds with $\alpha^\iota_1$, $\lambda^\iota_1$ in place of $\alpha^\iota$, $\lambda^\iota$, with $w_1/(4h^2)$ in place of $1/(4h^2)$ in \eqref{eq:lambda-lower}, and with $\sum_{k,\iota}\iota kh\,\alpha^\iota_k=-\frac12c_n$ and $\sum_{k,\iota}(kh)^2\alpha^\iota_k=\sum_kw_k=1$ in \eqref{eq:spot-moments}. Moreover, with the reference rates $\alpha^{\rm ref}_k:=w_k/(2k^2h^2)$,
\begin{equation}\label{eq:alpha-ref}
\tfrac12\alpha^{\rm ref}_k\le\alpha^\iota_k\le2\alpha^{\rm ref}_k\qquad\text{for all }k,\iota,t,z .
\end{equation}

\subsection{The factor chain}\label{sec:factorchain}

Let $V$ be the factor potential \eqref{eq:V-def}. By \cref{lem:factorcoef}(ii), $V\in C^1$, $|V'(\zeta)|\le C(1+|\zeta|)$, and $V$ satisfies \eqref{eq:V-bounds}. As for the spot, we first make the coefficients periodic. With the cut-off $\chi$ of \cref{sec:parameters}, define for $|\zeta|\le\PY/2$
\[
g_n(\zeta):=\chi(\zeta/\PY)\,g(\zeta)+\big(1-\chi(\zeta/\PY)\big)g_-,\qquad
V_n(\zeta):=\chi(\zeta/\PY)\,V(\zeta)-\big(1-\chi(\zeta/\PY)\big)\frac{c_\star\PY^2}{\pi^2}\sin^2\frac{\pi\zeta}{\PY}.
\]
Since $\chi(\zeta/\PY)=0$ for $|\zeta|\ge3\PY/8$, near $\pm\PY/2$ we have $g_n=g_-$ and $V_n=-c_\star\PY^2\pi^{-2}\sin^2(\pi\zeta/\PY)$, so the $\PY$-periodic extensions of $g_n$ and $V_n$ are $C^2$ and $C^1$, respectively. We use the same names for these extensions. The second term of $V_n$ keeps the potential confining up to the seam of the torus.

By \cref{lem:cutoffY} (\cref{app:cutoff}), $g_n=g$ and $V_n=V$ on $|\zeta|\le\PY/4$, $g_-\le g_n\le g_+$, the first two derivatives of $g_n$ are bounded uniformly in $n$, and on one period $V_n$ satisfies the bounds \eqref{eq:V-bounds} of $V$, with the constant $c'_\star:=4c_\star/\pi^2$ in place of $c_\star$.

Let $\cL\subset\N$ be a finite set of factor step sizes with $1\in\cL$, carrying weights $v_l>0$ with $\sum_lv_l=1$, and put $L_1:=\max\cL$; as for the spot, $\cL=\{1\}$ suffices except for the wide stencils of \cref{sec:designs}. For $\iota=\pm$, $l\in\cL$ and \emph{all} $\zeta\in\R$ define
\[
u^\iota_l(\zeta):=\frac{v_l}{2l^2\delta^2}\,g_n\big(\zeta+\tfrac{\iota l\delta}2\big)\,e^{\frac12(V_n(\zeta+\iota l\delta)-V_n(\zeta))},\qquad\bar u_l:=\frac{v_l}{2l^2\delta^2}.
\]
These functions are $\PY$-periodic. The factor chain $\LL^Y$ on the torus $\Y$ jumps from $\zeta$ to $\zeta+\iota l\delta$ at rate $u^\iota_l(\zeta)$; for $n$ large, $N_Y>L_1$ and these moves are distinct. The torus has no boundary, and no moves are removed. The \emph{lifted factor chain} on $\delta\Z$ jumps from $\bar\zeta$ to $\bar\zeta+\iota l\delta$ at the same rate $u^\iota_l(\bar\zeta)$; if $\bar\zeta_t$ is a lifted factor chain, then $\bar\zeta_t\bmod\PY$ runs $\LL^Y$. The rates are ``square-root'' rates: $u^\iota_l(\zeta)$ is a midpoint diffusion coefficient times $\sqrt{e^{V_n(\zeta+\iota l\delta)}/e^{V_n(\zeta)}}$, as in the square-root approximation of Fokker--Planck operators \cite{LFW13,Hei18}. Define the discrete drift and diffusion coefficients
\[
b^{Y,n}(\zeta):=\sum_{l,\iota}\iota l\delta\,u^\iota_l(\zeta),\qquad a^{Y,n}(\zeta):=\sum_{l,\iota}(l\delta)^2u^\iota_l(\zeta),
\]
which are also $\PY$-periodic.

\begin{lemma}[Factor chain]\label{lem:factor}
For $n$ large:
\begin{enumerate}[label=(\roman*)]
\item $\LL^Y$ is reversible with respect to $\gbar(\zeta):=e^{V_n(\zeta)}/\sum_{\Y}e^{V_n}$; in particular $\gbar\LL^Y=0$.
\item For $\zeta\in\Y$ and $|x|\le L_1\delta$: $|V_n(\zeta+x)-V_n(\zeta)|\le C|x|(1+|\zeta|)\le CL_1\delta^{1/2}$. Hence, for $\zeta\in\Y$ and $l\in\cL$,
\[
\Big|\frac{\gbar(\zeta\pm l\delta)}{\gbar(\zeta)}-1\Big|\le Cl\delta(1+|\zeta|)\le Cl\delta^{1/2},\qquad u^\pm_l(\zeta)\in\bar u_l\,g_n(\zeta)\big[1-Cl\delta^{1/2},\,1+Cl\delta^{1/2}\big].
\]
In particular $\gbar(\zeta\pm l\delta)/\gbar(\zeta)\in[C^{-1},C]$.
\item $\log\gbar(\zeta)\ge\log\delta-C(1+\zeta^2)$ on $\Y$.
\item $a^{Y,n}\le C$ and $|b^{Y,n}(\zeta)|\le C(1+|\zeta|)$ on $\Y$. Moreover $b^{Y,n}\to\bY$ and $a^{Y,n}\to\aY$ uniformly on compacts, and for every $\phi\in C^3_c(\R)$
\[
\sup_{\bar\zeta\in\delta\Z}\Big|\sum_{l,\iota}u^\iota_l(\bar\zeta)\big(\phi(\bar\zeta+\iota l\delta)-\phi(\bar\zeta)\big)-\big(\tfrac12\aY\phi''+\bY\phi'\big)(\bar\zeta)\Big|\to0 .
\]
\item Let $\bar\zeta_0$ be $\Psi(Y_0)$ rounded to the nearest point of $\delta\Z$, let $\bar\zeta_t$ be the lifted factor chain started from $\bar\zeta_0$, and put $\zeta_t:=\bar\zeta_t\bmod\PY$ and $\pi_t:=\Law(\zeta_t)$. Then
\[
\sup_n\E\sup_{t\le T}|\bar\zeta_t|^2\le C(1+\E Y_0^2),\qquad\sup_n\sup_{t\le T}\E\zeta_t^2\le C,\qquad\P\Big(\sup_{t\le T}|\bar\zeta_t|\ge\PY/4\Big)\le C\delta .
\]
\end{enumerate}
\end{lemma}

The proof, by direct computation with the rates and a second-moment estimate for (v), is in \cref{app:aux}.

\subsection{The full nonlinear chain}\label{sec:nonlinear}

Here, we define the nonlinear chain approximating the calibrated joint dynamics with interaction
through the conditional expectation, taking care that the spot marginal exactly follows a linear chain
with the Dupire volatility as input.
The state space is $\Sst:=\T\times\Y$, which is finite; $\Delta_\Sst$ denotes the set of probability vectors on $\Sst$. For $p\in\Delta_\Sst$ put
\[
q(z):=\sum_\zeta p(z,\zeta),\quad\gamma_z:=p(z,\cdot)/q(z),\quad\eta_p(z):=\sum_\zeta g_n(\zeta)\gamma_z(\zeta)\in[g_-,g_+],\quad s(z,\zeta):=\frac{g_n(\zeta)}{\eta_p(z)},
\]
with the convention $\eta_p(z):=g_-$ if $q(z)=0$. We write $\eta$ for $\eta_p$ when $p$ is clear from the context. Thus $q$ is the spot marginal, $\gamma_z$ the conditional law of the factor given the spot, and $\eta(z)$ the discrete conditional expectation of $g_n$.

In the base case $\rho=0$ the chain has two kinds of moves. From $(z,\zeta)$ it moves as follows ($\iota=\pm$, $k\in\cK$, $l\in\cL$):
\begin{center}\small
\begin{tabular}{lll}
\toprule
move & displacement & rate\\\midrule
pure spot & $(\iota kh,0)$ & $s\,\alpha^\iota_k+\beta^\iota\1_{k=1}$\\
pure factor & $(0,\iota l\delta)$ & $u^\iota_l$\\
\bottomrule
\end{tabular}
\end{center}
The spot rates at $(z,\zeta)$ depend on $p$ only through the number $\eta_p(z)$, and the factor rates do not depend on $p$ or on $z$. We call this the \emph{base chain}. For correlated noises, joint moves are added and the pure rates are reduced (\cref{sec:corrchain}). To cover both chains at once, we extract three key properties of the rates. Apart from the entropy computations of \cref{sec:entropy,sec:corr}, no other features of the rates are used.
\begin{enumerate}[label=(T\arabic*)]
\item\label{T1} \emph{Regularity.} Every move from $(z,\zeta)$ has a displacement $(\Delta z,\Delta\zeta)\ne(0,0)$ with $\Delta z\in\{0\}\cup\{\iota kh\}$ and $\Delta\zeta\in\{0\}\cup\{\iota l\delta\}$, and its rate has the form $\Theta(t,z,\zeta,\eta_p(z))$, where $\Theta\ge0$ is, for fixed $n$, bounded, measurable in $t$ and Lipschitz in $\eta\in[g_-,g_+]$.
\item\label{T2} \emph{Positivity.} For fixed $n$, the rates of the pure unit moves $(\pm h,0)$ and $(0,\pm\delta)$ are bounded below by a positive constant.
\item\label{T3} \emph{Marginals.} The total rate of the moves with spot displacement $\iota kh$ is $s\,\alpha^\iota_k+\beta^\iota\1_{k=1}$, and the total rate of the moves with factor displacement $\iota l\delta$ is $u^\iota_l$.
\end{enumerate}
The base chain satisfies these properties. Since $s\ge g_-/g_+=1/G$, \cref{lem:spotrates}(ii) gives
\begin{equation}\label{eq:pure-lower}
s\,\alpha^\iota_1+\beta^\iota\ge(1-\theta)\,s\,\alpha^\iota_1\ge\frac{(1-\theta)w_1}{4Gh^2} .
\end{equation}
Hence \ref{T1} holds: the rates are nonnegative, $s=g_n/\eta$ is Lipschitz in $\eta\ge g_-$, and the rates $\alpha$, $\beta$, $u$ are measurable in $t$ and, on the finite state space, bounded. \ref{T2} holds by \eqref{eq:pure-lower} and $u^\iota_1>0$, and \ref{T3} is the table. Property \ref{T3} drives calibration and autonomy.

Write $\LL^n_t[p]$ for the generator with these rates, evaluated with $\eta$ computed from $p$, and consider the forward equation \eqref{eq:forward}, $\dot p_t=p_t\LL^n_t[p_t]$. The initial law $p_0$ is the law of $(\Lambda_0X_0,\Psi(Y_0))$ after rounding: $\Lambda_0X_0$ is rounded to the nearest point of $h\Z$ and reduced mod $P$, and $\Psi(Y_0)$ is rounded to the nearest point of $\delta\Z$ and reduced mod $\PY$. The linear spot chain $\LL^Z_t$ on $\T$ has rates $\lambda^\iota_k(t,z)$ for steps $\iota kh$.

\begin{lemma}[Well-posedness, calibration, autonomy]\label{lem:wellposed}
Let the rates satisfy \ref{T1}--\ref{T3}. Then the forward equation has a unique solution $p:[0,T]\to\Delta_\Sst$, which is Lipschitz in $t$ and satisfies the equation for almost every $t$, and $p_t>0$ on $\Sst$ for $t>0$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item (calibration) $q_t$ solves the linear spot chain, $\dot q=q\LL^Z_t$;
\item (autonomy) $\pi_t:=\sum_zp_t(z,\cdot)$ solves the factor chain, $\dot\pi=\pi\LL^Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Existence, uniqueness and strict positivity hold because $p\mapsto p\LL^n_t[p]$ is Lipschitz on the simplex, which is invariant, by \ref{T1}, and because unit moves connect all states, by \ref{T2}; the details are in \cref{app:aux}.

(i) By \ref{T3}, the flux from $(z,\zeta)$ to the spot position $z+\iota kh$, over all moves with this spot displacement, is $p(z,\zeta)\big(s(z,\zeta)\alpha^\iota_k(z)+\beta^\iota(z)\1_{k=1}\big)$. Summing over $\zeta$ and using $\sum_\zeta p(z,\zeta)s(z,\zeta)=q(z)\eta(z)/\eta(z)=q(z)$, which is the definition of $\eta$, the total flux from $z$ to $z+\iota kh$ is $q(z)\lambda^\iota_k(z)$. Hence $\dot q(z)=\sum_{k,\iota}\big[q(z-\iota kh)\lambda^\iota_k(z-\iota kh)-q(z)\lambda^\iota_k(z)\big]=(q\LL^Z)(z)$.

(ii) By \ref{T3}, the flux from $(z,\zeta)$ to the factor position $\zeta+\iota l\delta$, over all moves with this factor displacement, is $p(z,\zeta)u^\iota_l(\zeta)$; the total displacement rate is independent of $z$. Summing over $z$ gives $\dot\pi=\pi\LL^Y$.
\end{proof}

\subsection{Lift from torus to space}\label{sec:lift}

The analysis in \cref{sec:compact,sec:limit,sec:MI} uses processes on $h\Z\times\delta\Z$ rather than on the torus. Throughout this subsection the rates satisfy \ref{T1}--\ref{T3}. Let $p=p^n$ be the solution of \cref{lem:wellposed} and $\eta^n(t,z)$ the corresponding conditional expectations. The \emph{lifted chain} is the time-inhomogeneous linear Markov chain $\bX^n_t=(\bar Z^n_t,\bar\zeta^n_t)$ on $h\Z\times\delta\Z$ whose rate for a displacement $(\Delta z,\Delta\zeta)$ from $(\bar z,\bar\zeta)$ is the rate of the chain of \cref{sec:nonlinear} at $(\bar z\bmod P,\bar\zeta\bmod\PY)$, computed with $\eta=\eta^n(t,\bar z\bmod P)$. Its initial value is $\bar Z^n_0:=$ $\Lambda_0X_0$ rounded to $h\Z$ (not reduced mod $P$) and $\bar\zeta^n_0:=$ $\Psi(Y_0)$ rounded to $\delta\Z$ (not reduced mod $\PY$). By \ref{T3}, the factor component $\bar\zeta^n$ is the lifted factor chain of \cref{lem:factor}(v). We write $\zeta^n_t:=\bar\zeta^n_t\bmod\PY$; since the rates are $\PY$-periodic in $\bar\zeta$, the pair $(\bar Z^n,\zeta^n)$ is the Markov chain on $h\Z\times\Y$ with the rates of the chain at $(\bar z\bmod P,\zeta)$. The lifted linear spot chain $\bar Z^{\circ,n}$ on $h\Z$ is defined in the same way from $\LL^Z$, with the same initial value.

The rates are $P$-periodic in $\bar z$ and $\PY$-periodic in $\bar\zeta$, and for fixed $n$ they are bounded, by \ref{T1}; indeed $\alpha\le C/h^2$, $|\beta|\le C_aP/h$ by \cref{lem:cutoff} and \eqref{eq:beta-bounds}, and $u^\iota_l\le C/\delta^2$ by \cref{lem:factor}(ii). Since $\eta^n$ is a fixed deterministic function, the lifted chain is a linear time-inhomogeneous chain with bounded rates, hence well defined and unique in law as the Markov process with these rates \cite[Ch.~4]{EK86}; the same holds for $(\bar Z^n,\zeta^n)$.

\begin{lemma}[Lift  estimates]\label{lem:lift}
\begin{enumerate}[label=(\alph*)]
\item $\Law(\bar Z^n_t\bmod P,\zeta^n_t)=p^n_t$ and $\Law(\bar Z^{\circ,n}_t\bmod P)=q^n_t$ for all $t$.
\item $\sup_n\E\sup_{t\le T}|\bar Z^n_t|^2\le C(1+\E X_0^2)$, and the same holds for $\bar Z^{\circ,n}$.
\item (Wrapped mass.) For all $t$, $\P(|\bar Z^n_t|\ge P/2)\le Ch^2$. Hence, for every bounded $F$ on $h\Z\times\Y$ that vanishes for $\bar z\notin[-P/2,P/2)$,
\[
\Big|\E F(\bar Z^n_t,\zeta^n_t)-\sum_{(z,\zeta)\in\Sst}F(z,\zeta)\,p^n_t(z,\zeta)\Big|\le2\|F\|_\infty\P(|\bar Z^n_t|\ge P/2)\le Ch^2\|F\|_\infty,
\]
with $\T$ identified with $h\Z\cap[-P/2,P/2)$. The same holds for $\bar Z^{\circ,n}$ and $q^n_t$.
\item $\P(\bar Z^n_t=\bar z)\le q^n_t(\bar z\bmod P)$ for every $\bar z\in h\Z$.
\item (Wrapped factor mass.) $\P\big(\sup_{t\le T}|\bar\zeta^n_t|\ge\PY/4\big)\le C\delta$. Off this event, $\zeta^n_t=\bar\zeta^n_t$ and $g_n(\zeta^n_t)=g(\bar\zeta^n_t)$ for all $t\le T$.
\end{enumerate}
\end{lemma}

The proof is a standard moment estimate and is given in \cref{app:aux}.

\begin{lemma}[Tightness]\label{lem:tight}
Under \cref{ass}, and for rates satisfying \ref{T1}--\ref{T3}, the laws of the lifted processes $\bX^n=(\bar Z^n,\bar\zeta^n)$ are tight in $D([0,T];\R^2)$, and those of the lifted linear spot chains $\bar Z^{\circ,n}$ are tight in $D([0,T];\R)$. In both cases every limit point is supported on continuous paths.
\end{lemma}

The proof, via Aldous' criterion, is also in \cref{app:aux}.

\paragraph{The approximation in the original variables.}
Let $\bar\eta^n(t,\cdot)$ be the piecewise constant interpolation of $\eta^n(t,\cdot)$ on the cells $[z,z+h)$, $z\in h\Z\cap[-P/2,P/2)$, extended $P$-periodically to $\R$, so that $\bar\eta^n(t,\bar z+u)=\eta^n(t,\bar z\bmod P)$ for $\bar z\in h\Z$ and $u\in[0,h)$. The Markov chain approximation of \cref{thm:main} and its leverage function are the lifted chain and its leverage denominator in the original variables,
\begin{equation}\label{eq:orig-chain}
S^n_t:=\exp\big(\Lambda_t^{-1}(\bar Z^n_t)\big),\qquad Y^n_t:=\Psi^{-1}(\bar\zeta^n_t),\qquad\ell^n(t,S):=\frac{\sigma_{\rm Dup}(t,S)}{\sqrt{\bar\eta^n\big(t,\Lambda_t(\log S)\big)}} .
\end{equation}
The process $(S^n,Y^n)$ has c\`adl\`ag paths. It takes values in the image of the lattice under the inverse transforms, a mesh which moves in time in the spot direction; between the jumps of $\bar Z^n$, $S^n$ follows the motion of this mesh.

\section{Convergence of spot marginals to Dupire density}\label{sec:dupire}

Here, we show that the spot marginals $q^n_t$ of the nonlinear chain converge to a continuous, strictly positive function which is the density
of the law of Dupire's model \eqref{eq:LVspot}.

By \cref{lem:wellposed}(i), $q^n_t$ solves the linear chain $\dot q=q\LL^Z_t$ on $\T$. The analysis in this section solely uses this linear chain. Under $\LL^Z_t$ the unit steps have rates $\lambda^\iota_1\ge(1-\theta)w_1/(4h^2)>0$ in both directions, by \eqref{eq:lambda-lower}, so $q_t>0$ on $\T$ for $t>0$ (by the argument in the proof of \cref{lem:wellposed}).

\subsection{A lattice Fisher information bound}

For a positive probability vector $q$ on $\T$, $k\in\cK$ and $\iota=\pm$, define
\[
\cI^{(k),\iota}(q):=\sum_{z\in\T}\frac{\big(q(z+\iota kh)-q(z)\big)^2}{k^2h^2\,q(z)},\qquad\bI(t):=\sum_{k\in\cK,\,\iota=\pm}\cI^{(k),\iota}(q_t).
\]
For probability vectors $\mu,\nu$ with $\nu>0$, the $\chi^2$-distance is $\chi^2(\mu|\nu):=\sum(\mu-\nu)^2/\nu=\sum\mu^2/\nu-1$. Thus $k^2h^2\cI^{(k),\iota}(q)=\chi^2(q(\cdot+\iota kh)\,|\,q)$ is the $\chi^2$-distance between $q$ and its shift by $\iota kh$, and $\cI^{(k),\iota}$ is this distance per squared shift length. For a smooth density, $\cI^{(k),\iota}$ is a lattice version of the Fisher information $\int(\partial_zq)^2/q$.

\begin{lemma}[Lattice Riccati inequality]\label{lem:riccati}
There is a constant $C_\bI$, which depends only on the step weights, on $\theta$ and on the constant $M$ of \cref{lem:cutoff}, such that for $n$ large, every initial law $q_0$ on $\T$, every $k\in\cK$, $\iota=\pm$ and $t\in(0,T]$,
\[
\cI^{(k),\iota}(q_t)\le C_\bI\big(1+t^{-1}\big).
\]
In particular $\bI(t)\le C(1+t^{-1})$, with $C$ independent of $n$ and of $q_0$. If moreover $q_0>0$ on $\T$, then
\[
\cI^{(k),\iota}(q_t)\le\max\big(\cI^{(k),\iota}(q_0),\,C_\bI\big)\qquad\text{for all }t\in[0,T].
\]
\end{lemma}

The proof is in \cref{app:dupire}. The $\chi^2$-distance $\Upsilon$ between $q_t$ and its shift satisfies a Riccati inequality $\dot\Upsilon\le-c\,\Upsilon^2/h^2+C(h^2\Upsilon+h^2)$, because the Dirichlet form of the linear chain dominates $\Upsilon^2$ and the commutator of the generator with the shift is controlled by the Lipschitz constant of the rates.

\begin{remark}
The bound does not depend on the initial law: as for the heat equation, where the Fisher information of $q_t$ is at most $1/t$ for any initial law, the Dirichlet form dominates the square of the $\chi^2$-distance (Step 4 of the proof). This is what allows singular initial data. The Lipschitz constant $M$ of the coefficients enters only through the commutator \eqref{eq:shift-rates}.
\end{remark}

\subsection{Convergence to the Dupire density} \label{sec:densities}

Let $\varrho^n_t:=q^n_t/h$ on $\T$; this is a density with respect to the counting measure times $h$. We identify $\varrho^n_t$ with a $P$-periodic function on $h\Z$ and define its piecewise linear and piecewise constant interpolations by
\begin{equation}\label{eq:interpolants}
\hat\varrho^n_t(z+uh):=(1-u)\varrho^n_t(z)+u\,\varrho^n_t(z+h),\qquad\bar\varrho^n_t(z+uh):=\varrho^n_t(z),\qquad z\in h\Z,\ u\in[0,1).
\end{equation}
Both are $P$-periodic functions on $\R$; restricted to $[-P/2,P/2)$ they are probability densities.

\begin{corollary}[Bounded Hölder densities]\label{cor:density}
For $n$ large and $t\ge t_0>0$: $\max_\T\varrho^n_t\le C(t_0)$, and $|\varrho^n_t(z)-\varrho^n_t(z')|\le C(t_0)|z-z'|^{1/2}$ for lattice points $z,z'$. The same bounds, with a different $C(t_0)$, hold for $\hat\varrho^n_t$ at all points, and $\sup_\R|\hat\varrho^n_t-\bar\varrho^n_t|\le C(t_0)h^{1/2}$.
\end{corollary}

\begin{proof}
Let $\vartheta:=\sqrt\varrho$ and $\cI:=\cI^{(1),+}(q_t)\le C_\bI(1+t_0^{-1})$ by \cref{lem:riccati}. Since $(\sqrt x-\sqrt y)^2=(x-y)^2/(\sqrt x+\sqrt y)^2\le(x-y)^2/y$,
\begin{equation}\label{eq:sqrt-dirichlet}
\sum_z\frac{(\vartheta(z+h)-\vartheta(z))^2}{h}\le\sum_z\frac{(\varrho(z+h)-\varrho(z))^2}{h\,\varrho(z)}=\sum_z\frac{(q(z+h)-q(z))^2}{h^2q(z)}=\cI .
\end{equation}
For lattice points $z,z'$ at distance $mh$ along the shorter arc of $\T$, Cauchy--Schwarz along the $m$ steps gives $|\vartheta(z')-\vartheta(z)|\le\sqrt m\,(h\cI)^{1/2}=\sqrt{|z'-z|\,\cI}$. Since $\sum_zh\vartheta^2=1$ and an arc of length at most $1$ starting at a lattice point, with both endpoints included and $\lfloor1/h\rfloor+1$ consecutive lattice points, contains at least $1/h$ points (recall $P\ge2/h>1$), every $z$ is within distance $1$ of a lattice point $z_0$ with $\vartheta(z_0)\le1$. Hence $\vartheta\le1+\sqrt\cI$ and $\varrho\le(1+\sqrt\cI)^2$. Finally $|\varrho(z)-\varrho(z')|=|\vartheta(z)-\vartheta(z')|(\vartheta(z)+\vartheta(z'))\le2(1+\sqrt\cI)\sqrt{\cI|z-z'|}$. Linear interpolation preserves the bound and, up to a factor $3$, the Hölder constant. Finally, by \eqref{eq:interpolants}, $|\hat\varrho^n_t(z+uh)-\bar\varrho^n_t(z+uh)|=u|\varrho^n_t(z+h)-\varrho^n_t(z)|\le C(t_0)h^{1/2}$.
\end{proof}

Let $\tilde Z$ solve $\dd\tilde Z_t=\dd W_t+(a-\frac c2)(t,\tilde Z_t)\dd t$, $\tilde Z_0\sim\Lambda_0X_0$. By \cref{lem:spotcoef} the drift is measurable in $t$ and Lipschitz in $z$, uniformly in $t$, with linear growth. So this SDE has a pathwise unique strong solution \cite[Thm.~IV.3.1]{IW89}, \cite[\S5.2]{KS91}. By the Yamada--Watanabe theorem \cite[Thm.~IV.1.1]{IW89}, uniqueness in law holds, and hence the martingale problem for
\[
\cA^Z_t:=\tfrac12\partial_{zz}+\big(a-\tfrac c2\big)(t,\cdot)\,\partial_z
\]
with initial law $\Law(\Lambda_0X_0)$ is well posed \cite[\S5.4]{KS91}, \cite{SV79}. Write $\tilde q_t:=\Law(\tilde Z_t)$.

\begin{proposition}[Dupire limit]\label{prop:dupire}
\begin{enumerate}[label=(\roman*)]
\item The laws $q^n_t$, viewed on $[-P/2,P/2)\subset\R$, converge narrowly to $\tilde q_t$ (that is, $\int F\dd q^n_t\to\int F\dd\tilde q_t$ for every $F\in C_b(\R)$), uniformly in $t\in[0,T]$ in the sense that $\sup_{t\le T}d_{BL}(q^n_t,\tilde q_t)\to0$. Here $d_{BL}(\mu,\nu):=\sup\{|\int F\dd\mu-\int F\dd\nu|:\|F\|_\infty+\mathrm{Lip}(F)\le1\}$ is the bounded-Lipschitz metric, which metrises narrow convergence \cite[\S11.3]{Dud02}.
\item The interpolants $\hat\varrho^n$ of \eqref{eq:interpolants} converge, locally uniformly on $(0,T]\times\R$, to a continuous function $\tilde q$ such that $\tilde q(t,\cdot)$ is a density of $\tilde q_t$ for every $t>0$.
\item $\tilde q>0$ on $(0,T]\times\R$. Hence $\tilde q$ is bounded below by a positive constant on every compact subset of $(0,T]\times\R$.
\end{enumerate}
\end{proposition}

The proof follows a standard route for Markov chain approximations of diffusions \cite[Ch.~11]{SV79}, 
\cite[Ch.~7]{EK86}, \cite{KD01}. Tightness and generator convergence identify 
the limit through the well-posed martingale problem for $\cA^Z$. \Cref{cor:density} and a 
mollification then turn this convergence in law, which is uniform in time, into locally uniform 
convergence of the densities. The parabolic Harnack inequality gives positivity. 
The details are given in \cref{app:aux}.

\begin{remark}[Continuum marginal Fisher information]
The same zero-extension and distributional argument at a fixed time $t>0$, using \cref{lem:riccati} and the locally uniform convergence in \cref{prop:dupire}, gives $\int_\R|\partial_z\sqrt{\tilde q(t,z)}|^2\dd z\le C(1+t^{-1})$. Since $\tilde q(t,\cdot)>0$, the continuum Fisher information is $\cI(\tilde q_t)=4\int|\partial_z\sqrt{\tilde q(t,z)}|^2\dd z\le C(1+t^{-1})$, as used in the formal discussion in \cref{sec:cancel}.
\end{remark}

\section{Entropy identity and estimates}\label{sec:entropy}

This section derives the key entropy estimate \eqref{eq:key_entr} by carrying out the formal computation of \cref{sec:cancel}
carefully on the lattice, for the base chain of \cref{sec:nonlinear}.
The notation and \cref{lem:edge,lem:lower} do not depend on the moves of the chain and are used again
in \cref{sec:corr}. We fix $n$ large and $t\in(0,T]$, and write $p=p_t$, $q=q_t$, $\gamma_z$, $\eta$, $s$ for the quantities of \cref{sec:nonlinear}. No assumption on the initial law is made in this section; \ref{B2}--\ref{B3} enter only in \cref{sec:compact}, where the entropy inequality is integrated.

Put
\[
\mu_t:=q_t\otimes\gbar,\qquad r:=\frac p\mu,\qquad\cH:=\sum_{\Sst}p\log r=H(p\,|\,q\otimes\gbar).
\]
Note that $r(z,\zeta)=\gamma_z(\zeta)/\gbar(\zeta)$. By \cref{lem:wellposed} and \cref{lem:factor}(i), $\mu$ solves the forward equation of the product generator $\hat\LL:=\LL^Z\oplus\LL^Y$ (independent spot and factor), and $p,\mu>0$ for $t>0$. Let
\[
\Phi(x,y):=x\log\frac xy-x+y\ge0,\qquad\psi(u):=e^u-1-u\ge0,\qquad x,y>0,
\]
so that $\Phi(x,y)=x\,\psi(\log(y/x))$. $\Phi$ is $1$-homogeneous, $\Phi(\lambda x,\lambda y)=\lambda\Phi(x,y)$, and jointly convex. On the closed nonnegative quadrant we use its lower semicontinuous extension $\Phi(0,0)=0$, $\Phi(0,y)=y$ for $y>0$, and $\Phi(x,0)=+\infty$ for $x>0$, with the usual matching relative-entropy conventions. A term with zero transition rate is omitted.

A \emph{spot edge} is a pair $e=(z,z')$ with $z'=z+\iota kh$, $\iota=\pm$, $k\in\cK$; we put $\alpha_e:=\alpha^\iota_k(t,z)$, $\beta_e:=\beta^\iota(t,z)\1_{k=1}$ and
\[
d_e:=\log\frac{\eta(z')}{\eta(z)}\in[-\log G,\log G].
\]
The pure spot move along $e$ has the rate $s\alpha_e+\beta_e$, in which $\beta_e$ may be negative when $\theta>0$. We write this rate as
\begin{equation}\label{eq:shift}
s\,\alpha_e+\beta_e=(s-\mathfrak s_e)\,\alpha^\circ_e+\beta_e^+,\qquad\alpha^\circ_e:=\alpha_e,\qquad\mathfrak s_e:=\frac{\beta_e^-}{\alpha^\circ_e}\in\Big[0,\frac\theta G\Big],
\end{equation}
where the bound on the \emph{shift} $\mathfrak s_e$ is \eqref{eq:beta-bounds}. The shift vanishes unless $e$ is a unit edge with $\beta_e<0$, and $\mathfrak s\equiv0$ if $\theta=0$. (For the chain with joint moves, $\alpha^\circ_e$ will be the part of $\alpha_e$ which is not used by the joint moves, see \cref{sec:corr}; this is the reason for the separate notation.) To the edge $e$ we associate the two \emph{tilted} conditional laws and the tilted log-ratio
\begin{equation}\label{eq:tilted}
\nu^e_z:=\frac{s(z,\cdot)-\mathfrak s_e}{1-\mathfrak s_e}\,\gamma_z,\qquad\nu^e_{z'}:=\frac{s(z,\cdot)-\mathfrak s_e}{e^{d_e}-\mathfrak s_e}\,\gamma_{z'},\qquad\tilde d_e:=\log\frac{e^{d_e}-\mathfrak s_e}{1-\mathfrak s_e}.
\end{equation}
Both are probabilities on $\Y$, because $\sum_\zeta s\gamma_z=1$ and $\sum_\zeta s(z,\cdot)\gamma_{z'}=\eta(z')/\eta(z)=e^{d_e}$. For $\mathfrak s_e=0$, $\nu^e_z=s\gamma_z$ is the \emph{size-biased} conditional law $\nu_z$ of \cref{sec:cancel}, $\nu^e_{z'}=\nu_{z'}$ and $\tilde d_e=d_e$. Finally define the spot dissipation, the drift dissipation and the factor dissipation,
\begin{align*}
D_{KL}&:=\sum_eq(z)\,(1-\mathfrak s_e)\,\alpha^\circ_e\,\KL(\nu^e_z|\nu^e_{z'}),\qquad D_\beta:=\sum_e\sum_\zeta\mu(z,\zeta)\,\beta^+_e\,\Phi\big(r(z,\zeta),r(z',\zeta)\big),\\
D_Y&:=\sum_{\iota,l}\sum_{z,\zeta}\mu(z,\zeta)\,u^\iota_l(\zeta)\,\Phi\big(r(z,\zeta),r(z,\zeta+\iota l\delta)\big),
\end{align*}
and the drift remainder
\begin{equation}\label{eq:Rbeta}
\mathsf R_\beta:=-\sum_eq(z)\,\beta_e^+\,d_e+\sum_eq(z)\,(1-\mathfrak s_e)\,\alpha^\circ_e\,\big(\tilde d_e-d_e\big).
\end{equation}
All sums over $e$ run over all directed spot edges, and $D_{KL},D_\beta,D_Y\ge0$. For $\theta=0$ these are $D_{KL}=\sum_eq(z)\alpha_e\KL(\nu_z|\nu_{z'})$ and $\mathsf R_\beta=-\sum_eq(z)\beta_ed_e$.

For a time-independent reference measure $\mu$ that is invariant for $\LL$,
\[
\sum_{x,y}\mu(x)\LL(x,y)\,\Phi\big(r(x),r(y)\big)=\mathcal{E}(r,\log r),\qquad\mathcal{E}(f,g):=-\mu[f\,\LL g],
\]
is the usual entropy dissipation, written with the Dirichlet form $\mathcal E$ \cite{CP07,CDPP09}. The terms $D_\beta$ and $D_Y$ are the parts of this quantity from the drift and factor moves, and $D_{KL}$ is what remains of the part from the other spot moves after the exact cancellation of \cref{lem:identity}, which removes the terms $\psi(\tilde d_e)$ (\cref{lem:edge}).

\begin{lemma}[Edge identity and Pinsker bound]\label{lem:edge}
Let $w,w'$ be probabilities on $\Y$, $\eta=\E_wg_n$, $\eta'=\E_{w'}g_n$, $s=g_n/\eta$ and $d=\log(\eta'/\eta)$. Let $\mathfrak s\in[0,\theta/G]$, and put
\[
\nu:=\frac{s-\mathfrak s}{1-\mathfrak s}\,w,\qquad\nu':=\frac{s-\mathfrak s}{e^d-\mathfrak s}\,w',\qquad\tilde d:=\log\frac{e^d-\mathfrak s}{1-\mathfrak s}.
\]
Then $s-\mathfrak s\ge(1-\theta)s$, $\nu$ and $\nu'$ are probabilities, and
\begin{equation}\label{eq:edge-id}
\sum_\zeta(s-\mathfrak s)\,\Phi(w,w')=(1-\mathfrak s)\big[\KL(\nu|\nu')+\psi(\tilde d)\big],\qquad e^d-1=(1-\mathfrak s)\big(e^{\tilde d}-1\big),
\end{equation}
\begin{equation}\label{eq:edge-pinsker}
|d|\le|\tilde d|\le C_G\min\big(\KL(\nu|\nu')^{1/2},\KL(\nu'|\nu)^{1/2}\big),\qquad|\tilde d-d|\le\frac{G}{1-\theta}\,\mathfrak s\,|d|,\qquad C_G:=\frac{G-1}{(1-\theta)\sqrt2}.
\end{equation}
Moreover $|d|\le\log G$, $\psi(d)\le G$ and $|e^d-1|\le G|d|$. The same holds with any function with values in $[g_-,g_+]$ in place of $g_n$.
\end{lemma}

For $\mathfrak s=0$ this reads $\sum_\zeta s\,\Phi(w,w')=\KL(\nu|\nu')+\psi(d)$ and $|d|\le C_G\KL(\nu|\nu')^{1/2}$, with $\nu=sw$ and $\nu'=(g_n/\eta')w'$.

The proof, a direct computation and Pinsker's inequality, is in \cref{app:identity}.

\begin{lemma}[Entropy identity]\label{lem:identity}
For the base chain, on $(0,T]$,
\begin{equation}\label{eq:identity}
\dot\cH=-D_{KL}-D_\beta-D_Y+\sum_z\dot q\log\eta+\mathsf R_\beta,\qquad|\mathsf R_\beta|\le\frac G{1-\theta}\sum_eq(z)\,|\beta_e|\,|d_e| .
\end{equation}
\end{lemma}

\begin{proof}[Proof sketch]
The full computation is in \cref{app:identity}. For two forward equations $\dot p=p\LL$ and $\dot\mu=\mu\hat\LL$ on a finite set, the derivative of $H(p|\mu)$ is a nonpositive dissipation plus a mismatch term involving only $\LL-\hat\LL$ \eqref{eq:H-two-chains}. We apply this with $\LL=\LL^n_t[p_t]$ and $\hat\LL=\LL^Z\oplus\LL^Y$; then $\mu=q\otimes\gbar$ solves $\dot\mu=\mu\hat\LL$ by \cref{lem:wellposed}(i) and \cref{lem:factor}(i). For a spot edge $e=(z,z')$, the part $(s-\mathfrak s_e)\alpha^\circ_e$ of the rate \eqref{eq:shift} contributes $-q(z)(1-\mathfrak s_e)\alpha^\circ_e[\KL(\nu^e_z|\nu^e_{z'})+\psi(\tilde d_e)]$ to the dissipation, by \cref{lem:edge}, while the mismatch $(s-1)\alpha_e$ contributes $+q(z)\alpha_e(e^{d_e}-1)=q(z)(1-\mathfrak s_e)\alpha^\circ_e(e^{\tilde d_e}-1)$. Since $\psi(u)=e^u-1-u$, the terms quadratic in $\tilde d_e$ cancel exactly, as in \cref{sec:cancel}, and leave $q(z)(1-\mathfrak s_e)\alpha^\circ_e\tilde d_e$. Here $(1-\mathfrak s_e)\alpha^\circ_e=\alpha_e+\beta_e-\beta^+_e$, and $\sum_eq(z)(\alpha_e+\beta_e)d_e=\sum_z\dot q\log\eta$ by the forward equation of $q$; the rest is $\mathsf R_\beta$. The part $\beta^+_e$ of the spot rates gives $-D_\beta$, and the factor moves, whose rates are the same under both generators, give $-D_Y$ and no mismatch. The bound on $\mathsf R_\beta$ follows from \eqref{eq:edge-pinsker} and $\mathfrak s_e\alpha^\circ_e=\beta^-_e$.
\end{proof}

\begin{lemma}[Lower-order terms]\label{lem:lower}
For every $\varepsilon>0$,
\[
\Big|\sum_z\dot q\log\eta\Big|+\sum_eq(z)\,|\beta_e|\,|d_e|\le\varepsilon D_{KL}+C_\varepsilon\Big(1+\bI+\sum_zq(z)a_n(t,z)^2\Big).
\]
\end{lemma}

The proof, by a summation by parts, the Pinsker bound of \cref{lem:edge} and Young's inequality, is in \cref{app:entropy-proofs}.

The dissipation controls the leverage denominator in a discrete $H^1$ seminorm. With the forward difference quotient $\partial^+_hu(z)=(u(z+h)-u(z))/h$ of \cref{sec:spotrates}, define the \emph{energy}
\begin{equation}\label{eq:energy}
\mathsf E:=\sum_{z\in\T}q(z)\,\big|\partial^+_h\eta(z)\big|^2 .
\end{equation}

\begin{proposition}[Entropy inequality, base case]\label{prop:ineq-basic}
For the base chain there are $n_0$ and $C$ such that, for $n\ge n_0$ and $t\in(0,T]$,
\begin{equation}
    \label{eq:key_entr}
\dot\cH^n(t)\le-\tfrac12D^n_{KL}(t)-D^n_Y(t)+C\big(1+\bI^n(t)\big),\qquad\mathsf E^n(t)\le C\,D^n_{KL}(t).
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:identity} and \cref{lem:lower} with $\varepsilon=(1-\theta)/(2G)$, and dropping $-D_\beta\le0$,
\[
\dot\cH\le-\tfrac12D_{KL}-D_Y+C\Big(1+\bI+\sum_zqa_n^2\Big).
\]
Now, for every chain with the properties \ref{T1}--\ref{T3},
\begin{equation}\label{eq:qa2}
\sum_zq\,a_n^2\le C_a^2\,\E|\bar Z_t|^2\le C(1+\E X_0^2),
\end{equation}
by $|a_n(z)|\le C_a|z\bmod P|$, \cref{lem:lift}(a),(b), and the fact that the torus coordinate is $\bar Z_t\bmod P$. This is the first inequality.

For the second, let $e=(z,z+h)$. Then $|\eta(z+h)-\eta(z)|\le g_+|d_e|$, and $d_e^2\le C_G^2\KL(\nu^e_z|\nu^e_{z+h})$ by \eqref{eq:edge-pinsker}. The weight of $e$ in $D_{KL}$ is $q(z)(1-\mathfrak s_e)\alpha^\circ_e\ge q(z)(1-\theta)w_1/(4h^2)$, by \eqref{eq:shift} and \eqref{eq:alpha-ref}. Hence
\begin{equation}\label{eq:grad-eta}
\mathsf E=\sum_zq(z)\frac{(\eta(z+h)-\eta(z))^2}{h^2}\le\frac{g_+^2}{h^2}\sum_zq(z)\,d^2_{(z,z+h)}\le\frac{4g_+^2C_G^2}{(1-\theta)w_1}\,D_{KL}.
\end{equation}
\end{proof}

\section{Compactness}\label{sec:compact}

In this section, we make a compactness argument for convergence of the leverage functions, which relies on the following
\emph{energy bound}, the stability estimate of the scheme: for every $t_0\in(0,T)$ there are $C(t_0)$ and $n_0$ such that
\begin{equation}\label{eq:DB}
\int_{t_0}^T\mathsf E^n(t)\dd t=\int_{t_0}^T\sum_{z\in\T}q^n_t(z)\,\big|\partial^+_h\eta^n(t,z)\big|^2\dd t\le C(t_0)\qquad\text{for }n\ge n_0 ,
\end{equation}
with the energy $\mathsf E^n$ of \eqref{eq:energy}.
By \eqref{eq:key_entr}, the entropy inequality gives such a bound once the entropy is bounded at some time.
For regular initial data, under \ref{B2}--\ref{B3}, this time is $t=0$, and \eqref{eq:DB} holds even with $t_0=0$
(\cref{prop:regular} below). General initial laws require the extra estimates of \cref{sec:MI} (\cref{prop:comp}).
From \cref{sec:strong} onwards we use only \eqref{eq:DB}, and not \cref{ass:basic}, so that the conclusions
apply unchanged in the general case.

\subsection{A dissipation bound for regular initial data}\label{sec:DB}\label{sec:regular}

Let $\gbar_\infty$ be the probability measure on $\R$ with density $e^V/\int_\R e^V$, with $V$ from \eqref{eq:V-def}. It is the stationary law of the transformed factor $\zeta=\Psi(Y)$ (\cref{sec:change}), and by \cref{lem:factorcoef}(ii) it is the image of $\gamma^Y_\infty$ under $\Psi$. So under \ref{B3}, $Z_0:=\Lambda_0(X_0)$ and $\zeta_0:=\Psi(Y_0)$ are independent and $\zeta_0\sim\gbar_\infty$. For probability measures $\mu\ll\nu$ on a measurable space we write $\chi^2(\mu|\nu):=\int(\frac{\dd\mu}{\dd\nu}-1)^2\dd\nu$, in accordance with \cref{sec:dupire}. We use the data-processing inequality: for a measurable map $\Theta$,
\begin{equation}\label{eq:data-processing}
\chi^2(\Theta_\#\mu\,|\,\Theta_\#\nu)\le\chi^2(\mu|\nu).
\end{equation}
It follows from Jensen's inequality, since the density of $\Theta_\#\mu$ with respect to $\Theta_\#\nu$ at $\Theta(x)$ is the conditional expectation of $\frac{\dd\mu}{\dd\nu}$ given $\Theta$, under $\nu$.

\begin{proposition}[Regular initial data]\label{prop:regular}
Assume \ref{B2} and \ref{B3}, and let the rates satisfy \ref{T1}--\ref{T3}. Then there is a constant $J_0$ such that, for $n$ large:
\begin{enumerate}[label=(\roman*)]
\item $q^n_0>0$ on $\T$, and $\cI^{(k),\iota}(q^n_0)\le J_0$ for all $k\in\cK$ and $\iota=\pm$;
\item $\sup_{t\in[0,T]}\bI^n(t)\le C(1+J_0)$;
\item $\cH^n$ is continuous on $[0,T]$, and $\cH^n(0)\le C$;
\item if, for some $\kappa>0$, the entropy inequality $\dot\cH^n\le-\kappa D^n_{KL}+C(1+\bI^n)$ holds on $(0,T]$, then
\[
\sup_{t\in[0,T]}\cH^n(t)+\int_0^TD^n_{KL}(t)\dd t\le C .
\]
\end{enumerate}
In particular, under \cref{ass} and \cref{ass:basic}, the bound in (iv) holds for the base chain, with $\kappa=\frac12$ by \cref{prop:ineq-basic}, and so does the energy bound \eqref{eq:DB}, with $t_0=0$.
\end{proposition}

\begin{proof}
\emph{The density of $Z_0$.} By \ref{B2}, $Z_0$ has the density $\varrho_0(z)=(\varrho^{\log}_0\,\sigma(0,\cdot))(x)$ with $x=\Lambda_0^{-1}(z)$, which is positive and locally Lipschitz, and $(\log\varrho_0)'(z)=\sigma(0,x)(\log\varrho^{\log}_0)'(x)+\partial_x\sigma(0,x)$. Since $|x|\le\sigma_+|z|$, \ref{L1} gives $|(\log\varrho_0)'(z)|\le L(1+|z|)$ with a constant $L$. Hence, for $|a|\le1$, $u:=\log\varrho_0(z+a)-\log\varrho_0(z)$ satisfies $|u|\le L|a|(2+|z|)$, and $(e^u-1)^2\le u^2e^{2|u|}$ gives
\begin{equation}\label{eq:J0}
\int_\R\frac{\big(\varrho_0(z+a)-\varrho_0(z)\big)^2}{\varrho_0(z)}\dd z=\int_\R\varrho_0\,\big(e^u-1\big)^2\dd z\le J_0\,a^2,\qquad J_0:=L^2\,\E\big[(2+|Z_0|)^2e^{2L(2+|Z_0|)}\big],
\end{equation}
and $J_0<\infty$ because $|Z_0|\le|X_0|/\sigma_-$ and $X_0=\log S_0$ has exponential moments of all orders, by \ref{B2} and $e^{\kappa|x|}\le e^{\kappa x}+e^{-\kappa x}$.

Let $\Theta_Z:\R\to\T$ be rounding to the nearest point of $h\Z$ followed by reduction mod $P$, and let $\Theta_Y:\R\to\Y$ be the corresponding map for the factor. Then $p^n_0=\Law(\Theta_Z(Z_0),\Theta_Y(\zeta_0))$ and $q^n_0=\Law(\Theta_Z(Z_0))$, by the definition of the initial law in \cref{sec:nonlinear}.

(i) Every $z\in\T$ is the image under $\Theta_Z$ of an interval of length $h$, which has positive probability because $\varrho_0>0$; so $q^n_0>0$. The map $\Theta_Z$ commutes with shifts by multiples of $h$: $\Theta_Z(x-\iota kh)=\Theta_Z(x)-\iota kh$ in $\T$. Hence $q^n_0(\cdot+\iota kh)$ is the law of $\Theta_Z(Z_0-\iota kh)$, and $Z_0-\iota kh$ has the density $\varrho_0(\cdot+\iota kh)$. Take $n$ so large that $K_1h\le1$. By \eqref{eq:data-processing} and \eqref{eq:J0},
\[
k^2h^2\,\cI^{(k),\iota}(q^n_0)=\chi^2\big(q^n_0(\cdot+\iota kh)\,\big|\,q^n_0\big)\le\int_\R\frac{\big(\varrho_0(z+\iota kh)-\varrho_0(z)\big)^2}{\varrho_0(z)}\dd z\le J_0\,k^2h^2 .
\]

(ii) By (i) and \cref{lem:riccati}, $\cI^{(k),\iota}(q^n_t)\le\max\big(J_0,C_\bI\big)$ for $t\in[0,T]$, and (ii) follows by summing over $k$ and $\iota$.

(iii) \emph{Continuity.} The solution $p^n$ is continuous on $[0,T]$, the marginal $q^n$ is bounded below by a positive constant on $[0,T]\times\T$ by (i) and \cref{lem:wellposed}, and $\gbar>0$. Since $x\mapsto x\log x$ is continuous on $[0,1]$, $\cH^n=\sum p\log p-\sum p\log(q\otimes\gbar)$ is continuous on $[0,T]$.

\emph{Bound at $t=0$.} Let $\hat\gamma_n:=(\Theta_Y)_\#\gbar_\infty$, a probability on $\Y$. By \ref{B3}, $p^n_0=q^n_0\otimes\hat\gamma_n$, so
\[
\cH^n(0)=\sum_{\zeta\in\Y}\hat\gamma_n(\zeta)\log\frac{\hat\gamma_n(\zeta)}{\gbar(\zeta)} .
\]
By \eqref{eq:V-bounds}, the density of $\gbar_\infty$ is at most $Ce^{-c_\star x^2}$. For $\zeta\in\Y$, represented in $[-\PY/2,\PY/2)$, $\hat\gamma_n(\zeta)$ is the $\gbar_\infty$-mass of the intervals $[\zeta+j\PY-\frac\delta2,\zeta+j\PY+\frac\delta2)$, $j\in\Z$. Each has length $\delta$, and for $j\ne0$ all its points $x$ satisfy $|x|\ge(|j|-\frac12)\PY-\frac\delta2\ge|j|/2$, because $\PY\ge2$ and $\delta\le1$. So $\hat\gamma_n(\zeta)\le C\delta\big(1+\sum_{j\ne0}e^{-c_\star j^2/4}\big)\le C\delta$. Together with \cref{lem:factor}(iii), $\log\big(\hat\gamma_n(\zeta)/\gbar(\zeta)\big)\le C(1+\zeta^2)$ on $\Y$. Finally $|\Theta_Y(x)|\le|x|+\delta/2$, so $\cH^n(0)\le C\sum_\zeta\hat\gamma_n(\zeta)(1+\zeta^2)\le C(1+\E\zeta_0^2)\le C$.

(iv) On $(0,T]$, $p^n$ solves a finite-dimensional ODE with Lipschitz right-hand side and is strictly positive (\cref{lem:wellposed}), so $\cH^n$ is locally Lipschitz there, and it is continuous on $[0,T]$ by (iii). Integrating the entropy inequality over $[t',t]$ and letting $t'\downarrow0$ gives, for $t\in[0,T]$,
\[
\cH^n(t)+\kappa\int_0^tD^n_{KL}\le\cH^n(0)+C\int_0^T\big(1+\bI^n\big)\le C,
\]
by (ii) and (iii). Both terms on the left are nonnegative, which gives the claim.
\end{proof}

The proof uses \ref{B2} only through \eqref{eq:J0}. In place of \ref{B3} it would suffice that $\Law(Z_0,\zeta_0)$ has finite relative entropy with respect to $\Law(Z_0)\otimes\gbar_\infty$, by the data-processing inequality for relative entropy.

The rest of this section and \cref{sec:limit} use the entropy estimates only through 
\eqref{eq:DB}.
From here to the end of \cref{sec:limit} the rates are only assumed to satisfy \ref{T1}--\ref{T3}, and the energy $\mathsf E^n$ is defined from the law $p^n_t$ by \eqref{eq:energy}.

\subsection{Spatial regularity and strong convergence}\label{sec:strong}

Recall from \cref{sec:lift} the piecewise constant interpolation $\bar\eta^n(t,\cdot)$ of $\eta^n(t,\cdot)$, for which $\bar\eta^n(t,\bar z+u)=\eta^n(t,\bar z\bmod P)$ for $\bar z\in h\Z$ and $u\in[0,h)$.

\begin{lemma}[Spatial regularity of $\bar\eta^n$]\label{lem:compact}
Assume the energy bound \eqref{eq:DB}. Let $0<t_0<T$ and $R>0$, and recall the forward difference quotients $\partial^+_hu(z)=\big(u(z+h)-u(z)\big)/h$. For $n$ large:
\begin{enumerate}[label=(\alph*)]
\item the difference quotients of $\bar\eta^n$ are bounded in $L^2$,
\begin{equation}\label{eq:dq-bound}
\iint_{[t_0,T]\times[-R,R]}\big|\partial^+_h\bar\eta^n(t,z)\big|^2\dd z\dd t\le C(t_0,R);
\end{equation}
\item for $|y|\le1$,
\begin{equation}\label{eq:space-translation}
\iint_{[t_0,T]\times[-R,R]}\big|\bar\eta^n(t,z+y)-\bar\eta^n(t,z)\big|\dd z\dd t\le C(t_0,R)|y| .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\cD':=[t_0,T]\times[-R-3,R+3]$. By \cref{prop:dupire}(ii),(iii), $\tilde q\ge2c_\cD>0$ on $\cD'$ for some $c_\cD=c_\cD(t_0,R)$, and $\hat\varrho^n\to\tilde q$ uniformly on $\cD'$. Hence $\varrho^n\ge c_\cD$ at all lattice points of $\cD'$, for $n$ large.

Let $\nabla_h\eta(z):=\eta(z+h)-\eta(z)=h\,\partial^+_h\eta(z)$. By \eqref{eq:DB}, $\int_{t_0}^T\sum_zq(\nabla_h\eta)^2\dd t=h^2\int_{t_0}^T\mathsf E^n\dd t\le C(t_0)h^2$. On $\cD'$, $q=h\varrho\ge hc_\cD$, and $\bar\eta^n(t,\cdot+h)-\bar\eta^n(t,\cdot)$ equals $\nabla_h\eta^n(t,z)$ on the cell $[z,z+h)$, so
\begin{equation}\label{eq:dq-lattice}
\iint_{[t_0,T]\times[-R-2,R+2]}\big|\bar\eta^n(t,z+h)-\bar\eta^n(t,z)\big|^2\dd z\dd t\le\int_{t_0}^T\sum_{z\in h\Z,\,|z|\le R+3}h\big(\nabla_h\eta\big)^2\dd t\le\frac{C(t_0)h^2}{c_\cD}.
\end{equation}
Dividing by $h^2$ gives \eqref{eq:dq-bound}.

(b) For fixed $t$, $\bar\eta^n(t,\cdot)$ is a step function, whose jump at a lattice point $x$ is $\nabla_h\eta^n(t,x-h)$. A jump of size $J$ contributes at most $|J|\,|y|$ to $\int|u(z+y)-u(z)|\dd z$, and for $z\in[-R,R]$ and $|y|\le1$ only the jumps at $|x|\le R+1$ matter. So
\[
\int_{-R}^R\big|\bar\eta^n(t,z+y)-\bar\eta^n(t,z)\big|\dd z\le|y|\,V_n(t),\qquad V_n(t):=\sum_{z\in h\Z,\,|z|\le R+2}\big|\nabla_h\eta^n(t,z)\big| .
\]
The sum has at most $(2R+5)/h$ terms, so by the Cauchy--Schwarz inequality, in $z$ and in $t$, and by \eqref{eq:dq-lattice},
\[
\int_{t_0}^TV_n\dd t\le\Big(\frac{(2R+5)T}{h}\Big)^{1/2}\Big(\int_{t_0}^T\sum_{z\in h\Z,\,|z|\le R+3}\big(\nabla_h\eta\big)^2\dd t\Big)^{1/2}\le C(t_0,R),
\]
which gives \eqref{eq:space-translation}.
\end{proof}

No estimate in time is needed for the leverage denominators. Along a subsequence given by \cref{lem:tight}, the joint laws of spot and factor converge at every fixed time. This identifies the weak limit of $\bar\eta^n(t,\cdot)$ as the conditional expectation, and the spatial regularity of \cref{lem:compact} turns weak convergence into strong convergence.

\begin{lemma}[Identification and strong convergence of $\bar\eta^n$]\label{lem:strong}
Assume the energy bound \eqref{eq:DB}, and suppose that, along a subsequence, the lifted processes $\bX^n=(\bar Z^n,\bar\zeta^n)$ converge in law in $D([0,T];\R^2)$ to a process $\bX=(Z,\zeta)$ with continuous paths. Then:
\begin{enumerate}[label=(\roman*)]
\item $\Law(Z_t)=\tilde q_t$ for every $t\in[0,T]$;
\item there is a Borel function $\eta:(0,T]\times\R\to[g_-,g_+]$, depending only on the law of $\bX$, such that $\eta(t,Z_t)=\E[g(\zeta_t)\mid Z_t]$ a.s.\ for \emph{every} $t\in(0,T]$;
\item along the subsequence, $\bar\eta^n\to\eta$ in $L^1(\cD)$ for every compact $\cD\subset(0,T]\times\R$;
\item $\partial_z\eta\in L^2([t_0,T]\times[-R,R])$ for all $0<t_0<T$ and $R>0$, that is, $\eta\in L^2(t_0,T;H^1_{loc}(\R))$. Moreover, for a.e.\ $t\in(0,T]$ the function $\eta(t,\cdot)$ of (ii) is continuous on $\R$: it is the continuous representative of its class in $H^1_{loc}(\R)$.
\end{enumerate}
\end{lemma}

The proof is in \cref{app:limit}. Part (ii) is a statement about the limit alone. For (iii), the convergence of the joint laws at fixed times gives weak convergence of $\bar\eta^n(t,\cdot)$, and the translation estimate \eqref{eq:space-translation} upgrades it to strong convergence.

\section{Passage to the limit}\label{sec:limit}

Here, we complete the proof of \cref{thm:basic} for the base case by first stating 
that suitable stability and consistency properties imply subsequential convergence,
and then exhibiting that the base chain satisfies those conditions.

\begin{lemma}[Consistency of the generators]\label{lem:consist}
Let $\rho=0$. Let $\phi\in C^3_c(\R^2)$ and let $n$ be so large that $\supp\phi\subset\{|z|\le P/4-K_1h,\ |\zeta|\le\PY/4-L_1\delta\}$. Then, for the base chain, uniformly in $t\in[0,T]$, $p\in\Delta_\Sst$ and $(z,\zeta)\in h\Z\times\delta\Z$ (lifted, with $\eta=\eta_p(z\bmod P)$),
\[
\big|\LL^n_t[p]\phi(z,\zeta)-\cA^{\eta}_t\phi(z,\zeta)\big|\le C_\phi\big(h+\epsilon^Y_n\big),\qquad\epsilon^Y_n:=\sup_{\supp\phi+[-1,1]^2}\big(|b^{Y,n}-\bY|+|a^{Y,n}-\aY|\big)\to0,
\]
where $\cA^\eta_t$ is the generator \eqref{eq:A-eta}. In particular $|\LL^n_t[p]\phi|\le C_\phi$.
\end{lemma}

The proof is a Taylor expansion, using \eqref{eq:spot-moments} and \cref{lem:factor}(iv); see \cref{app:aux}.

The passage to the limit uses the chains only through the properties collected so far. We state it in this form, and for every $|\rho|<1$, so that it also serves in \cref{sec:corr,sec:MI}.

\begin{proposition}[From the energy bound to a solution]\label{prop:limit}
Let \cref{ass} hold, and let $\LL^n_t[\,\cdot\,]$ be nonlinear chains as in \cref{sec:nonlinear}, with rates satisfying \ref{T1}--\ref{T3}. Suppose that the energy bound \eqref{eq:DB} holds, and that the generators are consistent with \eqref{eq:A-eta}: for every $\phi\in C^3_c(\R^2)$,
\begin{equation}\label{eq:consist-hyp}
\sup_{t,\,p,\,(z,\zeta)}\big|\LL^n_t[p]\phi(z,\zeta)-\cA^{\eta_p(z\bmod P)}_t\phi(z,\zeta)\big|\to0\qquad(n\to\infty),
\end{equation}
where the supremum is over $t\in[0,T]$, $p\in\Delta_\Sst$ and $(z,\zeta)\in h\Z\times\delta\Z$ (lifted). Then every subsequence has a further subsequence along which the lifted chains $\bX^n$ converge in law in $D([0,T];\R^2)$ to a process $\bX=(Z,\zeta)$ with continuous paths, and $\bar\eta^n$ converges in $L^1_{loc}((0,T]\times\R)$ to a Borel function $\eta:(0,T]\times\R\to[g_-,g_+]$, such that, on a suitable filtered probability space, $(Z,\zeta)$ solves the transformed system of \cref{lem:change} with $\hat\eta=\eta$ and initial law $\Law(\Lambda_0X_0,\Psi(Y_0))$, and $\Law(Z_t)=\tilde q_t$ for every $t\in[0,T]$. Consequently the conclusions of \cref{thm:log} hold, and hence, by \cref{app:prices}, those of \cref{thm:main}\ref{main-b},\ref{main-c}.
\end{proposition}

\begin{remark}[Stability, consistency and convergence]\label{rem:lax}
\Cref{prop:limit} is an existence counterpart of the principle that stability and consistency
imply convergence \cite{LR56}: the energy bound \eqref{eq:DB} provides the compactness, and
\eqref{eq:consist-hyp} identifies every limit point as a solution,
in the spirit of the Lax--Wendroff theorem \cite{LW60}, while the nonnegativity of the rates plays
the role of the monotonicity in \cite{BS91}. Since uniqueness is not known,
only convergence along subsequences is obtained.
The probabilistic counterpart is the weak convergence of locally consistent Markov chain approximations
with nonnegative rates, by tightness and a martingale-problem argument \cite{KD01}.
Here the coefficient is nonlinear, which is why the spatial compactness of $\eta^n$ is needed in addition.
\end{remark}

The proof is in \cref{app:limit}. Tightness and \cref{lem:strong} provide the limit objects; the martingale problem of the chains passes to the limit because the leverage denominators converge strongly and the spot has a bounded density; and the limit of the martingale problem is turned into a weak solution in the usual way.

\begin{proof}[Proof of \cref{thm:basic}]
For $\rho=0$ the base chain has the properties \ref{T1}--\ref{T3} (\cref{sec:nonlinear}). The energy bound \eqref{eq:DB} holds by \cref{prop:regular}(iv) and \eqref{eq:key_entr}, and the consistency \eqref{eq:consist-hyp} by \cref{lem:consist}. So \cref{prop:limit} applies and gives parts \ref{main-b} and \ref{main-c} of \cref{thm:main}; part \ref{main-a} is \cref{lem:wellposed}.
\end{proof}

\begin{remark}[Weaker conditions on the factor for $\rho=0$]\label{rem:weakfactor}
For $\rho=0$ the stationary law $\gbar$ in the reference measure can be replaced by the factor marginal $\pi_t$. If the factor rates do not depend on the spot or on $p$, then $\dot\pi=\pi\LL^Y_t$ by \ref{T3}, for any factor chain $\LL^Y_t$, so $q_t\otimes\pi_t$ solves the forward equation of $\LL^Z_t\oplus\LL^Y_t$. The relative entropy of $p_t$ with respect to it is the mutual information $\MI(Z_t;\zeta_t)$, and the computation of \cref{app:identity} gives \eqref{eq:identity} and \cref{prop:ineq-basic} for it, because the spot terms involve the reference law of the factor only through the homogeneity of $\Phi$. The reversibility of the factor chain, the explicit law $\gbar$, the confining potential and the transform $\Psi$ are then not needed. At time zero the mutual information is at most $\MI(X_0;Y_0)$, which vanishes for independent $X_0,Y_0$ and in particular for deterministic $Y_0$; for general initial laws, an analogue of \cref{lem:coercive} relative to $\pi_t$ would be needed.

The requirements that remain are the autonomy of the factor, the bounds on $f$, and a tight and consistent approximation of the factor by finite-state chains. This suggests existence for $\rho=0$ for multidimensional factors and for factors with superlinear or time-dependent coefficients, which has to be considered a conjecture.
For $\rho\ne0$ this route is not available, because \cref{lem:xlin,lem:jc} use the regularity of the reference law in the factor direction, through the ratios $\gbar(\zeta\pm l\delta)/\gbar(\zeta)$ of \cref{lem:factor}(ii), and no such regularity is known for $\pi_t$ when the initial law of the factor is arbitrary. This is why we use $q\otimes\gbar$ throughout.
\end{remark}

\section{Correlated noises}\label{sec:corr}

In this section, we allow $\rho\in(-1,1)$ arbitrary and construct a more general chain,
for which the convergence result extends to this case.
To do this, add joint moves of spot and factor to the base chain to match the correlation
and check that the new chain has the properties \ref{T1}--\ref{T3}. 
Then \cref{lem:wellposed,lem:lift}, 
the results of \cref{sec:dupire}, \cref{prop:regular}, \cref{lem:compact,lem:tight,lem:strong} and \cref{prop:limit} 
apply to it without change, 
and it remains to extend the entropy inequality (\cref{prop:ineq}) 
and the consistency of the generators (\cref{lem:consist-corr}). 
The results proved in this section hold for every initial law as in \ref{A4}; \ref{B2}--\ref{B3} enter 
only at the end of the section, through \cref{prop:regular}, to obtain the energy bound \eqref{eq:DB} 
from time zero.

\subsection{The rank-one splitting}\label{sec:continuum}

We first extend the formal computation of \cref{sec:cancel} to $|\rho|<1$, with the notation and under the formal assumptions used there. The diffusion matrix of the transformed system is
\[
\Sigma=\begin{pmatrix}s&\rho\sqrt s\,\sY\\ \rho\sqrt s\,\sY&\aY\end{pmatrix},\qquad\aY=(\sY)^2=g,
\]
and the dissipation is $\frac12\int p\,\nabla\log r\cdot\Sigma\nabla\log r$. Estimating the off-diagonal part of $\Sigma$ by the Cauchy--Schwarz inequality would leave a fraction of the term $\frac12\int q(\partial_z\log\eta)^2$ in \eqref{eq:cancel-mismatch} uncancelled, and hence a condition linking $\rho$ and $G$. Instead, split the matrix into a spot part and a rank-one part:
\[
\Sigma=(1-\rho^2)\,s\,e_1e_1^\top+g\,vv^\top,\qquad v:=\big(\rho\,\eta^{-1/2},\ 1\big)^\top .
\]
By \eqref{eq:cancel-dissipation}, the spot part contributes $-\frac12(1-\rho^2)\int q\,[\cI_z(\nu_z)+(\partial_z\log\eta)^2]$. For the rank-one part, apply the Cauchy--Schwarz inequality in $\zeta$ at fixed $z$, with weight $pg$:
\[
\int p\,g\,(v\cdot\nabla\log r)^2\dd\zeta\ge\frac{\big(\int p\,g\,v\cdot\nabla\log r\dd\zeta\big)^2}{\int p\,g\dd\zeta}=q\,\big(\rho\,\partial_z\log\eta-2\eta^{-1/2}\,\bar b^Y\big)^2,\qquad\bar b^Y(z):=\int\bY\gamma_z\dd\zeta,
\]
because $\int pg\,\partial_z\log r\dd\zeta=q\,\partial_z\eta$, $\int pg\dd\zeta=q\eta$ and, by the stationarity relation $\partial_\zeta(g\gbar)=2\bY\gbar$, $\int pg\,\partial_\zeta\log r\dd\zeta=-2q\,\bar b^Y$. So the rank-one part contributes at most $-\frac{\rho^2}2\int q(\partial_z\log\eta)^2$ plus a term that is linear in $\partial_z\log\eta$. The terms quadratic in $\partial_z\log\eta$, with coefficients $+\frac12$ from \eqref{eq:cancel-mismatch}, $-\frac12(1-\rho^2)$ and $-\frac12\rho^2$, again cancel \emph{exactly}. The cross term of the generator adds a mismatch that is linear in $\partial_z\log\eta$ and $\partial_zq$, and one obtains
\[
\dot\cH\le-\tfrac14(1-\rho^2)\int q\,\cI_z(\nu_z)\dd z+C\big(1+\cI(q_t)+\E\zeta_t^2\big).
\]
On the lattice, the rank-one part is carried by joint moves of spot and factor, the Cauchy--Schwarz step becomes the joint convexity of relative entropy (\cref{lem:jc}), the linear terms become the term $\Lin$ of \cref{lem:xlin}, and $\rho^2$ is replaced by the fraction of the spot variance carried by the joint moves, which is at most $\bomega$.

\subsection{Joint moves and monotone stencils}\label{sec:designs} \label{sec:corrchain}

Let $\varsigma:=\sgn\rho$, with $\varsigma:=1$ if $\rho=0$.

The correlation is carried by joint moves of size $(\iota kh,\iota\varsigma l\delta)$, whose rates are subtracted from the pure moves (see the table of rates below). If such a move has rate $\cJ_{lk}(\eta)g_n(\zeta)$ for both $\iota$, it contributes $2\varsigma\sum_{l,k}\cJ_{lk}(\eta)g_n(\zeta)\,kh\,l\delta$ to the covariance rate of $(Z,\zeta)$. Matching this with $\rho g_n/\sqrt\eta$, which is the target $\rho\sqrt s\,\sY=\rho g/\sqrt\eta$ where $g_n=g$, gives (D3) below. \Cref{fig:stencils} shows the moves. Conditions (D1) and (D2) ensure that the reduced pure rates stay nonnegative, with room to spare.

\begin{definition}[Monotone stencil]\label{def:design}
A \emph{monotone stencil} consists of step sets and weights $(\cK,w)$, $(\cL,v)$, a constant $c_\delta>0$, constants $\bomega,\bpi\in[0,1)$, and Lipschitz functions $\fj_{lk}:[g_-,g_+]\to[0,\infty)$, $(l,k)\in\cL\times\cK$, all independent of $n$. Put $\cJ_{lk}(\eta):=\fj_{lk}(\eta)/(h\delta)$. For $n$ large it must satisfy the following \emph{stencil conditions}, for all $t,z,\iota,k,l$, all $\eta\in[g_-,g_+]$ and all $\zeta\in\Y$:
\begin{enumerate}[label=(D\arabic*)]
\item\label{D1} \emph{positivity in the spot:} $\omega^\iota_k(t,z;\eta):=\eta\sum_l\cJ_{lk}(\eta)/\alpha^\iota_k(t,z)\le\bomega$;
\item\label{D2} \emph{positivity in the factor:} $\sum_k\cJ_{lk}(\eta)\,g_n(\zeta)\le\bpi\,\min\big(u^+_l(\zeta),u^-_l(\zeta)\big)$;
\item\label{D3} \emph{consistency:} $\sum_{l,k}\cJ_{lk}(\eta)\,kl=|\rho|/(2h\delta\sqrt\eta)$.
\end{enumerate}
For $\rho=0$ we take $\fj\equiv0$; then (D1)--(D3) hold with $\bomega=\bpi=0$ and any $\cK,\cL,c_\delta$.
\end{definition}

\begin{remark}[Role of the weights]\label{rem:weights}
The weights enter (D1) and (D2) through the base rates $\alpha^\iota_k=w_k/(2k^2h^2)$ 
(up to $O(h)$ for $k=1$) and $u^\iota_l=v_l\,g_n/(2l^2\delta^2)\,(1+o(1))$ (\cref{lem:factor}(ii)). 
With $\cJ_{lk}=\fj_{lk}/(h\delta)$ and $\delta=c_\delta h$, 
they can be written as the $n$-independent conditions
\[
\frac{2k^2}{c_\delta w_k}\,\eta\sum_l\fj_{lk}(\eta)\le\bomega\,(1+O(h)),\qquad \frac{2l^2c_\delta}{v_l}\sum_k\fj_{lk}(\eta)\le\bpi\,(1+o(1)).
\]
The left-hand sides are ``variance shares'': $w_k$ is the share of the spot variance carried by steps of size $kh$, 
and the first condition says that the joint moves with spot step $k$ use at most the fraction $\bomega$ of it; 
likewise $v_l$ and $\bpi$ for the factor. By the Cauchy--Schwarz inequality, these two conditions and (D3) imply 
$\rho^2\le\bomega\bpi(1+o(1))$.
\end{remark}

\begin{remark}[Terminology]\label{rem:monotone}
We call the stencil \emph{monotone} in the sense of positive difference schemes for mixed derivatives \cite{MW53,BZ03} and of Markov-chain approximation \cite{KD01}: by (D1) and (D2), all off-diagonal entries of the generator of the chain with joint moves are nonnegative, which is what the probabilistic interpretation needs. This is not monotonicity in the sense of Barles and Souganidis \cite{BS91}, and we do not claim that the nonlinear chain, whose rates depend on its law, is monotone in any comparison sense. The joint moves only redistribute rate between the pure moves, without changing the total spot and factor displacement rates. So (D3), which matches the covariance, is the only consistency condition, and (D1)--(D2) are the monotonicity conditions.
\end{remark}

We write $\omega_{lk}:=\eta\cJ_{lk}(\eta)/\alpha^\iota_k$, so that $\sum_l\omega_{lk}=\omega^\iota_k$. The part of the unit spot rate $\alpha^\iota_1$ which is not used by joint moves is $(1-\omega^\iota_1)\alpha^\iota_1$. In the chain with joint moves, a negative drift coefficient $\beta^\iota$ has to be covered by this part of the rate, multiplied by the smallest possible value $1/G$ of $s$, and not by all of $\alpha^\iota_1/G$ as in \cref{sec:spotrates}. The cap for the centred part of the drift is reduced accordingly. With
\begin{equation}\label{eq:alpha-circ}
\alpha^\circ_*:=\min_{\iota,t,z}\ \min_{\eta\in[g_-,g_+]}\big(1-\omega^\iota_1(t,z;\eta)\big)\,\alpha^\iota_1(t,z)\ \ge\ (1-\bomega)\,\alpha_*,\qquad\alpha_*=\min_{\iota,t,z}\alpha^\iota_1(t,z),
\end{equation}
we define, from now on,
\begin{equation}\label{eq:abar-corr}
\bar a:=\frac\theta G\,2h\,\alpha^\circ_*
\end{equation}
in place of \eqref{eq:abar}, which is the case $\alpha^\circ_*=\alpha_*$ of no joint moves. The splitting $a_n=a^{\rm c}+a^{\rm u}$ and the drift rates $\beta^\iota$ are given by the formulas of \cref{sec:spotrates}, in particular \eqref{eq:beta}, with this cap. Since it is not larger than the cap \eqref{eq:abar}, \cref{lem:spotrates} remains valid, as noted after its proof, and in addition
\begin{equation}\label{eq:beta-circ}
(\beta^\iota)^-\le\frac{\bar a}{2h}=\frac{\theta\,\alpha^\circ_*}G\le\frac\theta G\,\big(1-\omega^\iota_1(t,z;\eta)\big)\,\alpha^\iota_1(t,z)\qquad\text{for all }\iota,t,z\text{ and }\eta\in[g_-,g_+].
\end{equation}
The linear spot chain $\LL^Z_t$, with the rates $\lambda^\iota_k=\alpha^\iota_k+\beta^\iota\1_{k=1}$, thus depends on the stencil, but only through the cap. For $\rho\ne0$ the cap is smaller than in \cref{sec:spotrates} by a factor of at least $1-\bomega$, and still of order $\theta/h$. Since $\fj_{lk}$ is Lipschitz on $[g_-,g_+]$, there are constants $C_\cJ,C'_\cJ$ with
\begin{equation}\label{eq:J-bounds}
0\le\cJ_{lk}(\eta)\le\frac{C_\cJ}{h\delta},\qquad|\cJ_{lk}(\eta)-\cJ_{lk}(\eta')|\le\frac{C'_\cJ}{h\delta}|\eta-\eta'| .
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.9,>=stealth]
\foreach \x in {-3,...,3}\foreach \y in {-2,...,2}\fill[gray!40] (\x*0.7,\y) circle (0.8pt);
\draw[gray,thin,dashed] (-2.3,-2.3)--(2.3,2.3);
\foreach \k in {1,2,3}{\draw[->,thick] (0,0)--(\k*0.7-0.08,0);\draw[->,thick] (0,0)--(-\k*0.7+0.08,0);}
\foreach \l in {1,2}{\draw[->,thick,densely dotted] (0,0)--(0,\l-0.08);\draw[->,thick,densely dotted] (0,0)--(0,-\l+0.08);}
\foreach \k/\l in {1/1,2/1,2/2,3/2}{\draw[->,very thick,dashed] (0,0)--(\k*0.7*0.96,\l*0.96);\draw[->,very thick,dashed] (0,0)--(-\k*0.7*0.96,-\l*0.96);}
\fill (0,0) circle (2pt);
\node[right] at (2.3,0) {\small$z$}; \node[above] at (0,2.3) {\small$\zeta$};
\end{tikzpicture}
\caption{Moves from a state $(z,\zeta)$ for $\rho>0$ ($\varsigma=1$), schematically: pure spot moves (solid), pure factor moves (dotted) and joint moves (dashed). Every joint move $(\iota kh,\iota\varsigma l\delta)$ is paired with reductions of the pure spot move $(\iota kh,0)$ and the pure factor move $(0,\iota\varsigma l\delta)$ by the same rate, so the total spot and factor displacement rates are unchanged. In the wide stencil of \cref{lem:designs}, for each factor step $l\in[L_0,L_1]$ the joint moves use the two spot steps $k$ nearest to $\hat\varkappa(\eta)l$, with hat-function weights, so that they lie close to a ray whose slope depends on $\eta$; in the actual scheme $L_0$ and $L_1/L_0$ are large.}
\label{fig:stencils}
\end{figure}

\begin{lemma}[Monotone wide stencils]\label{lem:designs}
For every $|\rho|<1$ there is a monotone stencil.
\end{lemma}

The proof is in \cref{app:aux}.
In the stencil we construct, the joint moves for the factor step $l$ use the two spot steps nearest to $\hat\varkappa(\eta)l$, with hat-function weights, and harmonic step weights make the ratios in (D1) nearly independent of $k$. 

\begin{remark}[On the stencil]\label{rem:schemeB}
The wide stencil is a device for proving convergence for every $|\rho|<1$, not necessarily the best numerical method. 
For $|\rho|$ close to $1$ it needs very large step sets, 
because the spot steps have to cover $\hat\varkappa(\eta)l$ for every $\eta\in[g_-,g_+]$. 
It is shown in \cite{Rei18} that non-locality of Markov chain approximations on meshes cannot be avoided for
general two-dimensional diffusions.
By \cref{rem:weights}, every monotone stencil has $\bomega>\rho^2$ when $\rho\ne0$; the wide stencil reaches $\bomega$ close to $\rho^2/\pi_\circ$ 
for any $\pi_\circ\in(\rho^2,1)$. 

If $\rho^2\sqrt G<1$, unit steps suffice: $\cK=\cL=\{1\}$, $\fj_{11}(\eta)=|\rho|/(2\sqrt\eta)$ and 
$c_\delta=(g_+g_-)^{1/4}$ satisfy (D1)--(D3), with any $\bomega=\bpi\in(|\rho|G^{1/4},1)$, as one checks directly. This is the stencil of \cref{sec:brief}, which is used in the numerical tests of \cref{sec:numerics}.
\end{remark}

From now on we fix a monotone stencil. For $\rho=0$ this is the stencil with $\fj\equiv0$, and the chain defined next is the base chain.

With $\eta=\eta_p$ as in \cref{sec:nonlinear}, the joint rate is
\[
\Gamma_{lk}(t,z,\zeta):=\cJ_{lk}(\eta(z))\,g_n(\zeta);
\]
it does not depend on the sign $\iota$ of the move. From $(z,\zeta)$ the chain moves as follows ($\iota=\pm$, $k\in\cK$, $l\in\cL$):
\begin{center}\small
\begin{tabular}{lll}
\toprule
move & displacement & rate\\\midrule
pure spot & $(\iota kh,0)$ & $s\,\alpha^\iota_k+\beta^\iota\1_{k=1}-\sum_l\Gamma_{lk}$\\
pure factor & $(0,\iota l\delta)$ & $u^\iota_l-\sum_k\Gamma_{lk}$\\
joint & $(\iota kh,\iota\varsigma l\delta)$ & $\Gamma_{lk}$\\
\bottomrule
\end{tabular}
\end{center}
In the second row the subtracted rates are those of the joint moves with factor displacement $\iota l\delta$, which are the joint moves of spot sign $\iota\varsigma$. Since $\Gamma_{lk}$ does not depend on the sign, their total is $\sum_k\Gamma_{lk}$.

\emph{Positivity.} By (D1), $\sum_l\Gamma_{lk}=\frac{g_n}{\eta}\,\omega^\iota_k\alpha^\iota_k=s\,\omega^\iota_k\alpha^\iota_k\le\bomega\,s\,\alpha^\iota_k$, so the pure spot rate is $s(1-\omega^\iota_k)\alpha^\iota_k+\beta^\iota\1_{k=1}$. For $k\ge2$ this is at least $(1-\bomega)s\alpha^\iota_k\ge0$. For $k=1$, \eqref{eq:beta-circ} and $s\ge1/G$ give $(\beta^\iota)^-\le\theta(1-\omega^\iota_1)\alpha^\iota_1/G\le\theta s(1-\omega^\iota_1)\alpha^\iota_1$, so the pure spot rate is at least $(1-\theta)(1-\bomega)s\alpha^\iota_1\ge0$. By (D2), the pure factor rate is at least $(1-\bpi)u^\iota_l\ge0$.

\emph{Totals.} Adding back the joint moves, the total rate of a spot displacement $\iota kh$ is $s\alpha^\iota_k+\beta^\iota\1_{k=1}$, and the total rate of a factor displacement $\iota l\delta$ is $u^\iota_l$, as for the base chain.

Hence the chain with joint moves has the properties \ref{T1}--\ref{T3} of \cref{sec:nonlinear}: the rates are nonnegative, bounded for fixed $n$ and Lipschitz in $\eta$, by \eqref{eq:J-bounds}; the pure unit moves have rates at least $(1-\theta)(1-\bomega)s\alpha^\iota_1$ and $(1-\bpi)u^\iota_1$; and the totals are those of the base chain. We keep the notation $\LL^n_t[p]$, $p^n$, $q^n$, $\eta^n$ for this chain. By \cref{lem:wellposed}, its spot marginal solves the linear chain $\LL^Z$, which depends on the stencil only through the cap \eqref{eq:abar-corr}, and its factor marginal solves the same factor chain $\LL^Y$ as for $\rho=0$: the joint moves only redistribute rate between the moves.

\paragraph{The scheme in difference form.}
For the unit stencil of \cref{rem:schemeB}, the chain moves from $(z,\zeta)$ to the six neighbours $(z\pm h,\zeta)$, $(z,\zeta\pm\delta)$ and $(z\pm h,\zeta\pm\varsigma\delta)$, and its generator can be written out as in \eqref{eq:fd-form}. Let $\partial^\pm_h$, $\partial^0_h$ be the difference quotients of \cref{sec:spotrates} in the variable $z$, and $\partial^\pm_\delta\phi(z,\zeta):=\pm(\phi(z,\zeta\pm\delta)-\phi(z,\zeta))/\delta$ those in the variable $\zeta$. The joint move $(\iota h,\iota\varsigma\delta)$, together with the reductions of the two pure moves, contributes $\Gamma_{11}$ times the mixed second difference $\phi(z+\iota h,\zeta+\iota\varsigma\delta)-\phi(z+\iota h,\zeta)-\phi(z,\zeta+\iota\varsigma\delta)+\phi(z,\zeta)=\varsigma\,h\delta\,\partial^\iota_h\partial^{\iota\varsigma}_\delta\phi$, and $\Gamma_{11}=|\rho|g_n/(2h\delta\sqrt\eta)$. Hence
\begin{equation}\label{eq:fd-form-corr}
\begin{aligned}
\LL^n_t[p]\phi={}&\frac12\,\Big(s+h\big(|a_n|-\bar a\big)^+\Big)\,\partial^+_h\partial^-_h\phi+\Big(a_n-\frac{s\,c_n}2\Big)\,\partial^0_h\phi\\
&+\frac{\rho\,g_n}{2\sqrt\eta}\,\Big(\partial^+_h\partial^{\varsigma}_\delta+\partial^-_h\partial^{-\varsigma}_\delta\Big)\phi+\sum_{\iota=\pm}u^\iota_1\,\big(\phi(\cdot,\cdot+\iota\delta)-\phi\big),
\end{aligned}
\end{equation}
with $s=g_n(\zeta)/\eta(z)$ and the cap \eqref{eq:abar-corr}. The first two terms are the scheme of \cref{sec:spotrates} for the spot, and the last is the factor chain. The mixed derivative $\rho\,(g/\sqrt\eta)\,\phi_{z\zeta}$ of \eqref{eq:A-eta} is discretised by the mean of the two one-sided mixed differences along the diagonal which the correlation favours, forward--forward and backward--backward for $\rho>0$. This is the classical seven-point discretisation with nonnegative weights at the two diagonal neighbours \cite{MW53,KD01}; its negative weights at the four axial neighbours are what \ref{D1} and \ref{D2} bound, for every value of $\eta$, by the fractions $\bomega$ and $\bpi$ of the pure rates.

\subsection{The entropy inequality with joint moves}\label{sec:entropy-corr}

We use the notation of \cref{sec:entropy}, with one change. For a spot edge $e=(z,z+\iota kh)$ put $\omega_e:=\omega^\iota_k(t,z;\eta(z))\in[0,\bomega]$. Since $\sum_l\Gamma_{lk}=s\,\omega_e\alpha_e$, the rate of the pure spot move along $e$ is $s(1-\omega_e)\alpha_e+\beta_e$, and \eqref{eq:shift} is replaced by
\begin{equation}\label{eq:shift-corr}
s\,\alpha_e+\beta_e-\sum_l\Gamma_{lk}=(s-\mathfrak s_e)\,\alpha^\circ_e+\beta_e^+,\qquad\alpha^\circ_e:=(1-\omega_e)\,\alpha_e,\qquad\mathfrak s_e:=\frac{\beta_e^-}{\alpha^\circ_e}\in\Big[0,\frac\theta G\Big],
\end{equation}
where the bound on $\mathfrak s_e$ follows from \eqref{eq:beta-circ}. With these $\alpha^\circ_e$ and $\mathfrak s_e$, the tilted laws $\nu^e_z,\nu^e_{z'}$, the log-ratios $\tilde d_e$, the dissipations $D_{KL}$, $D_\beta$ and the remainder $\mathsf R_\beta$ are defined as in \cref{sec:entropy}, by \eqref{eq:tilted}--\eqref{eq:Rbeta}. For $\rho=0$ nothing changes. By \eqref{eq:alpha-ref}, the weights in $D_{KL}$ satisfy
\begin{equation}\label{eq:weights}
(1-\mathfrak s_e)\,\alpha^\circ_e\ge(1-\theta)(1-\bomega)\,\alpha_e\ge\tfrac12(1-\theta)(1-\bomega)\,\alpha^{\rm ref}_k .
\end{equation}
For $(\iota,l,k)$ write $z'=z+\iota kh$ and $\zeta'=\zeta+\iota\varsigma l\delta$ for the shifts of a joint move, and define
\[
\mathrm{dfc}^\iota_{lk}:=\sum_z\omega_{lk}(z)\,q(z)\,\alpha^\iota_k(t,z)\,\psi\big(d_{(z,z')}\big),\qquad
\mathrm{jnt}^\iota_{lk}:=\sum_{z,\zeta}\mu\,\Gamma_{lk}\,\Phi\big(r(z,\zeta),r(z',\zeta')\big),
\]
where $\omega_{lk}(z)=\eta(z)\cJ_{lk}(\eta(z))/\alpha^\iota_k(t,z)$ and $\mu,\Gamma_{lk}$ are evaluated at $(z,\zeta)$. Define also the reduced factor dissipation and the linear correlation term:
\begin{align*}
D^{\rm red}_Y&:=\sum_{\iota,l}\sum_{z,\zeta}\mu\Big(u^\iota_l-\sum_k\Gamma_{lk}\Big)\Phi\big(r(z,\zeta),r(z,\zeta+\iota l\delta)\big),\\
\Lin&:=\sum_{\iota,l,k}\sum_{z,\zeta}\mu\,\Gamma_{lk}\big[r(z',\zeta')-r(z',\zeta)-r(z,\zeta')+r(z,\zeta)\big].
\end{align*}
By (D2), $D^{\rm red}_Y\ge(1-\bpi)D_Y$.

\begin{lemma}[Entropy identity with joint moves]\label{lem:identity-corr}
For the chain with joint moves, on $(0,T]$,
\begin{equation}\label{eq:identity-corr}
\dot\cH=-D_{KL}-D_\beta-D_Y^{\rm red}+\sum_z\dot q\log\eta+\mathsf R_\beta+\Lin+\sum_{\iota,l,k}\big(\mathrm{dfc}^\iota_{lk}-\mathrm{jnt}^\iota_{lk}\big),
\end{equation}
and $|\mathsf R_\beta|\le\frac G{1-\theta}\sum_eq(z)|\beta_e||d_e|$.
\end{lemma}

The proof is in \cref{app:identity}; for $\rho=0$ the identity is \eqref{eq:identity}. Compared with the base chain, there are three new terms. The pure spot moves now cancel only the fraction $1-\omega_e$ of the term $\psi(d_e)$ in the mismatch; the rest is the \emph{deficit} $\mathrm{dfc}$. It is balanced by the dissipation $\mathrm{jnt}$ of the joint moves, up to lower-order terms, by the joint convexity of $\Phi$ (\cref{lem:jc}). The term $\Lin$ is the mismatch of the mixed second differences; it is linear in $r$, and is treated by two summations by parts (\cref{lem:xlin}).

The last two are of lower order: by \cref{lem:xlin,lem:jc}, which are stated and proved in \cref{app:entropy-proofs}, for every $\varepsilon>0$,
\begin{equation}\label{eq:corr-lower}
|\Lin|\le\varepsilon D_{KL}+C_\varepsilon\big(1+\E\zeta_t^2+\bI\big),\qquad\sum_{\iota,l,k}\big(\mathrm{dfc}^\iota_{lk}-\mathrm{jnt}^\iota_{lk}\big)\le\varepsilon D_{KL}+C_\varepsilon\big(1+\E\zeta_t^2+\bI\big).
\end{equation}

\begin{proposition}[Entropy inequality]\label{prop:ineq}
For the chain with joint moves there are $n_0$ and $C$ such that, for $n\ge n_0$ and $t\in(0,T]$,
\[
\dot\cH^n(t)\le-\tfrac12D^n_{KL}(t)-(1-\bpi)D^n_Y(t)+C\big(1+\bI^n(t)\big),\qquad\mathsf E^n(t)\le C\,D^n_{KL}(t).
\]
\end{proposition}

For $\rho=0$ this is \cref{prop:ineq-basic}.

\begin{proof}
Insert \cref{lem:lower} with $\varepsilon=(1-\theta)/(6G)$ and \eqref{eq:corr-lower} with $\varepsilon=\frac16$ into \eqref{eq:identity-corr}, use $D^{\rm red}_Y\ge(1-\bpi)D_Y$, and drop $-D_\beta\le0$. This gives
\[
\dot\cH\le-\tfrac12D_{KL}-(1-\bpi)D_Y+C\Big(1+\bI+\sum_zqa_n^2+\E\zeta_t^2\Big).
\]
Here $\sum_zq\,a_n^2\le C$ by \eqref{eq:qa2}, and $\E\zeta_t^2\le C$ by \cref{lem:wellposed}(ii) and \cref{lem:factor}(v). The bound on the energy follows as in \eqref{eq:grad-eta}, with the lower bound \eqref{eq:weights} on the weights of the unit edges.
\end{proof}

\begin{lemma}[Consistency with joint moves]\label{lem:consist-corr}
The statement of \cref{lem:consist} holds for every $\rho\in(-1,1)$, for the chain with joint moves and the generator \eqref{eq:A-eta}.
\end{lemma}

\begin{proof}
For each joint move, $\phi(z',\zeta')-\phi(z,\zeta)=[\phi(z',\zeta)-\phi(z,\zeta)]+[\phi(z,\zeta')-\phi(z,\zeta)]+[\phi(z',\zeta')-\phi(z',\zeta)-\phi(z,\zeta')+\phi(z,\zeta)]$, with $z'=z+\iota kh$, $\zeta'=\zeta+\iota\varsigma l\delta$. The first two pieces combine with the pure moves, whose rates were reduced by exactly $\Gamma_{lk}$, to give the generator of the base chain. So $\LL^n_t[p]\phi(z,\zeta)$ is the expression treated in \cref{lem:consist}, which is $\cA^\eta_t\phi$ without the cross term up to $C_\phi(h+\epsilon^Y_n)$, plus the \emph{joint part}
\[
\sum_{\iota,l,k}\Gamma_{lk}\big[\phi(z',\zeta')-\phi(z',\zeta)-\phi(z,\zeta')+\phi(z,\zeta)\big].
\]
If $|z|>P/4$ or $|\zeta|>\PY/4$, all values of $\phi$ that occur vanish. Otherwise $g_n=g$ at $\zeta$ and $\Gamma_{lk}=\cJ_{lk}(\eta)g(\zeta)$. The mixed second difference equals $(\iota kh)(\iota\varsigma l\delta)\phi_{z\zeta}+O(k^2h^2l\delta+kh\,l^2\delta^2)\|\phi\|_{C^3}=\varsigma\,kh\,l\delta\,\phi_{z\zeta}+O(h^3)$. Since $\Gamma_{lk}\le C(h\delta)^{-1}=O(h^{-2})$, the error terms sum to $O(h)$. By \ref{D3},
\[
\sum_{\iota,l,k}\Gamma_{lk}\,\varsigma\,kh\,l\delta=2\varsigma g(\zeta)h\delta\sum_{l,k}\cJ_{lk}(\eta)kl=2\varsigma g\frac{|\rho|}{2\sqrt\eta}=\frac{\rho g}{\sqrt\eta},
\]
which is the coefficient of $\phi_{z\zeta}$ in \eqref{eq:A-eta}.
\end{proof}

With these two results the base case extends to correlated noises. Under \cref{ass} and \ref{B2}--\ref{B3}, \cref{prop:regular} applies to the chain with joint moves; its part (iv), with $\kappa=\frac12$ by \cref{prop:ineq}, gives
\begin{equation}\label{eq:DB-corr}
\sup_{t\in[0,T]}\cH^n(t)+\int_0^TD^n_{KL}(t)\dd t\le C,
\end{equation}
and hence the energy bound \eqref{eq:DB}. So \cref{prop:limit} gives the conclusions of
\cref{thm:main} for every $\rho\in(-1,1)$. It remains to remove \ref{B2}--\ref{B3}, which is the topic
of \cref{sec:MI}.

\section{General initial laws}\label{sec:MI}

In this section, we extend the previous proof to arbitrary initial laws, subject only to bounded
second moments, as in \ref{A4}.
It is written for general $\vert \rho \vert < 1$ and uses the chain with joint moves of
\cref{sec:corrchain}, for a fixed monotone stencil. For $\rho=0$ it is the base chain; then $\bpi=0$ below, \cref{prop:ineq} is \cref{prop:ineq-basic}, and the section can be read without \cref{sec:corr}.

If $X_0$ and $Y_0$ are deterministic, then $p^n_0$ is a point mass and
$\cH^n(0)=-\log\gbar(\zeta_0)\ge\log(1/\delta)-C\to\infty$. For a general joint law $\cH^n(0)$
can be as large as order $\log(1/(h\delta))$, and $\bI^n(0)$ is not bounded either.
This prevents us from integrating \cref{prop:ineq} from $t=0$, as in \cref{prop:regular}.
Instead we use the factor dissipation $D_Y$, which played no role so far. It is coercive: a conditional law of the factor with small dissipation
is spread out, like a density with bounded Fisher information, and a law which is spread out has small entropy relative to $\gbar$ (\cref{lem:coercive}).
The entropy inequality then becomes a differential inequality which forces $\cH^n(t)$ below a bound that depends on $t>0$ only, whatever the initial law (\cref{prop:entry}).
This argument is due to Dufetelle \cite[Sections~6.3--6.4]{Duf26}, who uses it for a Galerkin approximation of the continuous equation;
it replaces a longer argument in an earlier version of this paper, by collision probabilities of coupled copies of the chain.

Recall that $D_Y=\sum_zq(z)D_{Y,z}$ with $D_{Y,z}:=\sum_{\iota,l}\sum_\zeta\gbar(\zeta)u^\iota_l(\zeta)\Phi\big(r(z,\zeta),r(z,\zeta+\iota l\delta)\big)$ and $r(z,\cdot)=\gamma_z/\gbar$.

\begin{lemma}[Coercivity of the factor dissipation]\label{lem:coercive}
Let the rates satisfy \ref{T1}--\ref{T3}. There is a constant $C_0$ such that, for $n$ large and $t\in(0,T]$,
\[
\cH\le\tfrac12\log\big(1+D_Y\big)+C_0 .
\]
\end{lemma}

The proof is in \cref{app:coercive}. It has three steps: the dissipation bounds a discrete $H^1$ norm of $\sqrt{\gamma_z}$, this bounds the maximum of $\gamma_z/\delta$, and a law with bounded density has bounded entropy relative to $\gbar$.

\begin{proposition}[Entropy at positive times]\label{prop:entry}
There are $n_0$ and a constant $K$ such that, for $n\ge n_0$, every initial law as in \ref{A4} and $t\in(0,T]$,
\[
\cH^n(t)<\tfrac12\log\frac Kt .
\]
\end{proposition}

\begin{proof}
By \cref{lem:coercive}, $D_Y\ge e^{2(\cH-C_0)}-1$. By \cref{prop:ineq} and \cref{lem:riccati}, on $(0,T]$,
\[
\dot\cH^n\le-(1-\bpi)D^n_Y+C\big(1+\bI^n\big)\le-c_1e^{2\cH^n}+\frac{C_1}t,\qquad c_1:=(1-\bpi)e^{-2C_0},
\]
with a constant $C_1$ which does not depend on $n$ or on the initial law; here we used $1+t^{-1}\le(1+T)/t$. Let $K:=(C_1+1)/c_1$ and $\varphi(t):=\frac12\log(K/t)$. Then
\[
-c_1e^{2\varphi(t)}+\frac{C_1}t=-\frac1t<-\frac1{2t}=\dot\varphi(t),
\]
so $\varphi$ is a strict supersolution of the differential inequality. For fixed $n$, $\cH^n=\sum_zq\KL(\gamma_z|\gbar)\le\max_\Y(-\log\gbar)<\infty$ on $[0,T]$, while $\varphi(t)\to\infty$ as $t\downarrow0$. So $\cH^n<\varphi$ on $(0,t_1]$ for some $t_1>0$. Suppose that $\cH^n<\varphi$ fails somewhere on $(0,T]$, and let $t_*>t_1$ be the first time at which $\cH^n(t_*)=\varphi(t_*)$. At $t=t_*$ we have $-c_1e^{2\cH^n(t)}+C_1/t<\dot\varphi(t)$, by the choice of $K$, and by continuity this holds on an interval $[t_*-\epsilon,t_*]\subset(t_1,t_*]$. Since $\cH^n-\varphi$ is Lipschitz on this interval and the differential inequality holds almost everywhere, $(\cH^n-\varphi)(t_*)<(\cH^n-\varphi)(t_*-\epsilon)<0$, a contradiction.
\end{proof}

\begin{proposition}[Uniform entropy and dissipation bounds]\label{prop:comp}
For $0<t_0\le T$ and $n$ large,
\[
\sup_{t\in[t_0,T]}\cH^n(t)+\int_{t_0}^TD^n_{KL}(t)\dd t\le C(t_0).
\]
In particular, the energy bound \eqref{eq:DB} holds.
\end{proposition}

\begin{proof}
The bound on $\cH^n$ is \cref{prop:entry}. On $(0,T]$, $p^n$ solves a finite-dimensional ODE with Lipschitz right-hand side and is strictly positive (\cref{lem:wellposed}), so $\cH^n$ is locally Lipschitz there and \cref{prop:ineq} can be integrated from $t_0$ to $T$. With $\cH^n(T)\ge0$ and \cref{lem:riccati},
\[
\tfrac12\int_{t_0}^TD^n_{KL}\le\cH^n(t_0)+C\int_{t_0}^T\big(1+\bI^n\big)\le\tfrac12\log\frac K{t_0}+C\big(T+\log(T/t_0)\big).
\]
The last assertion follows from $\mathsf E^n\le CD^n_{KL}$ (\cref{prop:ineq}).
\end{proof}

\begin{proof}[Proof of \cref{thm:log} and \cref{thm:main}]
The chain with joint moves has the properties \ref{T1}--\ref{T3} (\cref{sec:corrchain}), and \cref{thm:main}\ref{main-a} is \cref{lem:wellposed}. The energy bound \eqref{eq:DB} holds by \cref{prop:comp}, and the consistency \eqref{eq:consist-hyp} by \cref{lem:consist-corr}. So \cref{prop:limit} applies.
\end{proof}

The stability estimate passes to the limit, and gives the regularity of the leverage function stated in \cref{sec:mainresult}.

\begin{corollary}[Regularity of the leverage denominator and leverage function]\label{cor:regularity}
For a limit $(S,Y)$ as in \cref{thm:main}\ref{main-b}, let $q_S(t,\cdot)$ be the density of $S_t$, $\ell=\sigma_{\rm Dup}/\sqrt{\eta^S}$ the leverage function, and $\hat\eta(t,z):=\eta^S\big(t,\exp(\Lambda_t^{-1}z)\big)$ the leverage denominator in the transformed variables. For $0<t_0<T$,
\[
 \hat\eta\in L^2(t_0,T;H^1_{loc}(\R)),\qquad
 \int_{t_0}^T\int_\R\tilde q(t,z)|\partial_z\log\hat\eta(t,z)|^2\dd z\dd t\le C(t_0).
\]
Moreover, for a.e.\ $t\in[t_0,T]$ the functions $\eta^S(t,\cdot)$ and $\ell(t,\cdot)$ are weakly differentiable on $(0,\infty)$, and
\[
 \int_{t_0}^T\int_0^\infty q_S(t,S)\big(|S\partial_S\log\eta^S(t,S)|^2+|S\partial_S\log\ell(t,S)|^2\big)\dd S\dd t\le C(t_0).
\]
\end{corollary}

\begin{proof}
In this proof $\eta^n$ denotes the discrete denominator in the transformed coordinates, along the subsequence which converges to the given limit, and $\hat\eta$ is the function $\eta$ of \cref{lem:strong} for the limit process. By \cref{lem:strong}(iv), $\hat\eta\in L^2(t_0,T;H^1_{loc}(\R))$. For the weighted estimate, the energy bound \eqref{eq:DB}, which holds by \cref{prop:comp}, reads
\[
\int_{t_0}^T\int_{-P/2}^{P/2}\bar\varrho^n\,\big|\partial^+_h\bar\eta^n\big|^2\dd z\dd t=\int_{t_0}^T\mathsf E^n(t)\dd t\le C(t_0),
\]
where the spatial integral is over one period, not the whole periodic extension. On any fixed compact rectangle $\cD\subset[t_0,T]\times\R$, $\sqrt{\bar\varrho^n}\to\sqrt{\tilde q}$ uniformly (\cref{cor:density,prop:dupire}), and $\partial^+_h\bar\eta^n\to\partial_z\hat\eta$ weakly in $L^2(\cD)$, by the proof of \cref{lem:strong}(iv). So $\sqrt{\bar\varrho^n}\,\partial^+_h\bar\eta^n\to\sqrt{\tilde q}\,\partial_z\hat\eta$ weakly in $L^2(\cD)$. Lower semicontinuity of the norm and exhaustion by rectangles give $\int_{t_0}^T\int_\R\tilde q\,|\partial_z\hat\eta|^2\dd z\dd t\le C(t_0)$, and the first weighted estimate follows from $|\partial_z\log\hat\eta|\le|\partial_z\hat\eta|/g_-$, by the Sobolev chain rule.

For almost every time, let
\[
\eta(t,x):=\eta^S(t,e^x)=\hat\eta(t,\Lambda_tx),\qquad\ell_X(t,x):=\ell(t,e^x)=\sigma(t,x)/\sqrt{\eta(t,x)}.
\]
Composition with the bi-Lipschitz $C^1$ diffeomorphism $\Lambda_t$ and the Sobolev chain rule give
\[
 \partial_x\log\eta(t,x)=\sigma(t,x)^{-1}\partial_z\log\hat\eta(t,\Lambda_t(x)),\qquad
 \partial_x\log\ell_X=\frac{\partial_x\sigma}{\sigma}-\tfrac12\partial_x\log\eta .
\]
The density of $X_t=\log S_t$ is $q_X(t,x)=\tilde q(t,\Lambda_tx)/\sigma(t,x)$, and the change of variables $q_X(t,x)\dd x=\tilde q(t,z)\dd z$, $\sigma\ge\sigma_-$ and the bound on $\partial_x\sigma$ give the second weighted estimate in the variable $x$. Finally, under $x=\log S$ we have $(S\partial_Su)(S)=\partial_x(u\circ\exp)(\log S)$ for weakly differentiable $u$ and $q_S(t,S)\dd S=q_X(t,x)\dd x$, which gives the estimate as stated.
\end{proof}

\section{Implementation and numerical tests}\label{sec:numerics}

Here, we describe how the scheme is implemented, discuss its discretisation in time, and test it on four examples.
\Cref{thm:main} gives no rate of convergence. In the examples the leverage function converges with first order in the mesh width for $\theta=0$,
and with second order for $\theta$ close to one. One of the examples, with a local volatility surface which changes quickly in time, shows the limits of the scheme as analysed,
and we describe two modifications which overcome them.

\subsection{The scheme on a moving mesh}\label{sec:num-mesh}

We set $S_0=1$ by normalisation and take $(S_0,Y_0)$ deterministic. In place of the tori and cut-offs of \cref{sec:parameters}, 
which serve the proofs, we use the finite lattices 
$z_i=ih$, $-N_-\le i\le N_+$, and $\zeta_j=j\delta$, $-M_-\le j\le M_+$, 
chosen large enough that the mass near their ends is negligible, and remove all moves which leave the lattice 
(any joint moves together with their compensation in the pure moves).

\paragraph{The Lamperti transform as a moving mesh.}
The chain needs the coefficients $c$ and $a$ of \cref{sec:lamperti} at the lattice points, and the points $x_i(t):=\Lambda_t^{-1}(z_i)$ in the log-spot to which they correspond. Neither $\Lambda_t$ nor its inverse has to be computed by quadrature and root finding: by \eqref{eq:Lambda-inverse}, for fixed $t$ the function $z\mapsto\Lambda_t^{-1}(z)$ solves
\begin{equation}\label{eq:mesh-ode}
\partial_zx=\sigma(t,x),\qquad x(t,0)=0,
\end{equation}
and a single pass of a Runge--Kutta method in both directions from $z=0$, with step $h$ or a fraction of it, gives all the $x_i(t)$. With $\sigma_i:=\sigma(t,x_i(t))$, 
the definition of $c$ and the third identity in \eqref{eq:Lambda-inverse} give
\begin{equation}\label{eq:mesh-coef}
c(t,z_i)=\sigma_i+\frac{\sigma_{i+1}-\sigma_{i-1}}{x_{i+1}-x_{i-1}}+O(h^2),\qquad a(t,z_i)=-\frac{\dot x_i(t)}{\sigma_i}.
\end{equation}
In the tests we integrate the linear equation $\partial_z\dot x=\partial_t\sigma+\partial_x\sigma\,\dot x$, $\dot x(t,0)=0$ 
along with \eqref{eq:mesh-ode} by a Runge--Kutta method, with the derivatives of $\sigma$ in closed form. 
If only values of $\sigma_{\rm Dup}$ are available, finite differences can be used instead.
Since $c$ and $a$ vary slowly compared with the time step, 
we compute them once on a coarser time grid and interpolate linearly.

In these terms the chain on the fixed lattice $h\Z$ is a difference scheme for the log-spot on the moving mesh $(x_i(t))_i$, which is equidistributed with respect to the local volatility, $x_{i+1}-x_i\approx h\sigma_i$, and the drift $a$ is the velocity of the mesh in units of the local volatility: the $\beta$-moves compensate the motion of the mesh;
$a$ reflects the change in time of the shape of the smile. In Example 1 of \cref{sec:num-example} it is large only far from the money, where there is little mass; Example 3 is a case where it is large.

The transform makes the spot diffusion coefficient equal to $s=g/\eta$, so that the size of the joint moves relative to the pure moves depends on $G$ alone. On a uniform mesh in the log-spot the conditions \ref{D1}--\ref{D2} for unit steps would read $\rho^2\sqrt G\,\sigma_+/\sigma_-<1$ instead of $\rho^2\sqrt G<1$ (\cref{rem:schemeB}), with $\sigma_\pm$ the extreme values of the local volatility on the mesh.

\paragraph{Rates.}
We use unit steps, $\cK=\cL=\{1\}$, and the stencil of \cref{rem:schemeB}, which requires $\rho^2\sqrt G<1$. The moves and their rates are those displayed in \cref{sec:brief}, with $g$ and $V$ evaluated at the points $y_j=\Psi^{-1}(\zeta_j)$, which solve $\partial_\zeta y=\xi(y)/f(y)$, $y(0)=0$, as in \eqref{eq:mesh-ode}. The cap for the centred part of the drift is $\bar a=2h\theta\alpha^\circ_*/G$ as in \eqref{eq:abar-corr}, where $\alpha^\circ_*$ is the minimum in \eqref{eq:alpha-circ} over the lattice and the time grid; it is the fraction $\theta$ of the largest cap for which all rates are nonnegative for every $\eta\in[g_-,g_+]$, and $\bar a=\theta(1-\bomega)/(Gh)\,(1+O(h))$ with $\bomega=|\rho|G^{1/4}$.

By \eqref{eq:spot-moments}, the $\beta$-moves have the mean displacement rate $a$ and the second-moment rate $h|a^{\rm u}|$. The upwind part thus adds the numerical diffusion $\frac12h|a^{\rm u}|=\frac12h(|a|-\bar a)^+$ of \eqref{eq:fd-form} and \eqref{eq:fd-form-corr}, which makes the scheme with $\theta=0$ first-order accurate, and which is absent where $|a|\le\bar a$. Since $\bar a\to\infty$ for fixed $\theta>0$, for small $h$ the whole drift is centred in the region which carries the mass.

Without the cut-off of the potential in \cref{sec:factorchain}, the rates $u^\pm$ of the outward factor moves become small for large $|\zeta|$, and \ref{D2} fails there. In such states we scale $\Gamma$ down so that $\Gamma\le0.98\min(u^+,u^-)$ for all $\eta\in[g_-,g_+]$; in Example 1 below this concerns $|y|>0.47$, $0.95$ and $1.85$ for $h=0.2$, $0.1$ and $0.05$, and no state for smaller $h$. The total rates of the spot and of the factor displacements are not affected.

\subsection{Time stepping}\label{sec:num-time}

Let $R$ be a bound for the total rate of the moves out of any state. The joint moves do not increase this rate, so that
\[
R\le\frac{G}{h^2}+\frac{\|a\|_\infty}{h}+\max_\zeta(u^++u^-)\approx\Big(G+\frac{g_+}{c_\delta^2}\Big)\frac1{h^2}.
\]
The forward equation is stiff, with a nonlinearity which is rational in $p$. The simplest scheme is the explicit Euler method with step $\Delta t\le1/R$,
\[
p^{m+1}=p^m\big(I+\Delta t\,\LL^n_{t_m}[p^m]\big).
\]
Then $I+\Delta t\,\LL^n_{t_m}[p^m]$ is a stochastic matrix, so the scheme is a nonlinear Markov chain in discrete time (the chain of \cref{sec:scheme} with frozen rates): 
positivity and the total mass are preserved, and $\eta^m\in[g_-,g_+]$. Its cost is of order $h^{-4}$ operations, $h^{-2}$ unknowns times $h^{-2}$ steps, and its error in time is of order $\Delta t\sim h^2$, which matches the best accuracy in space.

\begin{proposition}[Exact calibration after discretisation in time]\label{prop:rk}
Apply an explicit Runge--Kutta method to the forward equation $\dot p=p\LL^n_t[p]$ of a chain with property \ref{T3}, and the same method with the same steps to the linear chain $\dot q=q\LL^Z_t$, started from $q^0=\sum_\zeta p^0(\cdot,\zeta)$. If all stage vectors of the first method are nonnegative, then $\sum_\zeta p^m(\cdot,\zeta)=q^m$ for all $m$. This is the case for the explicit Euler method with $R\,\Delta t\le1$.
\end{proposition}

\begin{proof}
For a nonnegative vector $p$ on $\Sst$, not necessarily of mass one, the computation in the proof of \cref{lem:wellposed}(i) gives $\sum_\zeta(p\LL^n_t[p])(z,\zeta)=(q\LL^Z_t)(z)$ with $q=\sum_\zeta p(\cdot,\zeta)$: it uses only $\sum_\zeta p(z,\zeta)s(z,\zeta)=q(z)$, which holds by the definition of $\eta_p$ if $q(z)>0$, and trivially if $q(z)=0$, since then $p(z,\cdot)=0$. The stages and the new value of a Runge--Kutta method are linear combinations of $p^m$ and of values of $p\mapsto p\LL^n_t[p]$ at earlier stages. Summing over $\zeta$, the marginals of the stages satisfy the recursion of the same method for the linear chain, and the claim follows by induction.
\end{proof}

The restriction $\Delta t\le1/R$ can be relaxed by stabilised explicit methods. The Runge--Kutta--Chebyshev method of second order \cite{SSV98} with $s$ stages is stable for steps $\tau$ with $2R\tau\le0.65\,s^2$, approximately \cite[Ch.~V]{HV03}. The number of evaluations of the right-hand side per unit of time is then of order $\sqrt{R/\tau}$ instead of $R$, and with $\tau\sim h$ the cost is of order $h^{-7/2}$. \Cref{prop:rk} applies, but positivity of the stages is not guaranteed. In our experiments the method fails when it is started from a Dirac mass, and works without negative values after a start-up with Euler steps on $[0,h]$. Implicit methods, such as the alternating direction schemes used in \cite{RMQ07,WD17,WH16}, reduce the cost to order $h^{-3}$, but the leverage function is then taken from an earlier time level or from an inner iteration, and \cref{prop:rk} has no direct analogue.

\subsection{Examples}\label{sec:num-example}

\paragraph{Models.} In all examples $S_0=1$, the factor is an Ornstein--Uhlenbeck process, $\dd Y=-\kappa Y\dd t+\lambda\dd B$ with $\kappa=1$, $\lambda=0.5$ and $Y_0=0$, the correlation is $\rho=-0.5$, and
\[
f(y)=\exp\Big(\frac{2L_f}\pi\arctan\frac{\pi\,\beta_f\,y}{2L_f}\Big),
\]
so that $f(y)=e^{\beta_fy+O(y^3)}$ near $Y_0$ and $e^{-L_f}<f<e^{L_f}$. This is a bounded version of the exponential Ornstein--Uhlenbeck volatility of \cite{RMQ07}, as \ref{A2} requires. The volatility of $\log f(Y)$ at $Y_0$, the vol-of-vol, is $\beta_f\lambda$. The local volatility has the form, with $x=\log(S/S_0)$,
\[
\sigma_{\rm Dup}(t,S)=\sigma_{\rm atm}(t)\exp\Big(-\gamma_{\rm sk}(t)\tanh\frac x{L_{\rm sk}}+\nu(t)\Big(1-\operatorname{sech}\frac x{L_\nu}\Big)\Big),
\]
with a level $\sigma_{\rm atm}$, a skew $\gamma_{\rm sk}$ and a smile $\nu$, and satisfies \ref{A1}. The four examples are the following; see \cref{fig:model}.

\emph{Example 1: skew and term structure.} Here
\[
\sigma_{\rm atm}(t)=0.22-0.04\,e^{-t},\qquad\gamma_{\rm sk}(t)=0.4+0.4\,e^{-2t},\qquad\nu=0.2,\qquad L_{\rm sk}=L_\nu=0.3,
\]
and $L_f=\log\frac32$, $\beta_f=1$. The skew is steep for short maturities and flattens, and the level increases. The local volatility takes values in $[0.096,0.489]$, and $\frac23<f<\frac32$, so that $G=(3/2)^4$, $\rho^2\sqrt G=0.5625$, $c_\delta=1$ and $\bomega\approx0.75$. At each of the maturities considered below, the local volatility varies by a factor between $2.4$ and $2.8$ over the spots between the $0.1\%$ and $99.9\%$ quantiles, so that the unit stencil would not be monotone on a uniform mesh in the log-spot.

\emph{Example 2: constant volatility.} Here $\sigma_{\rm Dup}\equiv0.2$, with $f$ as in Example 1. The local volatility model is the Black--Scholes model, and the calibrated model is a `fake' geometric Brownian motion: a process with stochastic volatility whose marginal laws are those of a geometric Brownian motion.
Moreover $a\equiv0$, so that the mesh does not move and the upwind and the centred scheme coincide.

\emph{Example 3: a smile which turns into a skew.} Here
\[
\sigma_{\rm atm}=0.16,\quad\ \gamma_{\rm sk}(t)=1.3\,\big(1-e^{-(t/0.6)^2}\big),\quad\ \nu(t)=1.5\,e^{-(t/0.35)^2},\quad\ L_{\rm sk}=0.4,\quad\ L_\nu=0.15,
\]
with $f$ as in Example 1. The implied volatility is U-shaped for short maturities, and for long maturities it is a skew, which for $T=2$ falls from $0.28$ to $0.11$ over the strikes shown in \cref{fig:iv}(b); the local volatility takes values in $[0.044,0.717]$. The surface changes quickly during the first year, and so does the mesh: $|a|$ is as large as $6.3$ where the spot has mass, against $0.55$ in Example 1. This is a test of the treatment of the drift.

\emph{Example 4: larger vol-of-vol.} The local volatility is that of Example 1, and $L_f=\log\frac74$, $\beta_f=2$. The vol-of-vol is $100\%$ instead of $50\%$, $\frac47<f<\frac74$, and the standard deviation of $\log f(Y_1)$ is $0.32$ instead of $0.20$. Here $G=(7/4)^4\approx9.4$, $\rho^2\sqrt G\approx0.77$ and $\bomega=0.875$: the condition $\rho^2\sqrt G<1$ for the unit stencil holds, with little room. Since it has been reported that numerical calibration fails when the vol-of-vol is large \cite{GHL12}, this is a test of the robustness of the scheme in this respect, within the class of bounded $f$.

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{figs/fig_model.pdf}
\caption{The examples. (a) Local volatility of Examples 1 and 4 at $t=\frac14,\frac12,1,2$ (light to dark) and at $t=0$ (dashed). (b) The same for Example 3. (c) The volatility function $f$ of Examples 1 to 3 and that of Example 4, and, dashed, the exponential.}
\label{fig:model}
\end{figure}

\paragraph{Discretisation.} The lattice covers $y\in[-2.2,2.2]$ and $z\in[-8,9]$, except in Example 3, where it covers $z\in[-10,32]$: mass which has moved to high spots while the right wing of the smile is high remains there when the local volatility falls to $0.044$, and in the Lamperti variable this region is stretched. The time step of the Euler method is $\Delta t=0.9/R$, and $c$, $a$ are tabulated with spacing $1/200$ in time. We compare the upwind scheme, $\theta=0$, with the centred scheme, $\theta=0.9$. Computing times are for a C implementation on 
two virtual cores of an Intel Xeon processor (2.30 GHz); in repeated runs they vary by up to a quarter.

\paragraph{Error measures.} Reference prices for the local volatility model are computed from Dupire's forward equation for call prices in the log-strike on a fine mesh; they are accurate to about $0.04$ basis points of implied volatility, and exact in Example 2. We report
\[
E_{\rm IV}(h):=\max_T\max_{K\in I_T}\big|\Sigma^n(T,K)-\Sigma(T,K)\big|,\qquad E_1(h):=\max_T\int_0^\infty\big|C^n(T,K)-C(T,K)\big|\dd K,
\]
where $\Sigma$ and $C$ are the implied volatility and the call price of the local volatility model, $\Sigma^n$ and $C^n$ those of the chain, $T\in\{\frac14,\frac12,1,2\}$, and $I_T$ is the set of strikes with $\log(K/S_0)\in[-2.5,2]\cdot0.2\sqrt T$, about two standard deviations on either side. The first is the measure used in practice. The second is an absolute integrated call price distance. Prices of the chain at strikes between mesh points are obtained by cubic interpolation of the prices at the mesh points. For the leverage function we report the maximum over $T$ of the errors of $\ell^n/\sigma_{\rm Dup}=(\eta^n)^{-1/2}$, in the maximum norm over the spots between the $0.5\%$ and $99.5\%$ quantiles of $S_T$ and in $L^1$ with respect to the law of $S_T$, against a run with $h=0.0125$: of the centred scheme in Examples 1 and 2, and of its modification B of \cref{sec:num-mod} in Examples 3 and 4.

\subsection{Results for the scheme of \cref{sec:scheme}}\label{sec:num-results}

\begin{table}[tp]
\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{llrrrrrrrrr}
\toprule
 & & & & \multicolumn{2}{c}{time (s)} & \multicolumn{2}{c}{$E_{\rm IV}$ (bp)} & $E_1$ & \multicolumn{2}{c}{leverage, $\theta=0.9$}\\
\cmidrule(lr){5-6}\cmidrule(lr){7-8}\cmidrule(lr){10-11}
Ex. & $h$, $N$ & lattice & steps & Euler & RKC & $\theta=0$ & $\theta=0.9$ & $\theta=0.9$ & max & $L^1$\\
\midrule
1 & $0.2$ & $86\times49$ & $509$ & $0.01$ &  & $43.5$ & $33.0$ & $1.7\cdot10^{-4}$ & $3.2\cdot10^{-3}$ & $6.6\cdot10^{-4}$\\
 & $0.1$ & $171\times95$ & $1\,792$ & $0.06$ &  & $20.6$ & $7.90$ & $4.3\cdot10^{-5}$ & $1.1\cdot10^{-3}$ & $1.7\cdot10^{-4}$\\
 & $0.05$ & $341\times187$ & $6\,760$ & $0.83$ & $0.32$ & $10.1$ & $1.94$ & $1.1\cdot10^{-5}$ & $2.7\cdot10^{-4}$ & $4.1\cdot10^{-5}$\\
 & $0.025$ & $681\times372$ & $26\,280$ & $13.7$ & $5.30$ & $4.99$ & $0.48$ & $2.7\cdot10^{-6}$ & $5.4\cdot10^{-5}$ & $8.2\cdot10^{-6}$\\
 & $0.0125$ & $1361\times743$ & $103\,560$ & $245$ & $47.0$ & $2.48$ & $0.11$ & $6.7\cdot10^{-7}$ &  & \\
 & order & & & & & $1.03$ & $2.04$ & $1.99$ & $2.0$ & $2.0$\\
\cmidrule(l){2-11}
 & $N=10^4$ & particles & $400$ & \multicolumn{2}{c}{$0.24$} & \multicolumn{2}{c}{$60.6$} & & $3.0\cdot10^{-2}$ & $5.0\cdot10^{-3}$\\
 & $N=10^5$ &  & $400$ & \multicolumn{2}{c}{$2.20$} & \multicolumn{2}{c}{$17.6$} & & $1.7\cdot10^{-2}$ & $2.0\cdot10^{-3}$\\
 & $N=10^6$ &  & $400$ & \multicolumn{2}{c}{$22.7$} & \multicolumn{2}{c}{$13.0$} & & $5.1\cdot10^{-3}$ & $9.0\cdot10^{-4}$\\
\midrule
2 & $0.2$ & $86\times49$ & $421$ & $0.01$ &  & $36.5$ & $36.5$ & $1.6\cdot10^{-4}$ & $4.9\cdot10^{-3}$ & $1.1\cdot10^{-3}$\\
 & $0.1$ & $171\times95$ & $1\,620$ & $0.07$ &  & $8.87$ & $8.87$ & $3.9\cdot10^{-5}$ & $1.3\cdot10^{-3}$ & $2.7\cdot10^{-4}$\\
 & $0.05$ & $341\times187$ & $6\,440$ & $0.90$ & $0.51$ & $2.20$ & $2.20$ & $9.8\cdot10^{-6}$ & $3.2\cdot10^{-4}$ & $6.4\cdot10^{-5}$\\
 & $0.025$ & $681\times372$ & $25\,560$ & $15.7$ & $6.24$ & $0.55$ & $0.55$ & $2.4\cdot10^{-6}$ & $6.4\cdot10^{-5}$ & $1.3\cdot10^{-5}$\\
 & $0.0125$ & $1361\times743$ & $102\,160$ & $283$ & $51.5$ & $0.14$ & $0.14$ & $6.1\cdot10^{-7}$ &  & \\
 & order & & & & & $2.01$ & $2.01$ & $2.00$ & $2.0$ & $2.0$\\
\cmidrule(l){2-11}
 & $N=10^4$ & particles & $400$ & \multicolumn{2}{c}{$0.22$} & \multicolumn{2}{c}{$55.1$} & & $4.5\cdot10^{-2}$ & $5.7\cdot10^{-3}$\\
 & $N=10^5$ &  & $400$ & \multicolumn{2}{c}{$2.44$} & \multicolumn{2}{c}{$17.1$} & & $2.2\cdot10^{-2}$ & $2.1\cdot10^{-3}$\\
 & $N=10^6$ &  & $400$ & \multicolumn{2}{c}{$29.9$} & \multicolumn{2}{c}{$5.07$} & & $6.5\cdot10^{-3}$ & $9.2\cdot10^{-4}$\\
\midrule
3 & $0.2$ & $211\times49$ & $2\,212$ & $0.09$ &  & $217$ & $212$ & $7.9\cdot10^{-4}$ & $1.1\cdot10^{-2}$ & $1.2\cdot10^{-3}$\\
 & $0.1$ & $421\times95$ & $5\,199$ & $0.71$ &  & $107$ & $95.8$ & $2.3\cdot10^{-4}$ & $5.0\cdot10^{-3}$ & $3.9\cdot10^{-4}$\\
 & $0.05$ & $841\times187$ & $13\,600$ & $6.05$ & $1.87$ & $52.3$ & $39.8$ & $5.2\cdot10^{-5}$ & $2.0\cdot10^{-3}$ & $9.7\cdot10^{-5}$\\
 & $0.025$ & $1681\times372$ & $39\,880$ & $82.8$ & unstable & $25.9$ & $14.2$ & $8.2\cdot10^{-6}$ & $3.8\cdot10^{-4}$ & $1.7\cdot10^{-5}$\\
 & $0.0125$ & $3361\times743$ & $130\,800$ & $1043$ & unstable & $12.9$ & $3.48$ & $1.2\cdot10^{-6}$ &  & \\
 & order & & & & & $1.02$ & $1.46$ & $2.36$ & $2.2$ & $2.3$\\
\cmidrule(l){2-11}
 & $N=10^4$ & particles & $400$ & \multicolumn{2}{c}{$0.32$} & \multicolumn{2}{c}{$200$} & & $3.6\cdot10^{-2}$ & $4.8\cdot10^{-3}$\\
 & $N=10^5$ &  & $400$ & \multicolumn{2}{c}{$2.55$} & \multicolumn{2}{c}{$27.9$} & & $1.5\cdot10^{-2}$ & $2.0\cdot10^{-3}$\\
 & $N=10^6$ &  & $400$ & \multicolumn{2}{c}{$23.8$} & \multicolumn{2}{c}{$15.4$} & & $7.8\cdot10^{-3}$ & $8.4\cdot10^{-4}$\\
\midrule
4 & $0.2$ & $86\times50$ & $791$ & $0.01$ &  & $47.8$ & $43.5$ & $2.0\cdot10^{-4}$ & $1.5\cdot10^{-2}$ & $4.3\cdot10^{-3}$\\
 & $0.1$ & $171\times99$ & $2\,924$ & $0.13$ &  & $21.2$ & $15.1$ & $4.9\cdot10^{-5}$ & $4.2\cdot10^{-3}$ & $5.7\cdot10^{-4}$\\
 & $0.05$ & $341\times197$ & $11\,280$ & $2.20$ & $0.88$ & $10.3$ & $4.09$ & $1.1\cdot10^{-5}$ & $7.6\cdot10^{-4}$ & $1.4\cdot10^{-4}$\\
 & $0.025$ & $681\times393$ & $44\,360$ & $46.7$ & $8.62$ & $5.04$ & $0.51$ & $2.7\cdot10^{-6}$ & $1.5\cdot10^{-4}$ & $2.8\cdot10^{-5}$\\
 & $0.0125$ & $1361\times785$ & $175\,960$ & $621$ & $83.7$ & $2.49$ & $0.12$ & $6.7\cdot10^{-7}$ &  & \\
 & order & & & & & $1.06$ & $2.18$ & $2.07$ & $2.1$ & $1.9$\\
\cmidrule(l){2-11}
 & $N=10^4$ & particles & $400$ & \multicolumn{2}{c}{$0.26$} & \multicolumn{2}{c}{$57.9$} & & $4.2\cdot10^{-2}$ & $7.5\cdot10^{-3}$\\
 & $N=10^5$ &  & $400$ & \multicolumn{2}{c}{$2.55$} & \multicolumn{2}{c}{$17.9$} & & $2.2\cdot10^{-2}$ & $3.0\cdot10^{-3}$\\
 & $N=10^6$ &  & $400$ & \multicolumn{2}{c}{$34.1$} & \multicolumn{2}{c}{$12.5$} & & $1.1\cdot10^{-2}$ & $1.3\cdot10^{-3}$\\
\bottomrule
\end{tabular}
\caption{The scheme of \cref{sec:scheme} with mesh width $h$ and the particle method with $N$ particles, for the four examples. For the chain: lattice sizes, number of Euler steps on $[0,2]$, computing times, and errors. The orders are least-squares slopes over the meshes shown for $E_{\rm IV}$ and $E_1$, and those of the differences between the last two pairs of successive meshes for the leverage function. The Runge--Kutta--Chebyshev method uses $\tau=0.01,0.005,0.005$ for $h=0.05,0.025,0.0125$; it is unstable in Example 3 for $h\le0.025$. In Example 2 the schemes with $\theta=0$ and $\theta=0.9$ coincide. For the particle method (\cref{sec:num-particle}): number of time steps, computing time, and mean errors of the implied volatilities and of the leverage function over the runs.}
\label{tab:conv}
\end{table}

\paragraph{Positivity and exact calibration.} In all runs reported in this section, for all examples, meshes and variants of the scheme, $p^m$ is nonnegative, the total mass is one up to rounding, and the spot marginal of the two-dimensional chain and the solution of the linear chain with the same time steps differ by at most $3\cdot10^{-16}$. The calibration error is therefore that of the linear chain as an approximation of the local volatility model, and for $h<0.0125$ we compute it from the linear chain.

\paragraph{Examples 1 and 2.} \Cref{fig:iv} shows the implied volatilities for $h=0.05$, and \cref{fig:conv}(a),(b) and \cref{tab:conv} the errors. In Example 1 the upwind scheme is first-order accurate, with an error of $5$ basis points for $h=0.025$, which is largest at high strikes and short maturities. The centred scheme is second-order accurate, with errors of $1.9$, $0.5$ and $0.1$ basis points for $h=0.05,0.025,0.0125$; below $0.03$ basis points the error of the reference prices is visible. The cap $\bar a$ is $0.85$ for $h=0.05$, while $|a|\le0.55$ on a set which has probability $0.999$ at each of the four maturities, so that almost all of the drift is centred. For smaller $\theta$ the second order sets in later: with $\theta=0.09$, $E_{\rm IV}$ is $17.8$, $7.3$, $2.4$ and $0.32$ basis points for $h=0.1,\dots,0.0125$, between the errors of the two schemes, and agrees with that of $\theta=0.9$ for $h=0.00625$. If the coefficients $c$ and $a$ are computed from values of $\sigma_{\rm Dup}$ alone, by \eqref{eq:mesh-coef} with differences in time, $E_{\rm IV}$ changes by less than $5\%$. In Example 2 the errors are of the same size, $2.2$, $0.55$ and $0.14$ basis points for $h=0.05,0.025,0.0125$, and of second order.

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{figs/fig_iv.pdf}
\caption{Top: implied volatilities of the local volatility model (lines) and of the calibrated chain with $h=0.05$ (dots), for (a) Example 1, with $\theta=0.9$, and (b) Example 3, with the modification B of \cref{sec:num-mod}. The range of strikes is wider than the sets $I_T$ on which $E_{\rm IV}$ is measured, whose ends are marked by bars. Bottom: differences in Example 1 for $h=0.05$, for (c) the upwind scheme, $\theta=0$, and (d) the centred scheme, $\theta=0.9$.}
\label{fig:iv}
\end{figure}

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{figs/fig_conv.pdf}
\caption{Example 1: errors against the mesh width $h$, for $\theta=0$ (upwind drift) and $\theta=0.9$ (centred drift): (a) $E_{\rm IV}$; (b) $E_1$; (c) differences of the leverage functions for $h$ and $h/2$, relative to $\sigma_{\rm Dup}$, in $L^1$ with respect to the law of $S_T$, maximum over the four maturities. The corresponding plots for the other examples are in \cref{fig:conv-app}.}
\label{fig:conv}
\end{figure}

The leverage functions are shown in \cref{fig:leverage,fig:leverage2,fig:leverage3,fig:leverage4} in \cref{app:numerics}. In Example 1 the ratio $\ell/\sigma_{\rm Dup}$ lies between $0.75$ and $1.13$ where the spot has mass, and is below one for low spots, which for $\rho<0$ go with a high factor. The denominator $\eta$ takes values in $[0.79,1.76]$ there, a much smaller interval than $[g_-,g_+]=[0.44,2.25]$. In Example 2 these ranges are almost the same: the leverage function of the fake Brownian motion is far from constant. Under refinement the leverage function converges, with the same orders as the prices (\cref{fig:conv}(c)): for the centred scheme the differences between successive meshes decrease by factors of four, and in Example 1 the error for $h=0.05$ is $3\cdot10^{-4}$ in the maximum norm. The upwind scheme converges to the same limit with first order; for $h=0.0125$ the two differ by $1.6\cdot10^{-4}$. We see no sign of non-uniqueness or of oscillations in the mesh width, so the convergence along subsequences in \cref{thm:main} appears to be convergence of the whole sequence here. In Example 1 the Runge--Kutta--Chebyshev method with the steps of \cref{tab:conv} reproduces the leverage function of the Euler method up to $5\cdot10^{-5}$, $1.5\cdot10^{-5}$ and $6\cdot10^{-6}$ and gives calibration errors of $2.3$, $0.6$ and $0.16$ basis points, in $20$ to $40\%$ of the computing time; its marginal agrees with the linear chain integrated by the same method up to rounding, as in \cref{prop:rk}. In Example 2 it behaves in the same way.

\paragraph{Example 3.} The scheme remains positive and exactly calibrated, and it converges, but the errors are much larger: with $\theta=0.9$, $E_{\rm IV}$ is $40$, $14$ and $3.5$ basis points for $h=0.05,0.025,0.0125$, and the second order is reached only for $h\le0.0125$; for $h=0.00625$ the error is $0.26$ basis points. Three things come together.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Accuracy.} The cap $\bar a$ is $0.73$, $1.61$ and $3.39$ for $h=0.05,0.025,0.0125$, while $|a|$ reaches $6.3$ on the set which carries $99.9\%$ of the mass. Up to $7\%$, $2\%$ and $0.4\%$ of the mass is where the drift exceeds the cap; there the excess is treated by upwind differences, and the scheme is of first order.
\item \emph{Cost.} The lattice is longer by a factor $2.5$, and at its far end $|a|$ exceeds $150$, which enters the bound $R$ for the rates and hence the time step: the number of steps is twice that of Example 1 for $h=0.05$.
\item \emph{Stabilised time stepping.} For $h\le0.025$ the Runge--Kutta--Chebyshev method is unstable. The instability starts far from the money, where the chain has no mass and $h|a|$ is of order one.
Stabilised explicit methods are primarily designed for diffusion; with a transport term of size $|a|$ their step is restricted, roughly to $\tau\lesssim1/|a|^2$, which counteracts their advantage here.
\end{itemize}

\paragraph{Example 4.} With twice the vol-of-vol and almost twice the ratio $G$, the scheme behaves as in Example 1, with larger constants. The time step is smaller by a factor $1.7$, since $R$ grows with $G$. The cap is small, $\bar a=0.10$, $0.22$, $0.46$ and $0.94$ for $h=0.1,\dots,0.0125$, because of the factor $(1-\bomega)/G$, so that the second order of the calibration error sets in for $h\le0.025$, as for small $\theta$ in Example 1; for these meshes the error is that of Example 1. The leverage function converges with second order, with errors which are about three times those of Example 1 for the same mesh. On the coarse meshes part of this is due to the reduction of the joint rates in states where \ref{D2} fails (\cref{sec:num-mesh}), which carry up to $22\%$ of the mass for $h=0.1$, up to $3\%$ for $h=0.05$ and at most $0.01\%$ for $h\le0.025$. The leverage ratio $\ell/\sigma_{\rm Dup}$ lies between $0.64$ and $1.10$ and $\eta$ in $[0.83,2.41]$ where the spot has mass. The Runge--Kutta--Chebyshev method is stable. We see no loss of stability or accuracy which would indicate a failure of the calibration for large vol-of-vol, for bounded $f$: at every mesh the calibration error is that of the linear chain, in which $f$ enters only through the cap.

\subsection{Large drift: two modifications of the scheme}\label{sec:num-mod}

In the scheme of \cref{sec:scheme,sec:corr} the centred part of the drift is limited by the cap $\bar a\approx\theta(1-\bomega)/(Gh)$, which is $0.044/h$ in Examples 1 to 3 and $0.012/h$ in Example 4. It is dictated by two worst cases: a negative drift coefficient $-|a^{\rm c}|/(2h)$ has to be covered by the diffusion rate for the smallest possible variance ratio $s=1/G$, and by the part $1-\bomega$ of it which is left by the joint moves for the largest possible $\eta$. For Examples 3 and 4 we therefore also test two modifications of the rates, which remove the first and then both of these restrictions. 
The rates remain nonnegative and Lipschitz in $\eta$, and the total rate of each spot displacement remains affine in $s$, with the sum $\lambda^\iota$, so that the proofs of \cref{lem:wellposed} and \cref{prop:rk} apply and the scheme stays positive and exactly calibrated, to the linear chain with the larger cap. We have not extended the entropy estimate, and hence the convergence proof, to them.

\emph{Modification A: compensated centring.} Only the sum $\lambda^\iota=\alpha^\iota+\beta^\iota$ enters the spot marginal, because $\sum_\zeta p\,s=q$. So a rate $\kappa=\kappa(t,z)\ge0$ can be moved from the part of the pure spot rate which is multiplied by $s$ to the part which is not:
\[
s\,(\alpha^\iota-\kappa)+(\beta^\iota+\kappa)-\Gamma=s\,\alpha^\iota+\beta^\iota-\Gamma+\kappa\,(1-s).
\]
Let $A:=\min(\alpha^+,\alpha^-)$, $\alpha^\circ:=A-|\rho|f_+/(2h\delta)$, where the last term is the largest value of $\Gamma/s$, and $b:=|a^{\rm c}|/(2h)$. With a second parameter $\vartheta\in(0,1)$ we take
\[
\bar a:=2h\,\alpha^\circ\Big(\vartheta\Big(1-\frac\theta G\Big)+\frac\theta G\Big),\qquad\kappa:=\frac{\big(b-\theta\alpha^\circ/G\big)^+}{1-\theta/G},
\]
and $\beta^\iota$ as in \eqref{eq:beta} with this cap. Then $\kappa=0$ where $|a|$ is below the cap \eqref{eq:abar-corr}, $\kappa\le\vartheta\alpha^\circ$, and $(\beta^\iota+\kappa)^-\le\frac\theta G(\alpha^\circ-\kappa)$, so that the pure spot rate is at least $(1-\theta)(1-\vartheta)\,s\,\alpha^\circ$. The cap is larger than \eqref{eq:abar-corr} by a factor of about $G\vartheta/\theta$. In the difference form \eqref{eq:fd-form-corr}, the coefficient of $\frac12\partial^+_h\partial^-_h\phi$ becomes
\[
(1-\varepsilon)\,s+\varepsilon+h\big(|a_n|-\bar a\big)^+,\qquad\varepsilon:=2h^2\kappa\le\vartheta\,(1-\bomega).
\]
Where the drift is too large for the smallest diffusion coefficient, the stochastic variance $s$ is blended with its conditional mean $1$. This is a perturbation of order $h|a|$, like the artificial diffusion of the upwind scheme, but it has mean zero given the spot and does not reach the marginal.

\emph{Modification B: a limiter on the joint rates.} The linear chain itself has nonnegative rates for $|a|<2hA\approx1/h$. In B it is centred up to $\bar a:=\vartheta\,2hA$, and at each state the chain works with the actual value $\eta=\eta(z)$ instead of the worst case. Let $s_{\min}:=g_-/\eta$, $w:=|\rho|\sqrt\eta/(2h\delta)=\Gamma/s$ and $\varphi:=\theta s_{\min}(1-\vartheta)+\vartheta$. If $b\le(A-w)\varphi$, then $\kappa:=\big(b-\theta s_{\min}(A-w)\big)^+/(1-\theta s_{\min})$ and the joint rates are unchanged. Otherwise the joint rates at this state are multiplied by $w'/w$, where $w':=A-b/\varphi$, and $\kappa:=\vartheta(A-w')$. In the second case the covariance of spot and factor is reduced by a relative amount of at most $b/(\varphi w)$, which is of order $h|a|$; the consistency condition \ref{D3} then holds up to this error.

In both variants we take $\vartheta=\theta=0.9$, and the Euler step from the largest rate on each time interval of length $0.05$ instead of $[0,T]$.

\begin{table}[tp]
\centering\footnotesize\setlength{\tabcolsep}{2.1pt}
\begin{tabular}{llrrrrrrrrrrrrr}
\toprule
 & & \multicolumn{2}{c}{steps} & \multicolumn{2}{c}{time (s)} & \multicolumn{3}{c}{$E_{\rm IV}$ (bp)} & \multicolumn{3}{c}{leverage, max} & \multicolumn{3}{c}{leverage, $L^1$}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(lr){7-9}\cmidrule(lr){10-12}\cmidrule(lr){13-15}
Ex. & $h$ & \S\ref{sec:scheme} & A, B & \S\ref{sec:scheme} & B & \S\ref{sec:scheme} & A & B & \S\ref{sec:scheme} & A & B & \S\ref{sec:scheme} & A & B\\
\midrule
3 & $0.2$ & $2\,212$ & $953$ & $0.09$ & $0.04$ & $212$ & $171$ & $93.9$ & $1.1\cdot10^{-2}$ & $7.1\cdot10^{-3}$ & $6.8\cdot10^{-3}$ & $1.2\cdot10^{-3}$ & $9.1\cdot10^{-4}$ & $1.0\cdot10^{-3}$\\
 & $0.1$ & $5\,199$ & $2\,664$ & $0.71$ & $0.33$ & $95.8$ & $56.4$ & $18.1$ & $5.0\cdot10^{-3}$ & $4.8\cdot10^{-3}$ & $1.7\cdot10^{-3}$ & $3.9\cdot10^{-4}$ & $2.5\cdot10^{-4}$ & $2.4\cdot10^{-4}$\\
 & $0.05$ & $13\,600$ & $8\,487$ & $6.05$ & $4.89$ & $39.8$ & $11.5$ & $3.86$ & $2.0\cdot10^{-3}$ & $9.4\cdot10^{-4}$ & $3.6\cdot10^{-4}$ & $9.7\cdot10^{-5}$ & $7.6\cdot10^{-5}$ & $5.7\cdot10^{-5}$\\
 & $0.025$ & $39\,880$ & $29\,690$ & $82.8$ & $79.0$ & $14.2$ & $0.97$ & $0.81$ & $3.8\cdot10^{-4}$ & $5.9\cdot10^{-4}$ & $7.5\cdot10^{-5}$ & $1.7\cdot10^{-5}$ & $1.6\cdot10^{-5}$ & $1.1\cdot10^{-5}$\\
 & $0.0125$ & $130\,800$ & $110\,402$ & $1043$ & $1222$ & $3.48$ & $0.17$ & $0.17$ &  &  &  &  &  & \\
\midrule
4 & $0.2$ & $791$ & $744$ & $0.01$ & $0.02$ & $43.5$ & $34.7$ & $34.7$ & $1.5\cdot10^{-2}$ & $1.4\cdot10^{-2}$ & $1.3\cdot10^{-2}$ & $4.3\cdot10^{-3}$ & $4.1\cdot10^{-3}$ & $4.0\cdot10^{-3}$\\
 & $0.1$ & $2\,924$ & $2\,819$ & $0.13$ & $0.14$ & $15.1$ & $8.40$ & $8.40$ & $4.2\cdot10^{-3}$ & $4.1\cdot10^{-3}$ & $2.9\cdot10^{-3}$ & $5.7\cdot10^{-4}$ & $6.1\cdot10^{-4}$ & $5.9\cdot10^{-4}$\\
 & $0.05$ & $11\,280$ & $11\,049$ & $2.20$ & $1.75$ & $4.09$ & $2.08$ & $2.08$ & $7.6\cdot10^{-4}$ & $5.4\cdot10^{-4}$ & $7.3\cdot10^{-4}$ & $1.4\cdot10^{-4}$ & $1.3\cdot10^{-4}$ & $1.4\cdot10^{-4}$\\
 & $0.025$ & $44\,360$ & $43\,878$ & $46.7$ & $37.4$ & $0.51$ & $0.51$ & $0.51$ & $1.5\cdot10^{-4}$ & $1.5\cdot10^{-4}$ & $1.5\cdot10^{-4}$ & $2.8\cdot10^{-5}$ & $2.8\cdot10^{-5}$ & $2.8\cdot10^{-5}$\\
 & $0.0125$ & $175\,960$ & $174\,970$ & $621$ & $600$ & $0.12$ & $0.12$ & $0.12$ &  &  &  &  &  & \\
\bottomrule
\end{tabular}
\caption{Examples 3 and 4: the scheme of \cref{sec:scheme} with $\theta=0.9$ and its modifications A (compensated centring) and B (compensated centring and limiter on the joint rates) of \cref{sec:num-mod}. The reference for the leverage function is B with $h=0.0125$. For $h=0.0125$ the calibration errors of A and B are those of the linear chain, and the errors of the leverage function are omitted, as this is the mesh of the reference.}
\label{tab:mod}
\end{table}

\paragraph{Results.} \Cref{tab:mod} and \cref{fig:work} in the introduction show the effect. In Example 3, A reduces the calibration error for $h=0.05$ from $40$ to $11.5$ basis points and B to $3.9$ basis points, which is the error of the unmodified scheme for $h=0.0125$, at less than a hundredth of the computing time; for $h\le0.025$ the errors of A and B are below one basis point. With B the error of the leverage function is of second order, and smaller than that of the unmodified scheme by factors of three to six in the maximum norm and of about $1.6$ in $L^1$; for $h=0.0125$ the leverage functions of the two schemes differ by $1.0\cdot10^{-4}$ in the maximum norm. With A alone its maximum over the spots stalls between $h=0.05$ and $h=0.025$, where it is larger than for the unmodified scheme, while its $L^1$ norm decreases as for B; we attribute this to the blending far from the money, where $\varepsilon$ is not small. B uses the blending much less. The joint rates are limited in states with a mass of $10^{-3}$, $3\cdot10^{-5}$ and $5\cdot10^{-8}$ for $h=0.1,0.05,0.025$. Together with the smaller artificial diffusion, the time step from local rates reduces the number of Euler steps by between $49\%$ for $h=0.1$ and $16\%$ for $h=0.0125$. The Runge--Kutta--Chebyshev method remains unstable for $h\le0.025$, also with $\tau=0.001$.

In Example 4 the modifications remove the effect of the small cap on the calibration error, which is $8.4$ and $2.1$ basis points for $h=0.1$ and $0.05$ instead of $15$ and $4.1$, close to the errors of Example 1; the limiter is practically never active. The errors of the leverage function are not reduced: here they are not caused by the treatment of the drift. In Examples 1 and 2 the modifications change nothing: in Example 1 all errors in \cref{tab:conv} for $h\le0.1$ agree to the digits shown, and in Example 2, where $a\equiv0$, the schemes coincide.

\subsection{Complexity and comparison with the particle method}\label{sec:num-particle}

Let $\varepsilon$ be the accuracy required of the leverage function. For the chain with one factor, the cost is of order $h^{-4}$ with Euler steps and $h^{-7/2}$ with the Runge--Kutta--Chebyshev method, and the observed error is of order $h^2$ for the centred scheme, so that the cost is of order $\varepsilon^{-2}$ and $\varepsilon^{-7/4}$, respectively; for the upwind scheme these become $\varepsilon^{-4}$ and $\varepsilon^{-7/2}$. The particle method \cite{GHL12} with $N$ particles, $M$ time steps and a kernel regression on a grid costs of the order of $NM$ operations. If its error behaves as for a regression with independent samples and an Euler scheme with smooth coefficients, it is of order $N^{-2/5}+M^{-1}$ for the leverage function, with a bandwidth of order $N^{-1/5}$, and $N^{-1/2}+M^{-1}$ for prices, so that the cost is of order $\varepsilon^{-7/2}$ and $\varepsilon^{-3}$. These rates are heuristic: convergence results for the particle system are available for regularised versions of the calibrated dynamics \cite{RT23}; see also \cite{RT25}.

\Cref{fig:work} in the introduction and \cref{tab:conv} compare the two methods for the four examples, with Euler steps for the chain and the error measures of \cref{sec:num-example}; the results for the modifications of the scheme are in \cref{tab:mod}. The particle method is a plain implementation without variance reduction: an Euler scheme with $400$ steps on $[0,2]$ and a kernel regression with a quartic kernel of bandwidth $1.5\,N^{-1/5}$ standard deviations of $\log S_t$.
The regression is computed on a uniform grid with spacing a quarter of the bandwidth and interpolated linearly. Since the kernel has compact support, each particle contributes to a bounded number of grid points, and the cost per time step is of order $N$.
The errors are means over $8$ runs ($3$ for $N=10^6$), and the prices are computed from the same particles. Its leverage function approaches that of the chain as $N$ grows, at a rate close to $N^{-2/5}$ in $L^1$, which is an independent check of both. We compare at equal computing time, interpolating the errors of the chain in the computing time at the times of the three particle runs.

In Examples 1, 2 and 4, and for the scheme of \cref{sec:scheme}, the error of the leverage function is smaller for the chain by factors between $15$ and $120$, in both norms, and the calibration error by factors between $5$ and $27$. In Example 1 the chain with $h=0.1$, which takes less than a tenth of a second, has a smaller error in the leverage function than $10^6$ particles. The larger vol-of-vol of Example 4 increases the errors of both methods; neither fails. In Example 3 the scheme of \cref{sec:scheme} is still more accurate for the leverage function, by factors between $5$ and $21$, but its calibration error is of the size of that of the particle method. With the modification B the factors are between $19$ and $53$ for the leverage function and between $5$ and $11$ for the calibration error. With $100$ instead of $400$ time steps, the error of the particle method in the implied volatility at $T=\frac14$ is between $85$ and $105$ basis points for all $N$ in Examples 1, 3 and 4, and between $40$ and $70$ in Example 2.

This comparison is for one factor and favours the lattice. With $d$ factors the cost of the chain is of order $h^{-(d+3)}$, or $\varepsilon^{-(d+3)/2}$ at second order, and a monotone treatment of several correlations needs wider stencils, while the cost of the particle method is almost independent of $d$. The particle method also needs neither the boundedness of $f$ nor the smoothness of $\sigma_{\rm Dup}$, and it is not affected by a local volatility surface which changes quickly. It gives the leverage function along the simulated paths, which is what a subsequent Monte Carlo pricing needs. The chain, for its part, gives a leverage function without statistical noise, a calibration which is exact for a discretised local volatility model at every mesh, and convergence along subsequences under \cref{ass}. Two restrictions of the present implementation should be kept in mind. The unit stencil needs $\rho^2\sqrt G<1$; for stronger correlation or a wider range of $f$ one has to use the wide stencils of \cref{lem:designs}, or to give up monotonicity. And \ref{A1} excludes local volatilities which are piecewise constant in time, as produced by many calibration routines; these have to be replaced by an interpolation which is continuous in time, for which piecewise linear interpolation suffices, or the law has to be transferred between two meshes at the dates where the local volatility jumps.

\FloatBarrier

\section{Conclusion and open problems}\label{sec:conclusion}

We have constructed a Markov chain approximation of the calibrated LSV model for a bounded, strictly positive function of a one-dimensional diffusion factor, with any correlation $|\rho|<1$, a time-dependent local volatility and an arbitrary initial coupling, and proved that it converges along subsequences, without a condition on the range of the volatility function. The construction rests on three structural properties: nonnegative rates; exact calibration, which makes the spot marginal the solution of a linear equation with a Fisher information bound; and the cancellation in the relative entropy with respect to the product of that marginal and a reference law for the factor, whose dissipation bounds the leverage functions in a discrete $H^1$ norm. The factor dynamics enter only through \cref{lem:factorcoef}: a transformed drift of linear growth, a transformed volatility equal to $\ftil$, and a reference law $\gbar\propto e^V$ with $-C(1+\zeta^2)\le V\le C-c_\star\zeta^2$. In the tests the scheme is second-order accurate and, in typical settings, considerably more accurate than a particle method at equal cost. We close with the main questions that remain open.

\paragraph{Uniqueness.} Uniqueness remains open outside the finite-valued, regularised, small-data setting of \cite{Mus24} and the stationary special case of \cite{LSZ20}. Two solutions with the same initial law have the same spot marginals, so a stability estimate between their joint laws could use the Dupire marginal as a common reference. Together with the consistency of the scheme, such an estimate would give convergence of the whole sequence and a rate; 
the entropy and dissipation bounds are quantitative, but the compactness argument is not. 
The weighted $H^1$ bound of \cref{cor:regularity} is proved only for limits of the chains, and it is natural to ask whether uniqueness holds within this class. 

\paragraph{Convergence rates.}
The second-order convergence observed in \cref{sec:numerics}, for the leverage function as for the prices, is not explained by the present analysis.

\paragraph{Large drift.} The cap on the part of the Lamperti drift which is discretised by centred 
differences was chosen with reference to the worst cases of the variance ratio and of the joint rates.
For a local volatility surface which changes quickly in time it limits the accuracy on practical meshes
 (Example 3 of \cref{sec:numerics}). The modifications of \cref{sec:num-mod} remove this limitation
while retaining positivity and exact calibration.
To prove the entropy inequality for the modified schemes, or to find a positive, exactly calibrated scheme of second order without a cap, 
is open.

\paragraph{Discretisation in time.} \Cref{thm:main} covers the scheme with continuous time. 
The explicit Euler method under the step restriction of \cref{sec:num-time} is itself a 
nonlinear Markov chain, positive and exactly calibrated, and it would be natural to prove the entropy 
inequality for it directly, with a time step of order $h^2$.
For the stabilised explicit methods used in some tests, which are more efficient, positivity is not guaranteed.

\paragraph{Unbounded volatility functions.} For unbounded or vanishing $f$, for example $f(y)=e^y$ (an exponential Ornstein--Uhlenbeck model) or $f(y)=|y|$ (a Stein--Stein model), $G=\infty$. Existence of a calibrated model for unbounded $f$ is proved in \cite{Duf26}. The cancellation of \cref{sec:cancel} does not use boundedness, but three steps of our construction do. The Pinsker-type inequality in its sharp continuum form reads $(\partial_z\log\eta)^2\le\big(\eta\,\E_{\gamma_z}[1/g]-1\big)\cI_z(\nu_z)$, and therefore needs a bound on $\E[g(Y_t)|X_t]\,\E[1/g(Y_t)|X_t]$. The fraction of the spot variance carried by joint moves, and the part of the drift which can be discretised by centred differences, are uniform in $\zeta$ only because $g$ is bounded above and below. And the moment estimates use the bounds on $g$. Whether there is a scheme which is positive and exactly calibrated, and which converges for unbounded $f$, is open.

\paragraph{Strong correlation and several factors.} The compact stencil of the implementation requires $\rho^2\sqrt G<1$. For stronger correlation the wide stencils of \cref{lem:designs} are monotone, but their size grows quickly as $|\rho|\to1$, and some non-locality cannot be avoided \cite{Rei18}; a practical scheme for this regime, and for several factors, would be of interest. For $\rho=0$ the assumptions on the factor can be weakened considerably, by measuring the entropy relative to $q_t\otimes\pi_t$ instead of $q_t\otimes\gbar$; then $\cH$ is the mutual information of spot and factor. \Cref{rem:weakfactor} explains this.

\bigskip
\bigskip

\noindent
{\bf \large AI Methodology:}
\medskip

\noindent
Claude Opus 5.5, 5.6, Fable 5.2, and ChatGPT 6.2 (Edu) were used in the preparation of this manuscript in the following way. 
The overall existence proof strategy came out of the second author's experience with monotone approximation schemes for PDEs,
the main difficulty in the present setting being compactness of the leverage functions.
First, for a suggested monotone approximation scheme in the special case $\rho=0$, with narrow range of $\sigma$ and $f$, 
smooth positive initial densities, and OU factor, Opus 5.5 derived the Lamperti transform, 
worked out the details and properties of the scheme, and suggested and derived the relevant entropy estimates. 
It then carried out detailed instructions, over numerous iterations, on how to extend to general $\rho$, 
less restricted range of $\sigma$ and $f$, and a homogeneous diffusion factor, by modification of the scheme and 
moderate adjustments to the derivations.
Opus 5.5 then crucially suggested a mean-value argument to go from initial conditions with positive density to general measures 
and carried out the estimates; this was later replaced by a shorter coercivity argument from \cite{Duf26}
that was incorporated into the current \cref{sec:MI} instead.
Any individual steps that were performed by Claude were checked repeatedly by one or both of the authors;
ChatGPT was also used to provide correctness checks and for presentational improvements.
The numerical tests were designed by the authors, code written largely by Opus 5.5, and the results interpreted by the authors.
Fable 5.2 suggested the modifications to the numerical schemes for large drift and made non-critical suggestions for improvements
on the final draft.
The writing was iterative and collaborative, with the macroscopic presentation coming from the authors, 
Opus 5.5 and, in the final stages, Opus 5.6 drafting a significant portion of the fine-grained mathematical derivations and writing,
and the authors refining details.

\appendix

\section{The central entropy estimate: a formal computation}\label{sec:cancel}\label{sec:intro-strategy}

The steps that lead to a crucial cancellation of adverse terms in our entropy argument -- 
in contrast to energy estimates --
are easiest to illustrate in a formal computation in the continuum limit, for $\rho=0$. 
We assume here that all densities are smooth and positive and that all integrations by parts are justified.

After a change of variables (\cref{sec:change}), consisting of the passage to the log-price, a Lamperti transform of the log-spot and a transform $\zeta$ of the factor, the Dupire diffusion has the generator $\frac12\partial_{zz}+(a-\frac c2)\partial_z$ with bounded $c$, and the calibrated system consists of a spot $Z$ with variance $s=g(\zeta)/\eta(t,Z)$ and drift $a-\frac12sc$, and a factor $\zeta$ with variance $\aY(\zeta)$; here $\eta(t,Z_t)=\E[g(\zeta_t)\mid Z_t]$ is the leverage denominator $\eta^S$ in the new variables, and $g(\zeta)$ stands for $g$ evaluated at the corresponding value of the original factor. Let $p(t,z,\zeta)$ be the joint density, $q=\int p\dd\zeta$ its spot marginal, $\gamma_z=p(t,z,\cdot)/q(t,z)$ the conditional density of the factor, $\eta=\int g\gamma_z\dd\zeta$, $s=g/\eta$, and $\nu_z:=s\gamma_z$ the size-biased conditional law. Since $\int s\,p\dd\zeta=q$, integrating the forward equation in $\zeta$ shows that $q$ solves the forward equation of the Dupire diffusion: this is calibration. Let $\gbar$ be the stationary density of the factor, $\mu:=q\otimes\gbar$, $r:=p/\mu=\gamma_z/\gbar$ and $\cH:=\int p\log r$. The generators of the calibrated system and of the product of the Dupire diffusion and the factor differ by $\frac12(s-1)(\partial_{zz}-c\,\partial_z)$, and
\begin{equation}
    \label{eq:entr-sketch}
\dot\cH=\tfrac12\int\mu\,(s-1)(r_{zz}-c\,r_z)-\tfrac12\int p\,\big[s\,(\partial_z\log r)^2+\aY(\partial_\zeta\log r)^2\big],
\end{equation}
a mismatch term minus a dissipation. Two identities, both consequences of $\int s\gamma_z\dd\zeta=1$, evaluate the terms in the spot direction:
\begin{align}
\tfrac12\int\mu\,(s-1)(r_{zz}-c\,r_z)&=\tfrac12\int q\,(\partial_z\log\eta)^2\dd z-\tfrac12\int(\partial_zq+c\,q)\,\partial_z\log\eta\dd z,\label{eq:cancel-mismatch}\\
\int s\,\gamma_z(\partial_z\log\gamma_z)^2\dd\zeta&=\cI_z(\nu_z)+(\partial_z\log\eta)^2,\qquad\cI_z(\nu_z):=\int\nu_z(\partial_z\log\nu_z)^2\dd\zeta .\label{eq:cancel-dissipation}
\end{align}
The mismatch contains $+\frac12\int q(\partial_z\log\eta)^2$, with the wrong sign. In an energy estimate such a term has to be absorbed by the diffusion, which requires a condition on the range $G=\sup g/\inf g$. Here the dissipation contains the same term with the opposite sign, by \eqref{eq:cancel-dissipation} and $\partial_z\log r=\partial_z\log\gamma_z$, so the terms quadratic in $\partial_z\log\eta$ cancel \emph{exactly}, whatever the range of $f$:
\[
\dot\cH\le-\tfrac12\int q\,\cI_z(\nu_z)\dd z-\tfrac12\int(\partial_zq+c\,q)\,\partial_z\log\eta\dd z .
\]
What remains is linear in $\partial_z\log\eta$. It is controlled by the dissipation, through the Pinsker-type inequality $|\partial_z\log\eta|\le(G-1)\cI_z(\nu_z)^{1/2}$, and by the Fisher information $\cI(q_t)=\int(\partial_zq)^2/q$ of the Dupire marginal, which is at most $C(1+t^{-1})$ for every initial law:
\[
\dot\cH\le-\tfrac14\int q\,\cI_z(\nu_z)\dd z+C\big(1+\cI(q_t)\big).
\]
Integrated from a time at which $\cH$ is finite, this bounds $\int_{t_0}^T\!\int q\,(\partial_z\log\eta)^2$, which is the spatial regularity of the leverage function that the passage to the limit needs.

One feature of the proof is visible here. The reference measure $\mu$ uses the true spot marginal, whose Fisher information is controlled by a linear equation. The approximations must therefore be calibrated exactly as well. If the conditional expectation is regularised in the continuum, the spot marginal is no longer the Dupire marginal, and neither the identity $\int s\,p\dd\zeta=q$ nor the Fisher information bound is available. This is why we approximate by finite-state chains whose spot marginal solves a linear chain exactly, at every mesh (\cref{sec:scheme}); on a finite state space the nonlinear forward equation is an ordinary differential equation and the computation above becomes rigorous (\cref{sec:entropy}), with \eqref{eq:cancel-dissipation} as the edge identity of \cref{lem:edge} and \eqref{eq:cancel-mismatch} as the mismatch term in \cref{lem:identity}. The two further ingredients, for correlated noises, where the diffusion matrix has a cross term, and for singular initial laws, for which $\cH$ is infinite at $t=0$, are described in \cref{sec:structure}.

\section{Proofs of auxiliary results}\label{app:aux}

This appendix collects auxiliary lemmas, proofs that are routine or computational, and the longer proofs of the main text.

\subsection{Change of variables}\label{app:prices}

\begin{proof}[Proof of \cref{thm:main}\ref{main-b},\ref{main-c}, given \cref{thm:log}]
Consider a subsequence as in \cref{thm:log}, with its limit: a filtered probability space, Brownian motions $W,B$ with $\langle W,B\rangle_t=\rho t$, continuous adapted processes $(X,Y)$ with $\Law(X_0,Y_0)=\Law(\log S_0,Y_0)$, and a Borel function $\eta:(0,T]\times\R\to[g_-,g_+]$ with the properties stated there. Put
\[
S_t:=\exp(X_t),\qquad\eta^S(t,s):=\eta(t,\log s),\qquad\ell:=\sigma_{\rm Dup}/\sqrt{\eta^S}.
\]
\emph{Convergence.} By \eqref{eq:orig-chain}, $S^n=\exp(X^n)$ and $\ell^n(t,s)=\sigma_{\rm Dup}(t,s)\,\bar\eta^n(t,\Lambda_t(\log s))^{-1/2}$. The map $(x_t,y_t)_{t\le T}\mapsto(e^{x_t},y_t)_{t\le T}$ is continuous on $D([0,T];\R^2)$, so the laws of $(S^n,Y^n)$ are tight and $(S^n,Y^n)\to(S,Y)$ in law along the subsequence. Since $|u^{-1/2}-v^{-1/2}|\le\frac12g_-^{-3/2}|u-v|$ for $u,v\ge g_-$, and $\dd s=e^x\dd x$ under $s=e^x$, for $0<t_0<T$ and $R>0$,
\[
\int_{t_0}^T\!\!\int_{e^{-R}}^{e^R}|\ell^n-\ell|\dd s\dd t\le\frac{\sigma_+e^R}{2g_-^{3/2}}\int_{t_0}^T\!\!\int_{-R}^R\big|\bar\eta^n(t,\Lambda_tx)-\eta(t,x)\big|\dd x\dd t\to0 .
\]
\emph{The limit.}
Then $S$ is continuous, adapted and positive, $\Law(S_0,Y_0)$ is the given law, and $\eta^S$ is Borel with values in $[g_-,g_+]$. By It\^o's formula, $S$ solves the price equation of \cref{thm:main}, and $\eta^S(t,S_t)=\E[g(Y_t)\mid S_t]$ a.s.\ for every $t\in(0,T]$, because $S_t$ and $X_t$ generate the same $\sigma$-algebra; this is the last step in the proof of \cref{lem:change} below.

\emph{(i).} Since $\sigma$ is bounded with $\partial_x\sigma$ bounded, \eqref{eq:LV} has a pathwise unique strong solution $\bar X$ for every initial law, and $\bar S:=e^{\bar X}$ solves the local volatility model in~(i), by It\^o's formula as above. Conversely, every solution $\bar S$ with $\bar S_0>0$ is the stochastic exponential $\bar S_0\exp\big(\int_0^t\bar v_r\dd\bar W_r-\frac12\int_0^t\bar v_r^2\dd r\big)$ of $\bar v_r:=\sigma_{\rm Dup}(r,\bar S_r)$; so it stays positive, and $\log\bar S$ solves \eqref{eq:LV}. Uniqueness in law for \eqref{eq:LV} therefore gives uniqueness in law for $\bar S$. By \cref{thm:log}, $\Law(X_t)=\Law(\bar X_t)$, hence $\Law(S_t)=\Law(\bar S_t)$ for every $t\in[0,T]$. For $t>0$, if $q_X(t,\cdot)$ denotes the continuous, strictly positive density of $X_t$, then $S_t$ has density $q_X(t,\log s)/s$ on $(0,\infty)$.

\emph{(ii).} Let $v_r:=\sigma_{\rm Dup}(r,S_r)f(Y_r)/\sqrt{\eta^S(r,S_r)}$. Then $|v_r|\le\sigma_+\sqrt{g_+/g_-}$, and $S_t=S_0\mathcal E_t$ with $\mathcal E_t:=\exp\big(\int_0^tv_r\dd W_r-\frac12\int_0^tv_r^2\dd r\big)$. Since $\E\exp\big(\frac12\int_0^Tv_r^2\dd r\big)\le\exp\big(\frac12\sigma_+^2(g_+/g_-)T\big)$, Novikov's criterion shows that $\mathcal E$ is a martingale. As $S_0\ge0$ is $\mathcal F_0$-measurable, $\E[S_0\mathcal E_t]=\E[S_0\E[\mathcal E_t\mid\mathcal F_0]]=\E S_0<\infty$, and for $t'\le t$,
\[
\E[S_t\mid\mathcal F_{t'}]=S_0\,\E[\mathcal E_t\mid\mathcal F_{t'}]=S_0\mathcal E_{t'}=S_{t'} ;
\]
taking out the $\mathcal F_0$-measurable factor $S_0$ is justified by truncating $S_0$ at level $N$ and letting $N\to\infty$ by monotone convergence. So $S$ is a martingale. The same argument, with $|\bar v_r|\le\sigma_+$, applies to $\bar S$. Finally, $0\le(S_t-K)^+\le S_t$ is integrable and is a function of $S_t$ alone, so (i) gives $\E(S_t-K)^+=\E(\bar S_t-K)^+$. The last assertion follows.
\end{proof}

\begin{proof}[Proof of \cref{lem:change}]
\emph{Spot.} The function $F(t,z):=\Lambda_t^{-1}(z)$ is $C^2$ in $z$, with $F$, $\partial_zF$ and $\partial^2_{zz}F$ continuous in $(t,z)$, and by \eqref{eq:Lambda-inverse-t} it is absolutely continuous in $t$, with a derivative $\partial_tF(t,z)=-\sigma(t,F(t,z))\,a(t,z)$ which is defined for almost every $t$ and all $z$, measurable in $t$ and Lipschitz in $z$ on compacts, uniformly in $t$ (\cref{sec:lamperti}). It\^o's formula holds for such a function: it holds for the mollifications of $F$ in $t$, which are $C^{1,2}$, and in the limit the integrals of their time derivatives along a continuous path $r\mapsto Z_r$ converge to $\int_0^t\partial_tF(r,Z_r)\dd r$. Together with \eqref{eq:Lambda-inverse} and $\dd\langle Z\rangle_t=s_t\dd t$, this gives (arguments $(t,X_t)$ for $\sigma$ and $(t,Z_t)$ for $a,c$)
\begin{align*}
\dd X_t&=\partial_t\Lambda_t^{-1}(Z_t)\dd t+\partial_z\Lambda_t^{-1}(Z_t)\dd Z_t+\tfrac12\partial^2_{zz}\Lambda_t^{-1}(Z_t)\dd\langle Z\rangle_t\\
&=-\sigma a\dd t+\sigma\big(\sqrt{s_t}\dd W_t+(a-\tfrac12s_tc)\dd t\big)+\tfrac12\sigma\,\partial_x\sigma\,s_t\dd t\\
&=\sigma\sqrt{s_t}\dd W_t-\tfrac12\sigma\,s_t(\sigma+\partial_x\sigma)\dd t+\tfrac12\sigma\,\partial_x\sigma\,s_t\dd t=\sigma\sqrt{s_t}\dd W_t-\tfrac12\sigma^2s_t\dd t .
\end{align*}
Since $g(\zeta_t)=g(Y_t)$ and $\hat\eta(t,Z_t)=\eta(t,X_t)$, we have $\sqrt{s_t}=f(Y_t)/\sqrt{\eta(t,X_t)}$, which is the equation for $X$.

\emph{Factor.} Along $\zeta_t=\Psi(Y_t)$ we have $(\Psi^{-1})'(\zeta_t)=1/\Psi'(Y_t)$, $(\Psi^{-1})''(\zeta_t)=-\Psi''(Y_t)/\Psi'(Y_t)^3$ and $\aY(\zeta_t)=(\Psi'\xi)^2(Y_t)$. It\^o's formula for $\Psi^{-1}\in C^3$ and $\dd\langle\zeta\rangle_t=\aY(\zeta_t)\dd t$ give, with all functions of $y$ evaluated at $Y_t$,
\begin{align*}
\dd Y_t&=\frac1{\Psi'}\big(\bY(\zeta_t)\dd t+\sY(\zeta_t)\dd B_t\big)-\frac12\frac{\Psi''}{\Psi'^3}(\Psi'\xi)^2\dd t\\
&=\Big(b+\frac{\Psi''\xi^2}{2\Psi'}\Big)\dd t+\xi\dd B_t-\frac{\Psi''\xi^2}{2\Psi'}\dd t=b(Y_t)\dd t+\xi(Y_t)\dd B_t .
\end{align*}

\emph{Conditioning.} $\Lambda_t$ is a measurable bijection with measurable inverse, so $\sigma(X_t)=\sigma(Z_t)$ as $\sigma$-algebras, and $\E[g(Y_t)|X_t]=\E[g(\zeta_t)|Z_t]=\hat\eta(t,Z_t)=\eta(t,X_t)$ a.s.\ for every $t\in(0,T]$.

\emph{Prices.} By It\^o's formula, with $\eta^S(t,s)=\eta(t,\log s)$, $S_t=e^{X_t}$ satisfies
\[
\dd S_t=S_t\dd X_t+\tfrac12S_t\dd\langle X\rangle_t=\sigma_{\rm Dup}(t,S_t)\,f(Y_t)\,\eta^S(t,S_t)^{-1/2}\,S_t\dd W_t .
\]
 Since $\log$ is a Borel bijection with Borel inverse, $\E[g(Y_t)|S_t]=\E[g(Y_t)|X_t]=\eta^S(t,S_t)$ a.s.\ for every $t\in(0,T]$.
\end{proof}

\begin{proof}[Proof of \cref{lem:factorcoef}]
(i) We have $\Psi''=\frac{f'\xi-f\xi'}{\xi^2}$, which is bounded and $C^1$ because $f,\xi\in C^2_b$ and $\xi\ge\xi_-$. Hence $(\Psi^{-1})'=(1/\Psi')\circ\Psi^{-1}$ and $(\Psi^{-1})''=-(\Psi''/\Psi'^3)\circ\Psi^{-1}$ are bounded, and the chain rule gives
\[
\ftil'=\Big(\frac{f'}{\Psi'}\Big)\circ\Psi^{-1},\qquad\ftil''=\Big(\frac{f''}{\Psi'^2}-\frac{f'\Psi''}{\Psi'^3}\Big)\circ\Psi^{-1},
\]
both bounded. So $\ftil\in C^2_b$, and $\aY=g=\ftil^2$ is in $C^2_b$, with $g\ge g_-$. The function $\Psi'b+\frac12\Psi''\xi^2$ is $C^1$, since $b\in C^1$, $\Psi'\in C^2$, $\Psi''\in C^1$ and $\xi\in C^2$, and $\Psi^{-1}\in C^3$; so $\bY\in C^1$. By \ref{A3}, $|\Psi'b+\frac12\Psi''\xi^2|(y)\le\Psi'_+C_b(1+|y|)+\frac12\|\Psi''\|_\infty\xi_+^2$, and $|\Psi^{-1}\zeta|\le|\zeta|/\Psi'_-$ by \eqref{eq:Psi-bounds}. This gives the linear growth of $\bY$.

(ii) Substitute $\zeta'=\Psi(y')$, so that $\dd\zeta'=\Psi'(y')\dd y'$ and $\aY(\zeta')=(\Psi'\xi)^2(y')$:
\[
\frac{2\bY}{\aY}(\zeta')\dd\zeta'=\frac{2\Psi'b+\Psi''\xi^2}{\Psi'^2\xi^2}\,\Psi'\dd y'=\Big(\frac{2b}{\xi^2}+\frac{\Psi''}{\Psi'}\Big)(y')\dd y' .
\]
Integrating from $0$ to $y$ gives
\[
\int_0^\zeta\frac{2\bY}{\aY}=U(y)+\log\Psi'(y)-\log\Psi'(0),
\]
and $-\log\aY(\zeta)=-2\log(\Psi'\xi)(y)$; this is the formula for $V$. Since $\aY\in C^1$ is bounded below and $\bY$ is continuous, $V\in C^1$ with $|V'|=|-(\aY)'/\aY+2\bY/\aY|\le C(1+|\zeta|)$ by (i). The term $\log(\Psi'\xi^2)$ and the constant $\log\Psi'(0)$ are bounded by \eqref{eq:Psi-bounds}. For the upper bound, \ref{A3} and $|y|\ge|\zeta|/\Psi'_+$ give $U(y)\le C_U-c_U\zeta^2/(\Psi'_+)^2$. For the lower bound, $|U(y)|\le\int_0^{|y|}2C_b(1+r)\xi_-^{-2}\dd r\le C(1+y^2)$ and $|y|\le|\zeta|/\Psi'_-$.
\end{proof}

\subsection{Cut-off coefficients}\label{app:cutoff}

The coefficients of the chains on the tori are those of \cref{sec:parameters,sec:factorchain}; the cut-offs have the following properties.

\begin{lemma}[Cut-off coefficients]\label{lem:cutoff}
We have $c_n=c$ and $a_n=a$ on $|z|\le P/4$. Moreover, uniformly in $n$ and $t$:
\[
\|c_n\|_\infty\le\|c\|_\infty+1,\qquad\|\partial_zc_n\|_\infty\le\|\partial_zc\|_\infty+\|\chi'\|_\infty(\|c\|_\infty+1)/P,
\]
\[
|a_n(t,z)|\le C_a|z\bmod P|\le C_a|z|,
\qquad\|\partial_za_n\|_\infty\le\|\partial_za\|_\infty+\tfrac38C_a\|\chi'\|_\infty .
\]
In particular $M:=\sup_n\big(\frac14\|\partial_zc_n\|_\infty+\|\partial_za_n\|_\infty\big)<\infty$.
\end{lemma}

\begin{proof}
On $|z|\le P/4$, $\chi(z/P)=1$. The derivative bounds follow from $\partial_zc_n=\chi(z/P)\partial_zc+P^{-1}\chi'(z/P)(c-1)$ and $\partial_za_n=\chi(z/P)\partial_za+P^{-1}\chi'(z/P)a$, with $|a(t,z)|\le C_a|z|\le\frac38C_aP$ where $\chi'(z/P)\ne0$ (\cref{lem:spotcoef}).
\end{proof}

\begin{lemma}[Cut-off factor coefficients]\label{lem:cutoffY}
We have $g_n=g$ and $V_n=V$ on $|\zeta|\le\PY/4$. Moreover, uniformly in $n$: $g_-\le g_n\le g_+$, $\|g_n'\|_\infty+\|g_n''\|_\infty\le C$, and, for $|\zeta|\le\PY/2$,
\[
|V_n'(\zeta)|\le C(1+|\zeta|),\qquad-C(1+\zeta^2)\le V_n(\zeta)\le C-c'_\star\zeta^2,\qquad c'_\star:=4c_\star/\pi^2 .
\]
\end{lemma}

\begin{proof}
On $|\zeta|\le\PY/4$, $\chi(\zeta/\PY)=1$. The function $g_n$ is a convex combination of $g$ and $g_-$, and its first two derivatives are bounded because $g\in C^2_b$ (\cref{lem:factorcoef}(i)) and $\PY\ge1$. For $V_n$, with $\chi$ and $\chi'$ evaluated at $\zeta/\PY$,
\[
V_n'=\chi\,V'+\PY^{-1}\chi'\,\Big(V+\frac{c_\star\PY^2}{\pi^2}\sin^2\frac{\pi\zeta}{\PY}\Big)-(1-\chi)\,\frac{c_\star\PY}{\pi}\sin\frac{2\pi\zeta}{\PY}.
\]
The first term is at most $C(1+|\zeta|)$. Since $|\sin x|\le|x|$, the last term is at most $2c_\star|\zeta|$, and the bracket is at most $C(1+\zeta^2)$ by \eqref{eq:V-bounds}; moreover $\chi'(\zeta/\PY)\ne0$ only for $\PY/4\le|\zeta|\le3\PY/8$, where $\PY^{-1}(1+\zeta^2)\le1+|\zeta|$. This gives the bound on $V_n'$. Finally $\sin(\pi x)\ge2x$ for $0\le x\le\frac12$, so $\frac4{\pi^2}\zeta^2\le\frac{\PY^2}{\pi^2}\sin^2\frac{\pi\zeta}{\PY}\le\zeta^2$ for $|\zeta|\le\PY/2$, and \eqref{eq:V-bounds} gives $V_n\le\chi(C-c_\star\zeta^2)-(1-\chi)c'_\star\zeta^2\le C-c'_\star\zeta^2$ and $V_n\ge-C(1+\zeta^2)$.
\end{proof}

\subsection{The factor chain}
\begin{proof}[Proof of \cref{lem:factor}]
(i) For $\zeta\in\Y$ and $l\in\cL$, both $\gbar(\zeta)u^+_l(\zeta)$ and $\gbar(\zeta+l\delta)u^-_l(\zeta+l\delta)$ equal
\[
\frac{v_l}{2l^2\delta^2}\,g_n\big(\zeta+\tfrac{l\delta}2\big)\,e^{(V_n(\zeta)+V_n(\zeta+l\delta))/2}\Big/\sum_\Y e^{V_n} ,
\]
which is well defined on the torus because $g_n$ and $V_n$ are $\PY$-periodic. This is detailed balance, which implies $\gbar\LL^Y=0$.

(ii) Represent $\zeta$ in $[-\PY/2,\PY/2)$. By \cref{lem:cutoffY} and periodicity, $|V_n'(y)|\le C(1+|y\bmod\PY|)\le C(1+|y|)$ for all $y\in\R$. So, by the mean value theorem, $|V_n(\zeta+x)-V_n(\zeta)|\le C|x|(1+|\zeta|+|x|)\le C'|x|(1+|\zeta|)$. Since $\delta|\zeta|\le\delta\PY/2\le\frac32\delta^{1/2}$, for $|x|\le L_1\delta$ the bound is $\le CL_1\delta^{1/2}\le C$. The ratio bound follows from $\gbar(\zeta\pm l\delta)/\gbar(\zeta)=e^{V_n(\zeta\pm l\delta)-V_n(\zeta)}$ and $|e^y-1|\le e^{|y|}|y|$. For the rates,
\[
\frac{u^\pm_l(\zeta)}{\bar u_lg_n(\zeta)}=\frac{g_n(\zeta\pm l\delta/2)}{g_n(\zeta)}\,e^{\frac12(V_n(\zeta\pm l\delta)-V_n(\zeta))},
\]
where the first factor is $1+O(l\delta)$ because $\|g_n'\|_\infty\le C$ and $g_n\ge g_-$, and the second is $1+O(l\delta^{1/2})$.

(iii) By \cref{lem:cutoffY}, $\sum_\Y e^{V_n}\le\sum_{j\in\Z}e^{C-c'_\star(j\delta)^2}\le C/\delta$, and $V_n(\zeta)\ge-C(1+\zeta^2)$. Hence $\log\gbar=V_n-\log\sum_\Y e^{V_n}\ge-C(1+\zeta^2)+\log\delta-C$.

(iv) Let $\cR_\zeta(x):=g_n(\zeta+x/2)e^{(V_n(\zeta+x)-V_n(\zeta))/2}$, so that $u^\iota_l(\zeta)=v_l\cR_\zeta(\iota l\delta)/(2l^2\delta^2)$. For $|\zeta|\le\PY/2$ and $|x|\le L_1\delta$, (ii) and \cref{lem:cutoffY} give $\cR_\zeta(x)\le C$ and
\[
\cR'_\zeta(x)=\tfrac12\big[g_n'(\zeta+\tfrac x2)+g_n(\zeta+\tfrac x2)V_n'(\zeta+x)\big]e^{(V_n(\zeta+x)-V_n(\zeta))/2},\qquad|\cR'_\zeta(x)|\le C(1+|\zeta|).
\]
Now $b^{Y,n}(\zeta)=\sum_lv_l\frac{\cR_\zeta(l\delta)-\cR_\zeta(-l\delta)}{2l\delta}=\sum_lv_l\cR'_\zeta(x_l)$ for some $|x_l|\le l\delta$, by the mean value theorem, and $a^{Y,n}(\zeta)=\sum_lv_l\frac12(\cR_\zeta(l\delta)+\cR_\zeta(-l\delta))$. This gives $|b^{Y,n}|\le C(1+|\zeta|)$ and $a^{Y,n}\le C$. On a fixed compact set, $g_n=g=\aY$ and $V_n=V$ in a neighbourhood for $n$ large (\cref{lem:cutoffY}). There $\cR'_\zeta(0)=\frac12[(\aY)'+\aY V']=\bY(\zeta)$, since $\aY V'=-(\aY)'+2\bY$, and $|b^{Y,n}-\bY|\le\sup_{|x|\le L_1\delta}|\cR'_\zeta(x)-\cR'_\zeta(0)|$, which tends to $0$ uniformly on compacts because $(\zeta,x)\mapsto\cR'_\zeta(x)$ is continuous. Likewise $a^{Y,n}\to\aY$ uniformly on compacts.

For $\phi\in C^3_c(\R)$, take $n$ so large that $\supp\phi+[-L_1\delta,L_1\delta]\subset\{|\zeta|\le\PY/4\}$. If $\bar\zeta\in\delta\Z$ is at distance more than $L_1\delta$ from $\supp\phi$, both expressions in the supremum vanish. Otherwise Taylor's formula gives
\[
\sum_{l,\iota}u^\iota_l(\bar\zeta)\big(\phi(\bar\zeta+\iota l\delta)-\phi(\bar\zeta)\big)=b^{Y,n}\phi'(\bar\zeta)+\tfrac12a^{Y,n}\phi''(\bar\zeta)+\mathsf R,\qquad|\mathsf R|\le\tfrac16\|\phi'''\|_\infty\sum_{l,\iota}(l\delta)^3u^\iota_l(\bar\zeta)\le C\delta .
\]
The uniform convergence follows from the convergence of $b^{Y,n},a^{Y,n}$ on the compact $\supp\phi+[-1,1]$.

(v) The lifted factor chain has drift $b^{Y,n}(\bar\zeta)$ and second-moment rate $a^{Y,n}(\bar\zeta)$. By (iv), periodicity and $|\bar\zeta\bmod\PY|\le|\bar\zeta|$, we have $|b^{Y,n}(\bar\zeta)|\le C(1+|\bar\zeta|)$ and $a^{Y,n}(\bar\zeta)\le C$ for all $\bar\zeta\in\delta\Z$. So $\bar\zeta_t=\bar\zeta_0+\int_0^tb^{Y,n}(\bar\zeta_r)\dd r+M^Y_t$, where $M^Y$ is a square-integrable martingale with $\langle M^Y\rangle_t=\int_0^ta^{Y,n}(\bar\zeta_r)\dd r\le Ct$. For fixed $n$ the rates are bounded by $C\delta^{-2}$ and the jumps by $L_1\delta$, so the number of jumps up to $T$ is dominated by a Poisson variable and $\sup_{t\le T}|\bar\zeta_t|$ has a finite second moment, which justifies the decomposition. By Doob's inequality,
\[
\E\sup_{r\le t}|\bar\zeta_r|^2\le3\E\bar\zeta_0^2+3t\int_0^t\E b^{Y,n}(\bar\zeta_r)^2\dd r+12\,\E\langle M^Y\rangle_t\le C\big(1+\E\bar\zeta_0^2\big)+C\int_0^t\E\sup_{r'\le r}|\bar\zeta_{r'}|^2\dd r .
\]
Gr\"onwall and $|\bar\zeta_0|\le|\Psi(Y_0)|+\delta\le\Psi'_+|Y_0|+1$, by \eqref{eq:Psi-bounds}, give the first bound. The second follows from $|\zeta_t|\le|\bar\zeta_t|$, and the third from Chebyshev's inequality and $\PY^{-2}\le\delta/4$. Only the second moment of $Y_0$ and the linear growth of the drift are used; the confinement in \eqref{eq:V-bounds} is not.
\end{proof}

\subsection{The nonlinear chain and its lift}
\begin{proof}[Proof of existence, uniqueness and positivity in \cref{lem:wellposed}]
\emph{Lipschitz continuity on the simplex.} In this proof all rate and Lipschitz constants may depend on the fixed mesh $n$. Write $\mathfrak F_t(p):=p\LL^n_t[p]$. By \ref{T1}, each flux out of a state $(z,\zeta)$ along a move $m$ has the form $p(z,\zeta)\Theta_m(t,z,\zeta,\eta_p(z))$, where $\Theta_m$ is bounded, measurable in $t$ and Lipschitz in $\eta\in[g_-,g_+]$. For $p,p'\in\Delta_\Sst$,
\[
\big|p\Theta_m(\eta_p)-p'\Theta_m(\eta_{p'})\big|\le|p-p'|\,|\Theta_m(\eta_p)|+p'\,|\Theta_m(\eta_p)-\Theta_m(\eta_{p'})|\le C|p-p'|+Cp'|\eta_p-\eta_{p'}| .
\]
Summing over $\zeta$ gives $C\|p(z,\cdot)-p'(z,\cdot)\|_1+C\,q'(z)|\eta_p(z)-\eta_{p'}(z)|$. Now $q'(z)(\eta_{p'}(z)-\eta_p(z))=\sum_\zeta(g_n-\eta_p(z))(p'-p)(z,\zeta)$, which holds also when $q(z)=0$ or $q'(z)=0$. So $q'|\eta_p-\eta_{p'}|\le g_+\|p(z,\cdot)-p'(z,\cdot)\|_1$, and $\mathfrak F_t$ is Lipschitz on $\Delta_\Sst$ in $\|\cdot\|_1$, uniformly in $t$.

\emph{Existence, uniqueness and invariance.} Let $\mathrm{pr}$ be the Euclidean projection onto the closed convex set $\Delta_\Sst\subset\R^\Sst$; it is $1$-Lipschitz. The field $\tilde{\mathfrak F}_t:=\mathfrak F_t\circ\mathrm{pr}$ is bounded, globally Lipschitz and measurable in $t$, so $\dot p=\tilde{\mathfrak F}_t(p)$, $p(0)=p_0$, has a unique Lipschitz solution on $[0,T]$, in the sense of Carath\'eodory. For $p^\circ\in\Delta_\Sst$ the vector $\mathfrak F_t(p^\circ)$ lies in the tangent cone of $\Delta_\Sst$ at $p^\circ$: its entries sum to $0$, and if $p^\circ(x)=0$ then $\mathfrak F_t(p^\circ)(x)$ is a sum of inflows, hence $\ge0$. The function $\frac12\mathrm{dist}(p,\Delta_\Sst)^2$ is $C^1$ with gradient $p-\mathrm{pr}(p)$, which lies in the normal cone of $\Delta_\Sst$ at $\mathrm{pr}(p)$. Hence $\frac{\dd}{\dd t}\frac12\mathrm{dist}(p_t,\Delta_\Sst)^2=\langle p_t-\mathrm{pr}(p_t),\mathfrak F_t(\mathrm{pr}(p_t))\rangle\le0$, so $p_t\in\Delta_\Sst$ for all $t$ \cite{Bre70}, and $p$ solves the original equation. Any solution in $\Delta_\Sst$ solves $\dot p=\tilde{\mathfrak F}_t(p)$, which gives uniqueness.

\emph{Strict positivity.} Given the solution, $p$ also solves the \emph{linear} forward equation of the frozen generator $\LL^{\rm fr}_t:=\LL^n_t[p_t]$. Under $\LL^{\rm fr}_t$, the pure unit spot moves in both directions and the pure unit factor moves (to neighbours in $\Y$) have rates bounded below by some $\underline c>0$, by \ref{T2}; and the total exit rate is bounded by some $\bar\Theta$. The graph of these moves on $\Sst$ is connected. For any $x,y\in\Sst$ joined by a path of $m$ such moves, the probability of following exactly this path during $[0,t]$ is at least $e^{-\bar\Theta t}(\underline ct)^m/m!>0$. Hence $p_t(y)\ge p_0(x)\,e^{-\bar\Theta t}(\underline ct)^m/m!$ for every $x$, and $p_t(y)>0$.
\end{proof}

\begin{proof}[Proof of \cref{lem:lift}]
(a) For a function $\phi$ on $\Sst$ let $\bar\phi(\bar z,\zeta):=\phi(\bar z\bmod P,\zeta)$. By periodicity of the rates, the generator of $(\bar Z^n,\zeta^n)$ applied to $\bar\phi$ equals $\overline{\LL^{\rm fr}_t\phi}$, where $\LL^{\rm fr}_t=\LL^n_t[p^n_t]$ is the frozen torus generator. So $(\bar Z^n_t\bmod P,\zeta^n_t)$ solves the martingale problem for $\LL^{\rm fr}_t$ on the finite set $\Sst$ with initial law $p_0$. With bounded rates this martingale problem is well posed, so its time marginals solve the linear forward equation of $\LL^{\rm fr}_t$, which $p^n$ also solves. The linear spot chain is treated in the same way.

(b) By \ref{T3} and \eqref{eq:spot-moments}, the spot coordinate has drift $D^Z_t:=-\frac12s\,c_n+a_n$ and second-moment rate $\Sigma^Z_t:=s+h|a^{\rm u}|$, both evaluated at $(t,\bar Z_t\bmod P,\zeta_t)$. By \cref{lem:cutoff} and $s\in[G^{-1},G]$, $|D^Z_t|\le C(1+|\bar Z_t|)$ and $\Sigma^Z_t\le C(1+h|\bar Z_t|)$. So $\bar Z_t=\bar Z_0+\int_0^tD^Z_r\dd r+M_t$, where $M$ is a square-integrable martingale with $\langle M\rangle_t=\int_0^t\Sigma^Z_r\dd r$. For fixed $n$, the jump count $N_T^n$ is stochastically dominated by a Poisson random variable with finite mesh-dependent intensity. Hence $\sup_{t\le T}|\bar Z_t|\le|\bar Z_0|+K_1hN_T^n$ has finite second moment, which justifies the decomposition by localisation and the square-integrable martingale bound. Higher moments of the initial spot are not required. Then
\[
\E\sup_{r\le t}|\bar Z_r|^2\le3\E\bar Z_0^2+3t\int_0^t\E (D^Z_r)^2\dd r+12\int_0^t\E \Sigma^Z_r\dd r\le C\big(1+\E\bar Z_0^2\big)+C\int_0^t\E\sup_{r'\le r}|\bar Z_{r'}|^2\dd r,
\]
using Doob's inequality. Grönwall and $\E\bar Z_0^2\le2\E(\Lambda_0X_0)^2+2h^2\le2\E X_0^2/\sigma_-^2+2h^2$ give the claim. The linear chain is the case $s\equiv1$.

(c) In fact (b) gives the stronger bound $\P(\sup_{t\le T}|\bar Z_t|\ge P/2)\le4\E\sup_{t\le T}|\bar Z_t|^2/P^2\le Ch^2$. If $\bar Z_t\in[-P/2,P/2)$ then $\bar Z_t\bmod P=\bar Z_t$, so $F(\bar Z_t,\zeta_t)-F(\bar Z_t\bmod P,\zeta_t)$ vanishes off $\{|\bar Z_t|\ge P/2\}$ and is bounded by $2\|F\|_\infty$. Finally $\E F(\bar Z_t\bmod P,\zeta_t)=\sum_\Sst Fp^n_t$ by (a).

(d) $\{\bar Z_t=\bar z\}\subset\{\bar Z_t\bmod P=\bar z\bmod P\}$, which has probability $q^n_t(\bar z\bmod P)$ by (a).

(e) The factor component $\bar\zeta^n$ is the lifted factor chain of \cref{lem:factor}(v), which gives the bound. If $|\bar\zeta^n_t|<\PY/4$, then $\zeta^n_t=\bar\zeta^n_t$, and $g_n=g$ there by \cref{lem:cutoffY}.
\end{proof}

\begin{proof}[Proof of \cref{lem:tight}]
\emph{Semimartingale decomposition.} By \ref{T3}, $\bX^n_t=\bX^n_0+\int_0^tb^\bX_r\dd r+\mathbf M_t$, where the drift is $b^\bX_r=(D^Z_r,b^{Y,n}(\zeta_r))$ and $\mathbf M$ is a square-integrable martingale with $\frac{\dd}{\dd t}\mathrm{tr}\langle\mathbf M\rangle_t\le\Sigma^Z_t+a^{Y,n}(\zeta_t)\le C(1+h|\bar Z_t|)$.

\emph{Drift bounds.} By \cref{lem:lift}(b), $\E\int_0^T(D^Z_r)^2\dd r\le C$. By \cref{lem:factor}(iv),(v), $\E\int_0^Tb^{Y,n}(\zeta_r)^2\dd r\le C\int_0^T\big(1+\E\zeta_r^2\big)\dd r\le C$.

\emph{Compact containment.} By Doob's inequality, $\E\sup_{t\le T}|\bX^n_t|^2\le3\E|\bX^n_0|^2+3T\E\int_0^T|b^\bX_r|^2\dd r+12\E\,\mathrm{tr}\langle\mathbf M\rangle_T\le C$.

\emph{Aldous' condition.} Extend the chain up to $T+1$ with time-independent rates: those for the local volatility $\sigma_{\rm Dup}(T,\cdot)$, for which $a\equiv0$, with the leverage denominator frozen at its value at time $T$. The growth, positivity and moment estimates above hold on this enlarged interval by the same proofs, since the factor rates are autonomous and the spot rates satisfy the same bounds. For stopping times $\tau_n\le T$ and constants $\Delta t_n\downarrow0$,
\[
\E|\bX^n_{\tau_n+\Delta t_n}-\bX^n_{\tau_n}|^2\le2\Delta t_n\E\int_0^{T+1}|b^\bX_r|^2\dd r+2\E\int_{\tau_n}^{\tau_n+\Delta t_n}C\big(1+h|\bar Z_r|\big)\dd r\le C\Delta t_n\to0 ,
\]
using compact containment for the second term.
By Aldous' criterion \cite{Ald78}, \cite[\S16]{Bil99}, the laws are tight in $D([0,T];\R^2)$. The jumps are bounded by $K_1h+L_1\delta\to0$, so every limit point is supported on continuous paths \cite[\S3.10]{EK86}.

\emph{The linear chain.} The lifted linear chain $\bar Z^{\circ,n}$ is treated in the same way: it has the drift and the second-moment rate of the spot component with $s\equiv1$ (\cref{lem:lift}(b)), and the factor component is dropped.
\end{proof}

\subsection{The Dupire limit}\label{app:dupire}
\begin{proof}[Proof of \cref{lem:riccati}]
We prove the lemma with the explicit bounds
\[
\cI^{(k),\iota}(q_t)\le\frac{16}{w'_kt}+4\sqrt{\frac{C_k}{w'_k}},\qquad w'_k:=(1-\theta)w_k,\qquad C_k:=\frac{16M^2}{w'_1}+\frac{1024M^4}{w_1'^2w'_k},
\]
and $\cI^{(k),\iota}(q_t)\le\max\big(\cI^{(k),\iota}(q_0),4\sqrt{C_k/w'_k}\big)$ if $q_0>0$; then $C_\bI:=\max_k\max\big(16/w'_k,4\sqrt{C_k/w'_k}\big)$. We treat $\iota=+$; the case $\iota=-$ is identical, with $kh$ replaced by $-kh$. Take $n$ so large that $K_1h\le1$ and $h\|c_n\|_\infty\le w_1$.

\emph{Step 1: the shifted law.} Let $q_{[k]}(z):=q(z+kh)$. Differentiating and substituting $z\mapsto z+kh$ in the forward equation shows that $q_{[k]}$ solves the forward equation of the generator $\tilde\LL_t$ with shifted rates $\tilde\lambda^\iota_j(z):=\lambda^\iota_j(t,z+kh)$. Only the unit-step rates depend on $z$, and by \cref{lem:spotrates}(iv)
\begin{equation}\label{eq:shift-rates}
|\tilde\lambda^\iota_1(z)-\lambda^\iota_1(z)|\le\frac{kh}{h}\Big(\tfrac14\|\partial_zc_n\|_\infty+\|\partial_za_n\|_\infty\Big)\le kM .
\end{equation}

\emph{Step 2: derivative of the $\chi^2$-distance.} Let $\upsilon:=q_{[k]}/q$ and $\Upsilon:=\sum_zq\upsilon^2-1=\sum_z(q_{[k]}-q)^2/q=k^2h^2\cI^{(k),+}(q)$. The state space is finite and $q_t>0$ for $t>0$, so $\Upsilon$ is locally Lipschitz on $(0,T]$; if $q_0>0$, then $q_t>0$ for all $t\ge0$ and $\Upsilon$ is Lipschitz on $[0,T]$. For almost every $t$ we have
\[
\dot\Upsilon=\sum_z\big(2\upsilon\,\dot q_{[k]}-\upsilon^2\dot q\big)=2\sum_zq_{[k]}(\tilde\LL\upsilon)-\sum_zq\,\LL^Z(\upsilon^2),
\]
by the duality between the actions on measures and on functions. Write $\tilde\LL=\LL^Z+(\tilde\LL-\LL^Z)$ and $q_{[k]}=q\upsilon$. The pointwise identity $2\upsilon(\upsilon'-\upsilon)-(\upsilon'^2-\upsilon^2)=-(\upsilon'-\upsilon)^2$ gives $2\upsilon\LL^Z\upsilon-\LL^Z(\upsilon^2)=-\sum_{j,\iota}\lambda^\iota_j(\upsilon(\cdot+\iota jh)-\upsilon)^2$. Hence
\begin{equation}\label{eq:chi2-derivative}
\dot\Upsilon=-\mathrm{Dir}+2\sum_{z,\iota}q_{[k]}(z)\big(\tilde\lambda^\iota_1-\lambda^\iota_1\big)(z)\big(\upsilon(z+\iota h)-\upsilon(z)\big),\qquad\mathrm{Dir}:=\sum_{z,j,\iota}q\lambda^\iota_j\big(\upsilon(z+\iota jh)-\upsilon(z)\big)^2 .
\end{equation}

\emph{Step 3: the error term.} By \eqref{eq:shift-rates}, Cauchy--Schwarz, $\sum_{z,\iota}q\upsilon^2=2(\Upsilon+1)$ and $\lambda^\iota_1\ge w'_1/(4h^2)$ \eqref{eq:lambda-lower}, the error term is at most
\begin{align*}
2kM\Big(\sum_{z,\iota}q\upsilon^2\Big)^{1/2}\Big(\sum_{z,\iota}q(\upsilon(z+\iota h)-\upsilon(z))^2\Big)^{1/2}&\le2kM\sqrt{2(\Upsilon+1)}\sqrt{4h^2\mathrm{Dir}/w'_1}\\
&\le\tfrac12\mathrm{Dir}+\frac{16k^2M^2h^2(\Upsilon+1)}{w'_1},
\end{align*}
by Young's inequality.

\emph{Step 4: lower bound on the Dirichlet form.} We have the exact identity
\[
\Upsilon=\sum_zq(z)\big(\upsilon(z-kh)-\upsilon(z)\big),
\]
because $\sum_zq(z)\upsilon(z-kh)=\sum_zq(z)^2/q(z-kh)=\sum_vq(v+kh)^2/q(v)=\Upsilon+1$ and $\sum_zq\upsilon=\sum_zq_{[k]}=1$. By Cauchy--Schwarz with $\sum_zq=1$, $\Upsilon^2\le\sum_zq(\upsilon(z-kh)-\upsilon(z))^2$. Keeping only the steps $-kh$ in $\mathrm{Dir}$ and using $\lambda^-_k\ge w'_k/(4k^2h^2)$ (by \eqref{eq:alpha-ref} for $k\ge2$ and \eqref{eq:lambda-lower} for $k=1$),
\[
\mathrm{Dir}\ge\frac{w'_k}{4k^2h^2}\,\Upsilon^2 .
\]

\emph{Step 5: Riccati inequality.} Combining Steps 2--4 and dividing by $k^2h^2$, $\cI:=\cI^{(k),+}(q_t)$ satisfies
\[
\dot\cI\le-\frac{w'_k}8\cI^2+\frac{16M^2}{w'_1}\big(k^2h^2\cI+1\big)\le-\frac{w'_k}{16}\cI^2+C_k,
\]
where we used $kh\le1$ and Young's inequality $\frac{16M^2}{w'_1}\cI\le\frac{w'_k}{16}\cI^2+\frac{1024M^4}{w_1'^2w'_k}$.

\emph{Step 6: integration.} Put $m:=4\sqrt{C_k/w'_k}$, so that $C_k=\frac{w'_k}{16}m^2$. Wherever $\cI>m$,
\[
\dot\cI\le-\frac{w'_k}{16}\big(\cI^2-m^2\big)\le-\frac{w'_k}{16}(\cI-m)^2,\qquad\text{that is,}\qquad\frac{\dd}{\dd t}\,\frac1{\cI-m}\ge\frac{w'_k}{16}.
\]
Let $t\in(0,T]$ with $\cI(t)>m$, and let $(\tau,t]$ be the largest interval of this form on which $\cI>m$. There $1/(\cI-m)$ is positive and increases at rate at least $w'_k/16$, so $1/(\cI(t)-m)\ge\frac{w'_k}{16}(t-t')+1/(\cI(t')-m)$ for $t'\in(\tau,t)$. If $\tau>0$, then $\cI(\tau)=m$ by continuity, and the right side is unbounded as $t'\downarrow\tau$, which is impossible. So $\tau=0$, and letting $t'\downarrow0$ gives $\cI(t)-m\le16/(w'_kt)$, the first claim. If $q_0>0$, then $\cI$ is Lipschitz on $[0,T]$ and the inequality of Step 5 holds almost everywhere there; the same argument excludes $\cI(0)=m$, so $\cI>m$ and $\dot\cI\le0$ on $[0,t]$, and $\cI(t)\le\cI(0)$. This is the second claim.
\end{proof}

\begin{proof}[Proof of \cref{prop:dupire}]
(i) Consider the lifted linear chain $\bar Z^\circ=\bar Z^{\circ,n}$ of \cref{sec:lift}.

\emph{Tightness.} By \cref{lem:tight}, the laws of $\bar Z^\circ$ are tight in $D([0,T];\R)$, and every limit point is supported on continuous paths.

\emph{Generator convergence.} Let $\phi\in C^3_c(\R)$ and $n$ so large that $\supp\phi\subset[-P/4+K_1h,P/4-K_1h]$. Then $\LL^Z_t\phi(z)=0=\cA^Z_t\phi(z)$ for $z$ in the lift outside $\supp\phi+[-K_1h,K_1h]$, and on that set $c_n=c$, $a_n=a$. Taylor's formula and \eqref{eq:spot-moments} (the computation is the spot part of \cref{lem:consist}) give $\sup_{t,z}|\LL^Z_t\phi(z)-\cA^Z_t\phi(z)|\le C_\phi h$.

\emph{Martingale problem.} For fixed $n$ the rates are bounded, so $\phi(\bar Z^\circ_t)-\phi(\bar Z^\circ_0)-\int_0^t\LL^Z_r\phi(\bar Z^\circ_r)\dd r$ is a martingale. Let $\bar Z^\circ$ converge in law along a subsequence to $Z^\star$. For $0\le t_1\le\dots\le t_m\le t'<t$ and $\varphi_i\in C_b(\R)$,
\[
\E\Big[\Big(\phi(\bar Z^\circ_t)-\phi(\bar Z^\circ_{t'})-\int_{t'}^t\cA^Z_r\phi(\bar Z^\circ_r)\dd r\Big)\prod_i\varphi_i(\bar Z^\circ_{t_i})\Big]=O(h).
\]
The functional in the expectation is bounded, and it is continuous at every continuous path because $\cA^Z_r\phi(z)$ is bounded, measurable in $r$ and continuous in $z$, uniformly in $r$. Passing to the limit, $Z^\star$ solves the martingale problem for $\cA^Z$. The initial laws converge to $\Law(\Lambda_0X_0)$, since the rounding error is at most $h/2$. By well-posedness, $Z^\star\overset{d}=\tilde Z$, and the whole sequence converges.

\emph{Uniformity in $t$ and the torus.} By Skorokhod's representation \cite[\S6]{Bil99} we may assume $\bar Z^\circ\to\tilde Z$ a.s. in the Skorokhod topology; since $\tilde Z$ is continuous, the convergence is uniform on $[0,T]$ \cite[\S12]{Bil99}. For $F$ with $\|F\|_\infty+\mathrm{Lip}(F)\le1$, $\sup_t|\E F(\bar Z^\circ_t)-\E F(\tilde Z_t)|\le\E\sup_t\min\big(2,|\bar Z^\circ_t-\tilde Z_t|\big)$, which does not depend on $F$ and tends to $0$ by dominated convergence. So $\sup_td_{BL}(\Law(\bar Z^\circ_t),\tilde q_t)\to0$. By \cref{lem:lift}(a),(c), the law $q^n_t$ viewed on $[-P/2,P/2)$ differs from $\Law(\bar Z^\circ_t)$ by at most $Ch^2$ in total variation, uniformly in $t$, and $d_{BL}$ is bounded by twice the total variation distance.

(ii) Fix $t_0\in(0,T]$ and $R>0$, and let $\cD:=[t_0,T]\times[-R,R]$. Let $\phi_1\in C^\infty_c([-1,1])$, $\phi_1\ge0$, $\int\phi_1=1$, and for $\epsilon\in(0,1]$ and $z\in\R$ let $\phi^z_\epsilon(z'):=\epsilon^{-1}\phi_1((z'-z)/\epsilon)$, so that $\|\phi^z_\epsilon\|_\infty+\mathrm{Lip}(\phi^z_\epsilon)\le C\epsilon^{-2}$. Take $n$ so large that $[-R-1,R+1]\subset(-P/2,P/2)$. For $(t,z)\in\cD$ we compare $\hat\varrho^n(t,z)$ with $\mathsf Q_\epsilon(t,z):=\int\phi^z_\epsilon\dd\tilde q_t$ in three steps.
\begin{itemize}
\item By \cref{cor:density}, $\hat\varrho^n_t$ is $\frac12$-H\"older with constant $C(t_0)$, so $\big|\hat\varrho^n(t,z)-\int\phi^z_\epsilon\,\hat\varrho^n_t\dd z'\big|\le C(t_0)\epsilon^{1/2}$.
\item By \eqref{eq:interpolants}, $\hat\varrho^n_t$ is the lattice law smoothed by a hat function of width $h$:
\[
\int\phi^z_\epsilon\,\hat\varrho^n_t\dd z'=\sum_{z'}q^n_t(z')\int\phi^z_\epsilon(z'+hw)(1-|w|)^+\dd w .
\]
So $\big|\int\phi^z_\epsilon\,\hat\varrho^n_t\dd z'-\sum_{z'}\phi^z_\epsilon(z')q^n_t(z')\big|\le h\,\mathrm{Lip}(\phi^z_\epsilon)\le Ch\epsilon^{-2}$.
\item By the definition of $d_{BL}$, $\big|\sum_{z'}\phi^z_\epsilon(z')q^n_t(z')-\mathsf Q_\epsilon(t,z)\big|\le C\epsilon^{-2}d_{BL}(q^n_t,\tilde q_t)$.
\end{itemize}
Hence, with $\mathsf d_n:=\sup_{t\le T}d_{BL}(q^n_t,\tilde q_t)$, which tends to $0$ by (i),
\[
\sup_\cD\big|\hat\varrho^n-\mathsf Q_\epsilon\big|\le C(t_0)\epsilon^{1/2}+C\epsilon^{-2}(h_n+\mathsf d_n).
\]
Consequently $\sup_\cD|\hat\varrho^n-\hat\varrho^m|\le2C(t_0)\epsilon^{1/2}+C\epsilon^{-2}(h_n+h_m+\mathsf d_n+\mathsf d_m)$. Choosing first $\epsilon$ small and then $n,m$ large shows that $(\hat\varrho^n)$ is a Cauchy sequence in $C(\cD)$; each $\hat\varrho^n$ is continuous on $\cD$, because $t\mapsto q^n_t$ is continuous. So $\hat\varrho^n$ converges uniformly on $\cD$ to a continuous function $\tilde q$, and since $t_0$ and $R$ are arbitrary, locally uniformly on $(0,T]\times\R$. No estimate in time is needed beyond the uniformity in (i).

\emph{Identification.} For $\varphi\in C_c(\R)$ and $t>0$, $\sum_z\varphi(z)q^n_t(z)=\int\varphi\,\hat\varrho^n_t\dd z+o(1)\to\int\varphi\,\tilde q(t,\cdot)\dd z$, while by (i) the left side converges to $\int\varphi\dd\tilde q_t$. Hence $\tilde q(t,\cdot)$ is a density of $\tilde q_t$.

(iii) \emph{Regularity.} By \cref{cor:density}, $\sqrt{\tilde q}$ is bounded on $[t_0,T]\times\R$. Put $I_n=[-P/2,P/2)$, and define the piecewise constant difference quotient
\[
 v_n(t,z)=\1_{I_n}(z)\frac{\sqrt{\bar\varrho^n(t,z+h)}-\sqrt{\bar\varrho^n(t,z)}}{h}.
\]
The difference is computed using the periodic interpolant and then extended by zero outside one period. By \eqref{eq:sqrt-dirichlet} and \cref{lem:riccati}, $\|v_n\|_{L^2([t_0,T]\times\R)}^2\le\int_{t_0}^TC_\bI(1+t^{-1})\dd t$. For a compactly supported smooth test function $\phi$ in $(t_0,T)\times\R$, its support and shifts eventually lie strictly inside $I_n$. Discrete summation by parts gives
\[
 \iint v_n\phi=-\iint\sqrt{\bar\varrho^n(t,z)}\frac{\phi(t,z)-\phi(t,z-h)}{h}\dd z\dd t\longrightarrow-\iint\sqrt{\tilde q}\,\partial_z\phi.
\]
Consequently every weakly convergent $L^2$ subsequence has limit $\partial_z\sqrt{\tilde q}$, and $\partial_z\tilde q=2\sqrt{\tilde q}\,\partial_z\sqrt{\tilde q}\in L^2((t_0,T)\times\R)$ by the Sobolev chain rule. Thus $\tilde q\in L^\infty\cap L^2(t_0,T;H^1_{loc})$.

\emph{Weak equation.} By Itô's formula for $\tilde Z$, for $\phi\in C^{1,2}_c((0,T)\times\R)$, $\iint\tilde q\,(\partial_t\phi+\frac12\partial_{zz}\phi+(a-\frac c2)\partial_z\phi)\dd z\dd t=0$. Integrating by parts once in $z$, which is allowed since $\partial_z\tilde q\in L^2_{loc}$,
\[
\iint\Big(\tilde q\,\partial_t\phi-\tfrac12\partial_z\tilde q\,\partial_z\phi+\big(a-\tfrac c2\big)\tilde q\,\partial_z\phi\Big)\dd z\dd t=0 .
\]
So $\tilde q$ is a nonnegative weak solution, in the energy class, of the divergence-form equation $\partial_t\tilde q=\partial_z\big(\frac12\partial_z\tilde q-(a-\frac c2)\tilde q\big)$, whose drift is bounded on compacts.

\emph{Harnack inequality.} For such equations the parabolic Harnack inequality holds \cite{Mos64,AS67,Tru68}: for every $(t_1,z_1)$ with $t_1>0$ and $r>0$ with $4r^2<t_1$, there is $C_H$, depending on $r$ and on the bound of $a-\frac c2$ on $[t_1-4r^2,t_1]\times[z_1-2r,z_1+2r]$, such that
\[
\sup_{Q^-}\tilde q\le C_H\inf_{Q^+}\tilde q,\qquad Q^-:=(t_1-3r^2,t_1-2r^2)\times(z_1-r,z_1+r),\quad Q^+:=(t_1-r^2,t_1)\times(z_1-r,z_1+r).
\]
\emph{Strong minimum principle.} Suppose $\tilde q(t_1,z_1)=0$ for some $t_1>0$. Since $(t_1,z_1)$ lies in the closure of $Q^+$ and $\tilde q$ is continuous, $\inf_{Q^+}\tilde q=0$, so $\tilde q=0$ on $Q^-$. In words: a zero at $(t,z)$ forces zeros at all points $(t'',z'')$ with $t-3r^2<t''<t-2r^2$ and $|z''-z|<r$, for every admissible $r$.

Iterating this along a chain of overlapping cylinders, in which each step moves backwards in time by a multiple of $r^2$ and sideways by at most $r/2$, with $r$ small, shows that $\tilde q(t',\cdot)\equiv0$ for every $t'<t_1$ close to $t_1$; this is the usual Harnack chain argument. It contradicts $\int\tilde q(t',z)\dd z=1$. So $\tilde q>0$ on $(0,T]\times\R$, and by continuity it is bounded below on compacts.
\end{proof}

\subsection{Proofs of the edge identity and of the entropy identities}\label{app:identity}

\begin{proof}[Proof of \cref{lem:edge}]
Since $s\ge g_-/g_+=1/G$, we have $\mathfrak s\le\theta s$ and $s-\mathfrak s\ge(1-\theta)s>0$. Moreover $\sum_\zeta(s-\mathfrak s)w=1-\mathfrak s$ and $\sum_\zeta(s-\mathfrak s)w'=\eta'/\eta-\mathfrak s=e^d-\mathfrak s$, which is positive; so $\nu,\nu'$ are probabilities.

\emph{Identity.} Since $w=(1-\mathfrak s)\nu/(s-\mathfrak s)$ and $w'=(e^d-\mathfrak s)\nu'/(s-\mathfrak s)$, we have $w/w'=(\nu/\nu')e^{-\tilde d}$, so $\sum(s-\mathfrak s)\,w\log(w/w')=(1-\mathfrak s)\big[\KL(\nu|\nu')-\tilde d\big]$. Also $\sum(s-\mathfrak s)(w'-w)=e^d-1$, and $(1-\mathfrak s)(e^{\tilde d}-1)=e^d-\mathfrak s-(1-\mathfrak s)=e^d-1$. Adding gives \eqref{eq:edge-id}, because $\psi(u)=e^u-1-u$.

\emph{Pinsker bound.} Let $\hat g:=g_n-\mathfrak s\eta$, so that $s-\mathfrak s=\hat g/\eta$. Since $\mathfrak s\eta\le\theta g_+/G=\theta g_-$, the function $\hat g$ takes values in $[g_--\mathfrak s\eta,\,g_+-\mathfrak s\eta]$ with $g_--\mathfrak s\eta\ge(1-\theta)g_-$. We have $\sum_\zeta\nu/\hat g=\sum_\zeta w/((1-\mathfrak s)\eta)=:x$ with $1/x=(1-\mathfrak s)\eta$, and likewise $\sum_\zeta\nu'/\hat g=:y$ with $1/y=(e^d-\mathfrak s)\eta=\eta'-\mathfrak s\eta$; thus $\tilde d=\log x-\log y$. Since $1/\hat g$ takes values in an interval of length $(g_--\mathfrak s\eta)^{-1}-(g_+-\mathfrak s\eta)^{-1}$, $|x-y|=|\sum(\nu-\nu')/\hat g|\le\big[(g_--\mathfrak s\eta)^{-1}-(g_+-\mathfrak s\eta)^{-1}\big]\TV(\nu,\nu')$, where $\TV(\nu,\nu')=\frac12\|\nu-\nu'\|_1$. Next, $|\log x-\log y|\le|x-y|/\min(x,y)$, and $1/x,1/y\le g_+-\mathfrak s\eta$ because $\eta,\eta'\le g_+$. Together,
\[
|\tilde d|\le\Big(\frac{g_+-\mathfrak s\eta}{g_--\mathfrak s\eta}-1\Big)\TV(\nu,\nu')=\frac{g_+-g_-}{g_--\mathfrak s\eta}\,\TV(\nu,\nu')\le\frac{G-1}{1-\theta}\,\TV(\nu,\nu').
\]
By Pinsker's inequality \cite[\S2.4]{Tsy09}, $\TV(\nu,\nu')\le\sqrt{\KL(\nu|\nu')/2}$, and the same holds with $\nu,\nu'$ exchanged. This is the second inequality in \eqref{eq:edge-pinsker}.

\emph{Comparison of $d$ and $\tilde d$.} We have $\tilde d-d=F(d)$ with $F(u):=\log(1-\mathfrak se^{-u})-\log(1-\mathfrak s)$. Here $F(0)=0$ and $F'(u)=\mathfrak se^{-u}/(1-\mathfrak se^{-u})\in[0,\mathfrak sG/(1-\theta)]$ for $|u|\le\log G$, because then $\mathfrak se^{-u}\le\mathfrak sG\le\theta$. So $\tilde d-d$ has the sign of $d$, which gives $|d|\le|\tilde d|$, and $|\tilde d-d|\le\frac{G}{1-\theta}\mathfrak s|d|$.

For the last statements, $\eta,\eta'\in[g_-,g_+]$ gives $|d|\le\log G$; $\psi$ is convex, so \[\psi(d)\le\max\big(\psi(\log G),\psi(-\log G)\big)=\psi(\log G)=G-1-\log G\le G,\] where we used $\psi(u)-\psi(-u)=2(\sinh u-u)\ge0$ for $u\ge0$; and $|e^d-1|\le e^{|d|}|d|\le G|d|$.
\end{proof}

We now give the proof of \cref{lem:identity,lem:identity-corr} in full. The former is the case $\rho=0$ of the latter, in which there are no joint moves: then $\Gamma\equiv0$, $\omega_e=0$, $\alpha^\circ_e=\alpha_e$, $D^{\rm red}_Y=D_Y$ and $\Lin=\mathrm{dfc}=\mathrm{jnt}=0$. We fix $n$ and $t\in(0,T]$ and use the notation of \cref{sec:entropy,sec:entropy-corr}. The rates of the chain are defined in \cref{sec:factorchain} ($u^\iota_l$), \cref{sec:spotrates} ($\alpha^\iota_k$, $\beta^\iota$) and \cref{sec:corrchain} ($\Gamma_{lk}$).

\emph{Relative entropy between two chains.} Let $\LL$ and $\hat\LL$ be generators on a finite set, with off-diagonal entries $\LL(x,y),\hat\LL(x,y)\ge0$ and zero row sums, and let $\dot p=p\LL$, $\dot\mu=\mu\hat\LL$ with $p,\mu>0$. Put $r=p/\mu$. Differentiating $p\log(p/\mu)$ by the product rule gives $\dot p\log r+\dot p-r\dot\mu$, and $\sum_x\dot p(x)=\sum_yp(y)\sum_x\LL(y,x)=0$. So
\[
\frac{\dd}{\dd t}\sum_xp\log\frac p\mu=\sum_x\dot p(x)\log r(x)-\sum_xr(x)\dot\mu(x).
\]
In the first sum insert $\dot p(x)=\sum_yp(y)\LL(y,x)$ and use $\LL(y,y)=-\sum_{x\ne y}\LL(y,x)$; in the second use the same manipulation for $\mu$ and $\hat\LL$. This gives
\[
\sum_x\dot p(x)\log r(x)=\sum_{x\ne y}p(x)\LL(x,y)\log\frac{r(y)}{r(x)},\qquad\sum_xr(x)\dot\mu(x)=\sum_{x\ne y}\mu(x)\hat\LL(x,y)\big(r(y)-r(x)\big).
\]
With $p=\mu r$ and the algebraic identity $r\log(r'/r)=-\Phi(r,r')+(r'-r)$, we obtain
\begin{equation}\label{eq:H-two-chains}
\frac{\dd}{\dd t}\sum p\log\frac p\mu=-\sum_{x\ne y}\mu(x)\LL(x,y)\Phi\big(r(x),r(y)\big)+\sum_{x\ne y}\mu(x)\big(\LL-\hat\LL\big)(x,y)\big(r(y)-r(x)\big).
\end{equation}
The first sum is a dissipation, nonpositive since $\Phi\ge0$; the second, the \emph{mismatch}, involves only the difference of the generators.

\emph{The two generators.} We apply \eqref{eq:H-two-chains} with $\LL=\LL^n_t[p_t]$, the generator of the chain frozen at the current law, and $\hat\LL=\LL^Z\oplus\LL^Y$. By \cref{lem:wellposed}(i), $\dot q=q\LL^Z$, and by \cref{lem:factor}(i), $\gbar\LL^Y=0$; hence $\mu=q\otimes\gbar$ solves $\dot\mu=\mu\hat\LL$, and $p,\mu>0$ for $t>0$ by \cref{lem:wellposed}. For $\iota=\pm$, $k\in\cK$ and $l\in\cL$ write $z'=z+\iota kh$, $\zeta'=\zeta+\iota\varsigma l\delta$ and $e=(z,z')$. By \eqref{eq:shift-corr}, the moves from $(z,\zeta)$ and their rates are:
\begin{center}\small
\begin{tabular}{llll}
\toprule
move & to & rate under $\LL^n_t[p]$ & rate under $\hat\LL$\\\midrule
pure spot & $(z',\zeta)$ & $(s-\mathfrak s_e)\alpha^\circ_e+\beta^+_e=s\alpha_e+\beta_e-s\,\omega_e\alpha_e$ & $\alpha_e+\beta_e$\\
pure factor & $(z,\zeta')$ & $u^{\iota\varsigma}_l-\sum_k\Gamma_{lk}$ & $u^{\iota\varsigma}_l$\\
joint & $(z',\zeta')$ & $\Gamma_{lk}$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

\emph{The dissipation.} Fix a spot edge $e=(z,z')$. Since $\mu(z,\zeta)=q(z)\gbar(\zeta)$, $r(z,\zeta)=\gamma_z(\zeta)/\gbar(\zeta)$ and $\Phi$ is $1$-homogeneous, the part $(s-\mathfrak s_e)\alpha^\circ_e$ of the pure spot rate contributes
\begin{align*}
&\sum_\zeta\mu(z,\zeta)\,\big(s(z,\zeta)-\mathfrak s_e\big)\alpha^\circ_e\,\Phi\big(r(z,\zeta),r(z',\zeta)\big)\\&=q(z)\,\alpha^\circ_e\sum_\zeta\big(s(z,\zeta)-\mathfrak s_e\big)\,\Phi\big(\gamma_z(\zeta),\gamma_{z'}(\zeta)\big)=q(z)\,(1-\mathfrak s_e)\,\alpha^\circ_e\big[\KL(\nu^e_z|\nu^e_{z'})+\psi(\tilde d_e)\big],
\end{align*}
by \cref{lem:edge} with $w=\gamma_z$, $w'=\gamma_{z'}$ and $\mathfrak s=\mathfrak s_e$; then $\nu=\nu^e_z$, $\nu'=\nu^e_{z'}$, $d=d_e$ and $\tilde d=\tilde d_e$. The part $\beta^+_e$ gives $D_\beta$ after summation over edges. By definition, the pure factor moves give $D^{\rm red}_Y$, since $\zeta'$ runs over both factor displacements $\pm l\delta$ as $\iota$ does, and the joint moves give $\sum_{\iota,l,k}\mathrm{jnt}^\iota_{lk}$. So the dissipation in \eqref{eq:H-two-chains} equals
\[
-\sum_eq(z)\,(1-\mathfrak s_e)\,\alpha^\circ_e\big[\KL(\nu^e_z|\nu^e_{z'})+\psi(\tilde d_e)\big]-D_\beta-D^{\rm red}_Y-\sum_{\iota,l,k}\mathrm{jnt}^\iota_{lk} .
\]

\emph{The mismatch.} For a joint move write
\[
r(z',\zeta')-r(z,\zeta)=\big[r(z',\zeta)-r(z,\zeta)\big]+\big[r(z,\zeta')-r(z,\zeta)\big]+\big[r(z',\zeta')-r(z',\zeta)-r(z,\zeta')+r(z,\zeta)\big].
\]
With the rate $\Gamma_{lk}$, the third bracket sums to $\Lin$. The second bracket cancels against the mismatch of the pure factor move to $(z,\zeta')$, whose rates under the two generators differ by $-\sum_k\Gamma_{lk}$. The first bracket, summed over $l$, has the total rate $\sum_l\Gamma_{lk}=s\,\omega_e\alpha_e$; together with the pure spot move, whose rates differ by $(s-1)\alpha_e-s\,\omega_e\alpha_e$, the coefficient of $r(z',\zeta)-r(z,\zeta)$ is $(s-1)\alpha_e$, as for the base chain. Since $\mu(z,\zeta)\big(r(z',\zeta)-r(z,\zeta)\big)=q(z)\big(\gamma_{z'}(\zeta)-\gamma_z(\zeta)\big)$,
\[
\sum_\zeta\mu\,(s-1)\alpha_e\big(r(z',\zeta)-r(z,\zeta)\big)=q(z)\alpha_e\sum_\zeta(s-1)\big(\gamma_{z'}-\gamma_z\big)=q(z)\alpha_e\big(e^{d_e}-1\big),
\]
because $\sum_\zeta s\gamma_{z'}=\eta(z')/\eta(z)$, $\sum_\zeta s\gamma_z=1$ and $\sum_\zeta(\gamma_{z'}-\gamma_z)=0$. So the mismatch equals $\sum_eq(z)\alpha_e(e^{d_e}-1)+\Lin$.

\emph{Cancellation.} Since $\alpha_e=\alpha^\circ_e+\omega_e\alpha_e$ and $e^{d_e}-1=(1-\mathfrak s_e)(e^{\tilde d_e}-1)$ by \eqref{eq:edge-id},
\[
q(z)\alpha_e\big(e^{d_e}-1\big)=q(z)\,(1-\mathfrak s_e)\,\alpha^\circ_e\big(e^{\tilde d_e}-1\big)+q(z)\,\omega_e\alpha_e\big(d_e+\psi(d_e)\big).
\]
The first term combines with the dissipation of the pure spot move along $e$ to
\begin{align*}
&-q(z)(1-\mathfrak s_e)\alpha^\circ_e\big[\KL(\nu^e_z|\nu^e_{z'})+\psi(\tilde d_e)\big]+q(z)(1-\mathfrak s_e)\alpha^\circ_e\big(e^{\tilde d_e}-1\big)\\
&\qquad=-q(z)(1-\mathfrak s_e)\alpha^\circ_e\KL(\nu^e_z|\nu^e_{z'})+q(z)(1-\mathfrak s_e)\alpha^\circ_e\,\tilde d_e,
\end{align*}
because $\psi(u)=e^u-1-u$: the terms $\psi(\tilde d_e)$ cancel exactly. Since $(1-\mathfrak s_e)\alpha^\circ_e=\alpha^\circ_e-\beta^-_e$ and $\alpha^\circ_e+\omega_e\alpha_e=\alpha_e$,
\[
(1-\mathfrak s_e)\alpha^\circ_e\,\tilde d_e+\omega_e\alpha_e\,d_e=\big(\alpha_e+\beta_e\big)d_e-\beta^+_ed_e+(1-\mathfrak s_e)\alpha^\circ_e\big(\tilde d_e-d_e\big).
\]
Summing over the edges, the last two terms give $\mathsf R_\beta$ \eqref{eq:Rbeta}, and what is left of the second term of the preceding display is $\sum_eq(z)\omega_e\alpha_e\psi(d_e)=\sum_{\iota,l,k}\mathrm{dfc}^\iota_{lk}$, because $\omega_e=\sum_l\omega_{lk}$.

\emph{Summation by parts.} By duality and \cref{lem:wellposed}(i),
\begin{align*}
\sum_z\dot q(z)\log\eta(z)&=\sum_zq(z)\big(\LL^Z\log\eta\big)(z)\\&=\sum_zq(z)\sum_{k,\iota}\lambda^\iota_k(z)\big(\log\eta(z+\iota kh)-\log\eta(z)\big)=\sum_eq(z)\big(\alpha_e+\beta_e\big)d_e .
\end{align*}
Collecting the terms gives \eqref{eq:identity-corr}, and \eqref{eq:identity} for $\rho=0$.

\emph{The remainder.} By \eqref{eq:edge-pinsker} and $\mathfrak s_e\alpha^\circ_e=\beta^-_e$, $(1-\mathfrak s_e)\alpha^\circ_e|\tilde d_e-d_e|\le\frac G{1-\theta}\beta^-_e|d_e|$, and $\beta^+_e|d_e|\le\frac G{1-\theta}\beta^+_e|d_e|$. Hence $|\mathsf R_\beta|\le\frac G{1-\theta}\sum_eq(z)|\beta_e||d_e|$.\qed

\subsection{Proofs of the entropy estimates}\label{app:entropy-proofs}

\begin{proof}[Proof of \cref{lem:lower}]
Recall that $G>1$ (\cref{sec:conventions}). The proof applies to the base chain and to the chain with joint moves; in both cases the weights in $D_{KL}$ satisfy \eqref{eq:weights}, with $\bomega=0$ for the base chain. Put $\underline c:=\frac12(1-\theta)(1-\bomega)$.

\emph{Edge form.} For $k\in\cK$ let $D_k(z):=\log\eta(z+kh)-\log\eta(z)$. Grouping the two directed edges between $z$ and $z+kh$,
\[
\sum_z\dot q\log\eta=\sum_zq\,\LL^Z\log\eta=\sum_k\sum_zj_k(z)D_k(z),\qquad j_k(z):=q(z)\lambda^+_k(z)-q(z+kh)\lambda^-_k(z+kh),
\]
where $j_k(z)$ is the net flux from $z$ to $z+kh$.

\emph{Fluxes.} For $k\ge2$, $\lambda^\pm_k=\alpha^{\rm ref}_k$ and $j_k=\alpha^{\rm ref}_k(q(z)-q(z+kh))$. For $k=1$, writing $q=q(z)$, $q'=q(z+h)$,
\[
|j_1(z)|\le\frac{w_1}{2h^2}|q-q'|+\frac Ch\big(1+|a_n(z)|+|a_n(z+h)|\big)(q+q'),
\]
from the definitions of $\alpha^\pm_1$ and $|\beta^\pm|\le|a_n|/h$ \eqref{eq:beta-bounds}.

\emph{Young's inequality.} Let $e$ and $e'$ be the two directed edges between $z$ and $z+kh$. By \eqref{eq:edge-pinsker}, $D_k(z)^2=d_e^2=d_{e'}^2\le C_G^2\min\big(\KL(\nu^e_z|\nu^e_{z+kh}),\KL(\nu^{e'}_{z+kh}|\nu^{e'}_z)\big)$. By \eqref{eq:weights}, the two edges have weights at least $\underline c\,\alpha^{\rm ref}_kq$ and $\underline c\,\alpha^{\rm ref}_kq'$ in $D_{KL}$, with $q'=q(z+kh)$. So
\[
\underline c\,\alpha^{\rm ref}_k(q+q')D_k^2\le C_G^2\big[q(1-\mathfrak s_e)\alpha^\circ_e\KL(\nu^e_z|\nu^e_{z+kh})+q'(1-\mathfrak s_{e'})\alpha^\circ_{e'}\KL(\nu^{e'}_{z+kh}|\nu^{e'}_z)\big],
\]
and Young's inequality gives
\[
|j_kD_k|\le\frac{\varepsilon\,\underline c}{C_G^2}\alpha^{\rm ref}_k(q+q')D_k^2+\frac{C_G^2}{4\varepsilon\,\underline c}\frac{j_k^2}{\alpha^{\rm ref}_k(q+q')}.
\]
Summed over $k,z$, the first terms are at most $\varepsilon D_{KL}$.

\emph{The flux terms.} For $k\ge2$, $j_k^2/(\alpha^{\rm ref}_k(q+q'))\le\alpha^{\rm ref}_k(q-q')^2/q'$, and $\sum_z(q(z)-q(z+kh))^2/q(z+kh)=k^2h^2\cI^{(k),-}(q)$ after the substitution $z\mapsto z-kh$. So the sum is $\frac{w_k}2\cI^{(k),-}$. For $k=1$, by $(x+y)^2\le2x^2+2y^2$,
\[
\frac{j_1^2}{\alpha^{\rm ref}_1(q+q')}\le\frac{w_1}{h^2}\frac{(q-q')^2}{q'}+C\big(1+a_n(z)^2+a_n(z+h)^2\big)(q+q').
\]
Since $|a_n(z+h)-a_n(z)|\le Mh$, we have $a_n(z+h)^2\le2a_n(z)^2+C$, and summing over $z$ gives at most $2w_1\cI^{(1),-}+C(1+\sum_zqa_n^2)$.

\emph{The drift term.} Only unit edges carry $\beta$. For $e=(z,z+\iota h)$, the weight of $e$ in $D_{KL}$ is at least $\underline c\,\alpha^{\rm ref}_1q=\underline c\,w_1q/(2h^2)$, and $|\beta_e|\le|a_n(z)|/h$, so
\[
q|\beta_e||d_e|\le\frac{\varepsilon\,\underline c\,w_1}{2C_G^2h^2}\,q\,d_e^2+\frac{C_G^2h^2}{2\varepsilon\,\underline c\,w_1}\,q\,\beta_e^2\le\varepsilon\,q(1-\mathfrak s_e)\alpha^\circ_e\KL(\nu^e_z|\nu^e_{z+\iota h})+\frac{C_G^2}{2\varepsilon\,\underline c\,w_1}\,q\,a_n(z)^2 .
\]
Summing and replacing $\varepsilon$ by $\varepsilon/2$ gives the claim.
\end{proof}

The next two lemmas concern the chain with joint moves of \cref{sec:corrchain}, with the notation of \cref{sec:entropy-corr}.

\begin{lemma}[Linear correlation term]\label{lem:xlin}
For every $\varepsilon>0$,
\[
|\Lin|\le\varepsilon D_{KL}+C_\varepsilon\big(1+\E\zeta_t^2+\bI\big).
\]
\end{lemma}

\begin{proof}[Proof of \cref{lem:xlin}]
Fix $(\iota,l,k)$ and take $\iota=+$, $\varsigma=+$; the other three sign combinations are identical after replacing $kh$ by $\iota kh$ and $l\delta$ by $\iota\varsigma l\delta$, which only changes the direction of the shifts and interchanges $\cI^{(k),+}$ and $\cI^{(k),-}$. Write $z'=z+kh$ and $\nabla r(z,\zeta):=r(z',\zeta)-r(z,\zeta)$. Then $r(z',\zeta+l\delta)-r(z',\zeta)-r(z,\zeta+l\delta)+r(z,\zeta)=\nabla r(z,\zeta+l\delta)-\nabla r(z,\zeta)$, and with $\mu\Gamma_{lk}=q(z)\gbar(\zeta)\cJ_{lk}(\eta(z))g_n(\zeta)$,
\[
\Lin^{+lk}=\sum_zq(z)\cJ_{lk}(\eta(z))\sum_\zeta(\gbar g_n)(\zeta)\big[\nabla r(z,\zeta+l\delta)-\nabla r(z,\zeta)\big].
\]
\emph{Shift.} The shift $\zeta\mapsto\zeta-l\delta$ is a bijection of the torus $\Y$, so the inner sum equals $\sum_\zeta\nabla r(z,\zeta)\big[(\gbar g_n)(\zeta-l\delta)-(\gbar g_n)(\zeta)\big]$, without boundary terms. For every $\zeta\in\Y$,
\[
(\gbar g_n)(\zeta-l\delta)-(\gbar g_n)(\zeta)=-\gbar(\zeta)\,l\delta\,\fb_l(\zeta),\qquad\fb_l(\zeta):=\frac{g_n(\zeta)-g_n(\zeta-l\delta)\,\gbar(\zeta-l\delta)/\gbar(\zeta)}{l\delta}.
\]
Writing $g_n(\zeta)-g_n(\zeta-l\delta)R=(g_n(\zeta)-g_n(\zeta-l\delta))+g_n(\zeta-l\delta)(1-R)$ with $R=\gbar(\zeta-l\delta)/\gbar(\zeta)$, and using $\|g_n'\|_\infty\le C$ (\cref{lem:cutoffY}) and \cref{lem:factor}(ii), $|\fb_l(\zeta)|\le C(1+|\zeta|)$ on $\Y$. (For the positive factor shift, $\fb_l$ is a lattice version of $\partial_\zeta(g\gbar)/\gbar=2\bY$, see \cref{sec:continuum}; the minus sign appears in the preceding difference.) Since $\gbar\nabla r=\gamma_{z'}-\gamma_z$, the inner sum is $-l\delta\,(m(z')-m(z))$ with $m(u):=\E_{\gamma_u}\fb_l$.

\emph{Summation by parts.} On the torus $\T$, $\sum_zF(z)(m(z+kh)-m(z))=\sum_zm(z)(F(z-kh)-F(z))$. With $F=q\,\cJ_{lk}(\eta)$,
\[
\Lin^{+lk}=-l\delta\sum_zm(z)\Big[\big(q(z-kh)-q(z)\big)\cJ_{lk}(\eta(z-kh))+q(z)\big(\cJ_{lk}(\eta(z-kh))-\cJ_{lk}(\eta(z))\big)\Big].
\]
By \eqref{eq:J-bounds} and $|\eta-\eta'|\le g_+|\log\eta-\log\eta'|$, the bracket is at most $\frac{C}{h\delta}\big(|q(z-kh)-q(z)|+q(z)|d_{(z,z-kh)}|\big)$. So
\[
|\Lin^{+lk}|\le\frac{Cl}h\Big[\Big(\sum_zqm^2\Big)^{1/2}kh\,\cI^{(k),-}(q)^{1/2}+\Big(\sum_zqm^2\Big)^{1/2}\Big(\sum_zq\,d^2_{(z,z-kh)}\Big)^{1/2}\Big],
\]
by Cauchy--Schwarz (with weight $q$ in both terms). By Jensen, $\sum_zqm^2\le\sum_zq\E_{\gamma_z}\fb_l^2=\E\fb_l(\zeta_t)^2\le C(1+\E\zeta_t^2)$. By \eqref{eq:edge-pinsker} and \eqref{eq:weights}, with $e=(z,z-kh)$,
\[
\sum_zq\,d^2_{(z,z-kh)}\le C_G^2\sum_zq\KL(\nu^e_z|\nu^e_{z-kh})\le\frac{4C_G^2k^2h^2}{(1-\theta)(1-\bomega)w_k}\,D_{KL}.
\]
So $|\Lin^{+lk}|\le C(1+\E\zeta_t^2)^{1/2}(\bI^{1/2}+D_{KL}^{1/2})$, and Young's inequality bounds it by $\varepsilon D_{KL}+C_\varepsilon(1+\E\zeta_t^2+\bI)$. Summing over the finitely many $(\iota,l,k)$ completes the proof.
\end{proof}

\begin{lemma}[Joint convexity]\label{lem:jc}
For every $\varepsilon>0$,
\[
\sum_{\iota,l,k}\big(\mathrm{dfc}^\iota_{lk}-\mathrm{jnt}^\iota_{lk}\big)\le\varepsilon D_{KL}+C_\varepsilon\big(1+\E\zeta_t^2+\bI\big).
\]
\end{lemma}

The proof uses an inequality which compares the conditional laws $\gamma_{z\pm kh}$, averaged against $q(z)$, with the factor marginal $\pi_t=\sum_zq(z)\gamma_z$. For $\varphi\ge0$ on $\Y$ and $\zeta_t\sim\pi_t$,
\begin{equation}\label{eq:Qtrick-phi}
\sum_zq(z)\E_{\gamma_{z\pm kh}}\varphi\le\E\varphi(\zeta_t)+kh\sqrt{\cI^{(k),\mp}(q)}\,\big(\E\varphi(\zeta_t)^2\big)^{1/2}.
\end{equation}
Indeed, write $q(z)=q(z\pm kh)+(q(z)-q(z\pm kh))$. The first part gives $\sum_zq(z\pm kh)\E_{\gamma_{z\pm kh}}\varphi=\E\varphi(\zeta_t)$. For the second, Cauchy--Schwarz with weight $q(z\pm kh)$ and Jensen's inequality $(\E_{\gamma_u}\varphi)^2\le\E_{\gamma_u}\varphi^2$ give
\begin{align*}
\sum_z\big(q(z)-q(z\pm kh)\big)\E_{\gamma_{z\pm kh}}\varphi&\le\Big(\sum_z\frac{(q(z)-q(z\pm kh))^2}{q(z\pm kh)}\Big)^{1/2}\big(\E\varphi(\zeta_t)^2\big)^{1/2}\\
&=kh\,\cI^{(k),\mp}(q)^{1/2}\big(\E\varphi(\zeta_t)^2\big)^{1/2},
\end{align*}
where we substituted $u=z\pm kh$.

\begin{proof}[Proof of \cref{lem:jc}]
Fix $(\iota,l,k)$ and put $a_l=\iota\varsigma l\delta$, the signed factor displacement. At a spot point where $\cJ_{lk}(\eta(z))=0$, both contributions vanish; we omit that point in the log-sum calculation. Write $z'=z+\iota kh$, $e=(z,z')$, $\cJ=\cJ_{lk}(\eta(z))$, $\alpha=\alpha^\iota_k(t,z)$, $d=d_e$, and $\omega_{lk}=\eta(z)\cJ/\alpha$, so that $\sum_l\omega_{lk}=\omega_e\le\bomega$ by \ref{D1}.

\emph{Joint term: collapse by the log-sum inequality.} For weights $\varpi_\zeta\ge0$ and $x_\zeta,x'_\zeta>0$, the log-sum inequality \cite[\S2.7]{CT06} gives $\sum_\zeta\varpi_\zeta x_\zeta\log(x_\zeta/x'_\zeta)\ge(\sum\varpi x)\log(\sum\varpi x/\sum\varpi x')$, and the linear part of $\Phi$ is additive, so
\[
\sum_\zeta\varpi_\zeta\Phi(x_\zeta,x'_\zeta)\ge\Phi\Big(\sum_\zeta\varpi_\zeta x_\zeta,\sum_\zeta\varpi_\zeta x'_\zeta\Big).
\]
Apply this for each $z$ with positive joint rate, with $\varpi_\zeta=\mu(z,\zeta)\Gamma_{lk}(z,\zeta)$, $x_\zeta=r(z,\zeta)$ and $x'_\zeta=r(z',\zeta+a_l)$. With $\cU_z:=\sum_\zeta\varpi_\zeta x_\zeta$ and $\cU'_z:=\sum_\zeta\varpi_\zeta x'_\zeta$, this gives $\mathrm{jnt}^\iota_{lk}\ge\sum_z\Phi(\cU_z,\cU'_z)$, and we compute
\[
\cU_z=q\cJ\sum_\zeta g_n\gamma_z=q\cJ\eta(z)=\omega_{lk}q\alpha .
\]
Here we used $\E_{\gamma_z}g_n=\eta(z)$, which is the calibration identity $\E_{\gamma_z}s=1$. For $\cU'_z$, substitute $\zeta'=\zeta+a_l$, a bijection of $\Y$, and write $R_l(\zeta'):=\gbar(\zeta'-a_l)/\gbar(\zeta')$:
\[
\cU'_z=q\cJ\sum_{\zeta'\in\Y}\gamma_{z'}(\zeta')\,g_n(\zeta'-a_l)R_l(\zeta')=\omega_{lk}q\alpha\,e^{d}\,(1+\fr_z),\qquad\fr_z:=\frac{\E_{\gamma_{z'}}\big[g_n(\cdot-a_l)R_l-g_n\big]}{\eta(z')},
\]
because $\E_{\gamma_{z'}}g_n=\eta(z')=e^d\eta(z)$. By \cref{lem:factor}(ii) and $\|g_n'\|_\infty\le C$, $|g_n(\zeta-a_l)R_l(\zeta)-g_n(\zeta)|\le C_1l\delta(1+|\zeta|)$ on $\Y$. Hence, for $n$ large and uniformly in $z$,
\[
|\fr_z|\le\bar\fr_z:=\frac{C_1}{g_-}\,l\delta\,\E_{\gamma_{z'}}(1+|\zeta|)\le\frac{C_1}{g_-}\,L_1\delta\big(1+\PY/2\big)\le\tfrac12,
\]
because $\delta\PY\le3\delta^{1/2}$. So $\cU'_z>0$, and with $e_z:=\log(1+\fr_z)$ we have $\Phi(\cU_z,\cU'_z)=\cU_z\,\psi(\log(\cU'_z/\cU_z))=\omega_{lk}q\alpha\,\psi(d+e_z)$ and, since $|\log(1+x)|\le2|x|$ for $|x|\le\frac12$, $|e_z|\le2\bar\fr_z$.

\emph{Comparison with the deficit.} By convexity, $\psi(d+e)\ge\psi(d)+\psi'(d)e$, so $\psi(d)-\psi(d+e_z)\le|e^d-1||e_z|\le G|d||e_z|$ by \cref{lem:edge}. Hence, using $\omega_{lk}\le1$, Young's inequality, $d^2\le C_G^2\KL(\nu^e_z|\nu^e_{z'})$ and \eqref{eq:weights},
\begin{align*}
\mathrm{dfc}^\iota_{lk}-\mathrm{jnt}^\iota_{lk}&\le\sum_z\omega_{lk}q\alpha\big[\psi(d)-\psi(d+e_z)\big]\le\sum_zq\alpha\,G|d||e_z|\\
&\le\varepsilon\sum_zq(1-\mathfrak s_e)\alpha^\circ_e\KL(\nu^e_z|\nu^e_{z'})+C_\varepsilon\sum_zq\alpha\,\bar\fr_z^2 .
\end{align*}
\emph{Summation.} Every edge occurs once for each $l\in\cL$. Summing over $(\iota,l,k)$ and replacing $\varepsilon$ by $\varepsilon/|\cL|$, the first sum is at most $\varepsilon D_{KL}$.

\emph{Remainder.} By \eqref{eq:alpha-ref}, $\alpha\le2\alpha^{\rm ref}_k\le h^{-2}$. By Jensen and \eqref{eq:Qtrick-phi} with $\varphi=(1+|\zeta|)^2$, and since $\varphi^2\le(1+\PY)^2\varphi$ on $\Y$,
\[
\sum_zq\bar\fr_z^2\le C\delta^2\sum_zq\E_{\gamma_{z'}}\varphi\le C\delta^2\Big(\E\varphi(\zeta_t)+kh(1+\PY)\sqrt{\bI}\,\big(\E\varphi(\zeta_t)\big)^{1/2}\Big).
\]
Here $kh(1+\PY)\le Ch\delta^{-1/2}\le C$, so only second factor moments enter. Multiplying by $h^{-2}$ and using $\delta=c_\delta h$ and $\sqrt{\bI}(1+\E\zeta_t^2)^{1/2}\le\bI+C(1+\E\zeta_t^2)$ gives the claim.
\end{proof}

\subsection{Coercivity of the factor dissipation}\label{app:coercive}

\begin{proof}[Proof of \cref{lem:coercive}]
Fix $z\in\T$ and write $w:=\gamma_z$ and $r:=w/\gbar$; these are positive, by \cref{lem:wellposed}.

\emph{Step 1: a discrete $H^1$ bound for $\sqrt w$.} For $x,y>0$ we have $\Phi(x,y)\ge(\sqrt x-\sqrt y)^2$: with $\tau:=\sqrt{y/x}$, the difference of the two sides is $2x(\tau-1-\log\tau)\ge0$. Keeping only the moves with $l=1$ and $\iota=+$, whose rates are at least $\frac12\bar u_1g_-=v_1g_-/(4\delta^2)$ by \cref{lem:factor}(ii),
\[
D_{Y,z}\ge\frac{v_1g_-}{4\delta^2}\sum_\zeta\gbar(\zeta)\big(\sqrt{r(\zeta+\delta)}-\sqrt{r(\zeta)}\big)^2 .
\]
Since $\sqrt w=\sqrt{\gbar}\sqrt r$,
\[
\sqrt{w(\zeta+\delta)}-\sqrt{w(\zeta)}=\sqrt{\gbar(\zeta)}\big(\sqrt{r(\zeta+\delta)}-\sqrt{r(\zeta)}\big)+\sqrt{w(\zeta+\delta)}\Big(1-\sqrt{\gbar(\zeta)/\gbar(\zeta+\delta)}\Big),
\]
and $|1-\sqrt x|\le|1-x|$ for $x\ge0$. By \cref{lem:factor}(ii), $|1-\gbar(\zeta)/\gbar(\zeta+\delta)|\le C\delta(1+|\zeta+\delta|)$. Squaring, summing over $\zeta\in\Y$ and shifting the index in the last sum,
\begin{equation}\label{eq:sqrtw}
\sum_\zeta\big(\sqrt{w(\zeta+\delta)}-\sqrt{w(\zeta)}\big)^2\le\frac{8\delta^2}{v_1g_-}D_{Y,z}+C\delta^2\,\E_w(1+|\zeta|)^2\le C\delta^2A_z,\qquad A_z:=1+D_{Y,z}+\E_w\zeta^2 .
\end{equation}

\emph{Step 2: a bound for the maximum.} Let $\vartheta:=\sqrt{w/\delta}$, so that $\sum_\zeta\delta\vartheta^2=1$ and $\sum_\zeta(\vartheta(\zeta+\delta)-\vartheta(\zeta))^2\le C\delta A_z$ by \eqref{eq:sqrtw}. Let $\zeta_0$ be a point of $\Y$ at which $\vartheta$ is smallest. Since $\Y$ has $\PY/\delta$ points, $\vartheta(\zeta_0)^2\le1/\PY\le1$. For $\zeta\in\Y$, summing $\vartheta(x+\delta)^2-\vartheta(x)^2=(\vartheta(x+\delta)-\vartheta(x))(\vartheta(x+\delta)+\vartheta(x))$ along the arc from $\zeta_0$ to $\zeta$ and using the Cauchy--Schwarz inequality,
\[
\vartheta(\zeta)^2\le1+\Big(\sum_x\big(\vartheta(x+\delta)-\vartheta(x)\big)^2\Big)^{1/2}\Big(\sum_x\big(\vartheta(x+\delta)+\vartheta(x)\big)^2\Big)^{1/2}\le1+\big(C\delta A_z\big)^{1/2}\big(4/\delta\big)^{1/2},
\]
where the sums are over $x\in\Y$. Hence $\max_\zeta w(\zeta)/\delta\le C\sqrt{A_z}$, because $A_z\ge1$.

\emph{Step 3: the entropy.} By \cref{lem:factor}(iii), $-\log\gbar(\zeta)\le-\log\delta+C(1+\zeta^2)$. Hence
\[
\KL(\gamma_z|\gbar)=\sum_\zeta w\log\frac w\delta+\log\delta-\sum_\zeta w\log\gbar\le\log\max_\zeta\frac{w(\zeta)}\delta+C\big(1+\E_w\zeta^2\big)\le\tfrac12\log A_z+C\big(1+\E_{\gamma_z}\zeta^2\big).
\]
Now $\cH=\sum_zq(z)\KL(\gamma_z|\gbar)$ and $\sum_zq(z)A_z=1+D_Y+\E\zeta_t^2$, where $\E\zeta_t^2\le C$ by \cref{lem:wellposed}(ii) and \cref{lem:factor}(v). By Jensen's inequality for the concave function $\log$,
\[
\cH\le\tfrac12\log\Big(\sum_zq(z)A_z\Big)+C\big(1+\E\zeta_t^2\big)\le\tfrac12\log\big(1+D_Y\big)+C_0 .\qedhere
\]
\end{proof}

\subsection{Strong convergence and passage to the limit}\label{app:limit}

\begin{proof}[Proof of \cref{lem:strong}]
Throughout, $n$ runs along the subsequence. Since $\bX$ has continuous paths, $\bX^n_t\to\bX_t$ in law for every $t\in[0,T]$ \cite[\S\S12--13]{Bil99}.

(i) Let $F$ be bounded and Lipschitz on $\R$. By \cref{lem:lift}(c) applied to $F\1_{[-P/2,P/2)}$, and since $F$ is bounded,
\[
\Big|\E F(\bar Z^n_t)-\sum_{z\in\T}F(z)q^n_t(z)\Big|\le C\|F\|_\infty h^2 .
\]
By \cref{lem:wellposed}(i), $q^n_t$ is the law of the linear chain, and by \cref{prop:dupire}(i), $\sum_zF(z)q^n_t(z)\to\E F(\tilde Z_t)$. Also $\E F(\bar Z^n_t)\to\E F(Z_t)$. Hence $\Law(Z_t)=\tilde q_t$ for every $t\in[0,T]$, and for $t>0$ this law has the continuous, strictly positive density $\tilde q(t,\cdot)$ (\cref{prop:dupire}).

(ii) For $t\in(0,T]$ let $\mathsf m_t$ be the finite Borel measure $\mathsf m_t(A):=\E[\1_A(Z_t)g(\zeta_t)]$ on $\R$. By (i), $g_-\tilde q_t\le\mathsf m_t\le g_+\tilde q_t$. Define
\[
\eta(t,z):=\limsup_{k\to\infty}\frac{\mathsf m_t\big((z-\frac1k,z+\frac1k)\big)}{\tilde q_t\big((z-\frac1k,z+\frac1k)\big)}\in[g_-,g_+],\qquad(t,z)\in(0,T]\times\R,
\]
where the denominators are positive because $\tilde q(t,\cdot)>0$. For fixed $k$, the map $(t,z,\omega)\mapsto\1\{|Z_t(\omega)-z|<\frac1k\}\,g(\zeta_t(\omega))$ is jointly measurable, because the paths of $\bX$ are continuous; so $(t,z)\mapsto\mathsf m_t((z-\frac1k,z+\frac1k))$ is Borel by Fubini's theorem, and likewise $(t,z)\mapsto\tilde q_t((z-\frac1k,z+\frac1k))$. Hence $\eta$ is Borel. Fix $t$, and let $\mathsf w_t$ be the Lebesgue density of $\mathsf m_t$. By Lebesgue's differentiation theorem, $\frac k2\mathsf m_t((z-\frac1k,z+\frac1k))\to\mathsf w_t(z)$ for a.e.\ $z$, and $\frac k2\tilde q_t((z-\frac1k,z+\frac1k))\to\tilde q(t,z)>0$ for every $z$, by continuity. So $\eta(t,\cdot)=\mathsf w_t/\tilde q(t,\cdot)$ a.e., that is, $\eta(t,\cdot)$ is a density of $\mathsf m_t$ with respect to $\tilde q_t$:
\[
\E[\1_A(Z_t)g(\zeta_t)]=\mathsf m_t(A)=\int_A\eta(t,z)\,\tilde q(t,z)\dd z=\E[\1_A(Z_t)\eta(t,Z_t)]\qquad\text{for all Borel }A .
\]
As $\eta(t,\cdot)$ is Borel, this is the definition of $\E[g(\zeta_t)\mid Z_t]=\eta(t,Z_t)$ a.s.

(iii) It suffices to take $\cD=[t_0,T]\times[-R,R]$ with $0<t_0<T$ and $R>0$.

\emph{Weak convergence at fixed times.} Fix $t\in[t_0,T]$ and $\varphi\in C_c(\R)$. On the torus, $\sum_\zeta g_n(\zeta)p^n_t(z,\zeta)=\eta^n(t,z)q^n_t(z)$ by the definition of $\eta^n$. By \cref{lem:lift}(c) applied to $F(\bar z,\zeta)=\varphi(\bar z)g_n(\zeta)$, and by \cref{lem:lift}(e), which allows us to replace $g_n(\zeta^n_t)$ by $g(\bar\zeta^n_t)$ off an event of probability at most $C\delta$,
\[
\Big|\E\big[\varphi(\bar Z^n_t)g(\bar\zeta^n_t)\big]-\sum_z\varphi(z)\eta^n(t,z)q^n_t(z)\Big|\le Cg_+\|\varphi\|_\infty(h^2+\delta) .
\]
Moreover $\sum_z\varphi(z)\eta^nq^n=\int\varphi_h\,\bar\eta^n\bar\varrho^n\dd z$, where $\varphi_h$ is the piecewise constant interpolation of $\varphi$ at lattice points on the fundamental period, extended by zero elsewhere; and $|\int(\varphi_h-\varphi)\bar\eta^n\bar\varrho^n\dd z|\le g_+\omega_\varphi(h)$ for $n$ large, where $\omega_\varphi$ is the modulus of continuity of $\varphi$, because $\bar\varrho^n_t$ has integral $1$ over one period. Since $\bX^n_t\to\bX_t$ in law and $(z,\zeta)\mapsto\varphi(z)g(\zeta)$ is bounded and continuous, $\E[\varphi(\bar Z^n_t)g(\bar\zeta^n_t)]\to\E[\varphi(Z_t)g(\zeta_t)]=\int\varphi\,\eta(t,\cdot)\,\tilde q(t,\cdot)\dd z$, by (ii). Hence
\[
\int\varphi(z)\,\bar\eta^n(t,z)\,\bar\varrho^n(t,z)\dd z\to\int\varphi(z)\,\eta(t,z)\,\tilde q(t,z)\dd z .
\]
By \cref{cor:density} and \cref{prop:dupire}(ii), $\bar\varrho^n(t,\cdot)\to\tilde q(t,\cdot)$ uniformly on compacts, and $|\bar\eta^n|\le g_+$; so the same convergence holds with $\bar\varrho^n(t,\cdot)$ replaced by $\tilde q(t,\cdot)$ on the left. Finally, $\tilde q(t,\cdot)$ is continuous and strictly positive, so $\varphi/\tilde q(t,\cdot)\in C_c(\R)$ whenever $\varphi\in C_c(\R)$. Applying the convergence to this function gives
\begin{equation}\label{eq:weak-eta}
\int\varphi(z)\,\bar\eta^n(t,z)\dd z\to\int\varphi(z)\,\eta(t,z)\dd z\qquad\text{for every }\varphi\in C_c(\R)\text{ and }t\in[t_0,T].
\end{equation}

\emph{Strong convergence.} Let $\phi_1\in C^\infty_c([-1,1])$ with $\phi_1\ge0$ and $\int\phi_1=1$, put $\phi_\epsilon(y):=\epsilon^{-1}\phi_1(y/\epsilon)$ for $\epsilon\in(0,1]$, and write $v*\phi_\epsilon(t,z):=\int v(t,z-y)\phi_\epsilon(y)\dd y$ for the convolution in the spot variable. Then
\[
\|\bar\eta^n-\eta\|_{L^1(\cD)}\le\|\bar\eta^n-\bar\eta^n*\phi_\epsilon\|_{L^1(\cD)}+\|(\bar\eta^n-\eta)*\phi_\epsilon\|_{L^1(\cD)}+\|\eta*\phi_\epsilon-\eta\|_{L^1(\cD)} .
\]
By Fubini and \eqref{eq:space-translation}, the first term is at most $\int\phi_\epsilon(y)\,\|\bar\eta^n(\cdot,\cdot-y)-\bar\eta^n\|_{L^1(\cD)}\dd y\le C(t_0,R)\epsilon$ for $n$ large. For fixed $\epsilon$, the integrand of the second term tends to $0$ at every $(t,z)\in\cD$, by \eqref{eq:weak-eta} with $\varphi=\phi_\epsilon(z-\cdot)$, and it is bounded by $2g_+$; so the second term tends to $0$ as $n\to\infty$, by dominated convergence. Hence
\[
\limsup_{n\to\infty}\|\bar\eta^n-\eta\|_{L^1(\cD)}\le C(t_0,R)\epsilon+\|\eta*\phi_\epsilon-\eta\|_{L^1(\cD)} .
\]
As $\epsilon\to0$, $\eta(t,\cdot)*\phi_\epsilon\to\eta(t,\cdot)$ in $L^1(-R,R)$ for every $t$, because $\eta(t,\cdot)$ is bounded and measurable, and these $L^1$ norms are at most $4Rg_+$; so the last term tends to $0$, by dominated convergence in $t$.

(iv) Let $\cD=[t_0,T]\times[-R,R]$. By \cref{lem:compact}(a), the difference quotients $\partial^+_h\bar\eta^n$ are bounded in $L^2(\cD)$. For $\phi\in C^\infty_c$ with support in the interior of $\cD$ and $n$ large, a change of variables and (iii) give
\[
\iint\partial^+_h\bar\eta^n\,\phi\dd z\dd t=-\iint\bar\eta^n(t,z)\,\frac{\phi(t,z)-\phi(t,z-h)}h\dd z\dd t\longrightarrow-\iint\eta\,\partial_z\phi\dd z\dd t .
\]
So every weak limit point of $(\partial^+_h\bar\eta^n)$ in $L^2(\cD)$ is the distributional derivative $\partial_z\eta$. Hence $\partial_z\eta\in L^2(\cD)$, and $\partial^+_h\bar\eta^n\to\partial_z\eta$ weakly in $L^2(\cD)$ along the subsequence.

Taking $t_0=1/j$ and $R=j$, $j\in\N$, there is a null set of times outside of which $\eta(t,\cdot)\in H^1_{loc}(\R)$, so that $\eta(t,\cdot)$ coincides a.e.\ with a continuous function $\eta_c(t,\cdot)$. For such $t$, the measure $\mathsf m_t$ of (ii) has the density $\eta_c(t,\cdot)\,\tilde q(t,\cdot)$, and the ratios in the definition of $\eta(t,z)$ are averages of $\eta_c(t,\cdot)$ over $(z-\frac1k,z+\frac1k)$ with the continuous positive weight $\tilde q(t,\cdot)$. They converge to $\eta_c(t,z)$ for every $z$, so $\eta(t,\cdot)=\eta_c(t,\cdot)$ everywhere.
\end{proof}

\begin{proof}[Proof of \cref{prop:limit}]
\emph{Step 1: the limit objects.} Given any subsequence, \cref{lem:tight} provides a further subsequence (not relabelled) along which $\bX^n=(\bar Z^n,\bar\zeta^n)\to\bX=(Z,\zeta)$ in law in $D([0,T];\R^2)$, and $\bX$ has continuous paths. \Cref{lem:strong} applies to this limit. So $\Law(Z_t)=\tilde q_t$ for every $t\in[0,T]$, with density $\tilde q(t,\cdot)$ for $t>0$; there is a Borel function $\eta:(0,T]\times\R\to[g_-,g_+]$ with $\eta(t,Z_t)=\E[g(\zeta_t)\mid Z_t]$ a.s.\ for every $t\in(0,T]$, and $\eta(t,\cdot)$ is continuous for a.e.\ $t$; and, along the subsequence, $\bar\eta^n\to\eta$ in $L^1_{loc}((0,T]\times\R)$. Moreover $\hat\varrho^n\to\tilde q$ locally uniformly on $(0,T]\times\R$, by \cref{prop:dupire}(ii).

The space $D([0,T];\R^2)$ with the Skorokhod topology is Polish, so by Skorokhod's representation \cite[\S6]{Bil99} we may realise all $\bX^n$ and $\bX$ on one probability space with $\bX^n\to\bX$ a.s. This is legitimate because $p^n$, $\eta^n$ and $\varrho^n$ are deterministic functions of $(t,z)$, determined by the laws and not by the realisations; every property of $\bX^n$ used below (the martingale identity \eqref{eq:chain-mart} and \cref{lem:lift}) is a property of its law, and so holds for the copies. Since $\bX$ is continuous, the convergence is uniform on $[0,T]$ \cite[\S12]{Bil99}. On this space (enlarged if necessary) let $U\sim\mathrm{Unif}[0,1)$ be independent of everything, and put $\hat Z^n:=\bar Z^n+hU$. Then:
\begin{enumerate}[label=(\alph*)]
\item $0\le\hat Z^n-\bar Z^n<h$, so $\hat Z^n\to Z$ uniformly on $[0,T]$, a.s.;
\item $\bar\eta^n(t,\hat Z^n_t)=\eta^n(t,\bar Z^n_t\bmod P)$, by the definition of $\bar\eta^n$;
\item on the entire lift $\R$, $\hat Z^n_t$ has a density bounded by the periodic $\bar\varrho^n_t$: $\P(\hat Z^n_t\in A)=\sum_{\bar z}\P(\bar Z^n_t=\bar z)\,|A\cap[\bar z,\bar z+h)|/h$, and $\P(\bar Z^n_t=\bar z)\le q^n_t(\bar z\bmod P)=h\varrho^n_t(\bar z\bmod P)$ by \cref{lem:lift}(d).
\end{enumerate}

\emph{Step 2: the martingale problem.} Let $\phi\in C^3_c(\R^2)$, $0\le t_1\le\dots\le t_m\le t'<t\le T$, $\varphi_i\in C_b(\R^2)$, and put $\Pi:=\prod_i\varphi_i(\bX_{t_i})$ and $\Pi^n:=\prod_i\varphi_i(\bX^n_{t_i})$. For the lifted chain, whose rates are bounded for fixed $n$,
\begin{equation}\label{eq:chain-mart}
\E\Big[\Big(\phi(\bX^n_t)-\phi(\bX^n_{t'})-\int_{t'}^t\LL^n_r[p^n_r]\phi(\bX^n_r)\dd r\Big)\Pi^n\Big]=0 .
\end{equation}
By \eqref{eq:consist-hyp}, $\LL^n_r[p^n_r]\phi(\bX^n_r)=\cA^{\eta^n(r,\bar Z^n_r\bmod P)}_r\phi(\bX^n_r)+o(1)$ uniformly. Expand \eqref{eq:A-eta} as
\[
\cA^\eta_r\phi(\mathbf x)=\sum_{i=0}^2F_i(\eta)\,\Xi_{i,r}(\mathbf x),\qquad F_0\equiv1,\ F_1(\eta)=\eta^{-1},\ F_2(\eta)=\eta^{-1/2},
\]
with $\Xi_{0,r}=a\phi_z+\frac12\aY\phi_{\zeta\zeta}+\bY\phi_\zeta$, $\Xi_{1,r}=\frac12g(\phi_{zz}-c\phi_z)$ and $\Xi_{2,r}=\rho\,g\,\phi_{z\zeta}$. The $F_i$ are Lipschitz on $[g_-,g_+]$, and the $\Xi_{i,r}(\mathbf x)$ are bounded, measurable in $r$, continuous in $\mathbf x$ and supported in $\supp\phi\subset[-R,R]^2$.

The terms $\phi(\bX^n_t)\Pi^n$ and $\phi(\bX^n_{t'})\Pi^n$ converge by a.s.\ convergence and boundedness. For the integral, fix $t_0\in(0,T)$. On $[t',t'\vee t_0]$ the integrand is bounded by $C_\phi\|\Pi\|_\infty$ for $n$ large, by \eqref{eq:consist-hyp}, so this part contributes at most $C(t_0-t')^+$. On $[t'\vee t_0,t]$ it suffices to show, for each $i$ and in $L^1(\dd r)$ on $[t_0,T]$,
\begin{equation}\label{eq:key-limit}
\E\big[F_i(\bar\eta^n(r,\hat Z^n_r))\,\Xi_{i,r}(\bX^n_r)\,\Pi^n\big]\to\E\big[F_i(\eta(r,Z_r))\,\Xi_{i,r}(\bX_r)\,\Pi\big],
\end{equation}
where we used (b) to write $\eta^n(r,\bar Z^n_r\bmod P)=\bar\eta^n(r,\hat Z^n_r)$. We prove \eqref{eq:key-limit} in two sub-steps.
\begin{enumerate}[label=(2\alph*)]
\item \emph{Replace $\bar\eta^n$ by $\eta$.} The factor $\Xi_{i,r}(\bX^n_r)$ vanishes unless $|\bar Z^n_r|\le R$, and then $|\hat Z^n_r|\le R+1$. By (c) and \cref{cor:density},
\begin{align*}
\E\big|F_i(\bar\eta^n(r,\hat Z^n_r))-F_i(\eta(r,\hat Z^n_r))\big|\1\{|\hat Z^n_r|\le R+1\}&\le\Lip(F_i)\int_{-R-1}^{R+1}\bar\varrho^n_r|\bar\eta^n(r,z)-\eta(r,z)|\dd z\\
&\le C(t_0)\int_{-R-1}^{R+1}|\bar\eta^n-\eta|(r,z)\dd z,
\end{align*}
which tends to $0$ in $L^1([t_0,T],\dd r)$ by \cref{lem:strong}(iii).
\item \emph{Pass to the limit.} For a.e.\ $r$ the functions $\eta(r,\cdot)$ and $\Xi_{i,r}$ are continuous, by \cref{lem:strong}(iv). For such $r$, (a) and the a.s.\ convergence $\bX^n\to\bX$ give
\[
F_i(\eta(r,\hat Z^n_r))\,\Xi_{i,r}(\bX^n_r)\,\Pi^n\longrightarrow F_i(\eta(r,Z_r))\,\Xi_{i,r}(\bX_r)\,\Pi\qquad\text{a.s.}
\]
These variables are bounded, uniformly in $n$ and $r$, so the expectations converge for a.e.\ $r$, and in $L^1(\dd r)$ by dominated convergence.
\end{enumerate}
Letting $n\to\infty$ and then $t_0\to0$ in \eqref{eq:chain-mart}, we obtain
\[
\E\Big[\Big(\phi(\bX_t)-\phi(\bX_{t'})-\int_{t'}^t\cA^{\eta(r,Z_r)}_r\phi(\bX_r)\dd r\Big)\Pi\Big]=0 .
\]
The initial law of $\bX$ is $\Law(\Lambda_0X_0,\Psi(Y_0))$, since the spot rounding error is at most $h/2$ and the factor rounding error is at most $\delta/2$. The identity holds for all $\Pi=\prod_i\varphi_i(\bX_{t_i})$ with $t_i\le t'$. By the monotone class theorem \cite[Thm.~I.21]{DM78}, \cite[App.~4]{EK86}, it then holds for every bounded $\Pi$ that is measurable with respect to $\mathcal F^\bX_{t'}:=\sigma(\bX_r:r\le t')$. Applying it at $t'+1/k$ and letting $k\to\infty$, with the continuity of the paths and bounded convergence, extends it to the usual augmentation of this filtration. So $\bX$ solves the martingale problem for $(\cA^{\eta(t,z)}_t)_{t\le T}$ with this initial law, for test functions in $C^3_c(\R^2)$.

\emph{Step 3: weak solution.} \emph{Semimartingale decomposition.} Let
\[
\mathbf b(r,z,\zeta):=\Big(a-\frac{gc}{2\eta(r,z)},\ \bY(\zeta)\Big),\qquad\Sigma=\begin{pmatrix}\sqrt{g/\eta}&0\\ \rho\sY&\sqrt{1-\rho^2}\,\sY\end{pmatrix},
\]
\[
\Sigma\Sigma^\top=\begin{pmatrix}g/\eta&\rho g/\sqrt\eta\\ \rho g/\sqrt\eta&\aY\end{pmatrix},
\]
so that $\cA^{\eta}_r\phi=\mathbf b\cdot\nabla\phi+\frac12\mathrm{tr}(\Sigma\Sigma^\top\nabla^2\phi)$. The functions $x_i$ and $x_ix_j$ are not compactly supported, so we localise. For $R\in\N$ let $\tau_R:=\inf\{t:|\bX_t|\ge R\}\wedge T$ and choose $\chi_R\in C^\infty_c(\R^2)$ with $\chi_R\equiv1$ on the ball $B_{R+1}$. Step 2 applies to $\chi_Rx_i$ and $\chi_Rx_ix_j$, which coincide with $x_i$ and $x_ix_j$ on $B_R$, and optional stopping at $\tau_R$ shows that
\[
M^i_t:=\bX^i_t-\bX^i_0-\int_0^t\mathbf b_i(r,\bX_r)\dd r,\qquad N^{ij}_t:=\bX^i_t\bX^j_t-\bX^i_0\bX^j_0-\int_0^t\big(\bX^i\mathbf b_j+\bX^j\mathbf b_i+(\Sigma\Sigma^\top)_{ij}\big)(r,\bX_r)\dd r
\]
are martingales when stopped at $\tau_R$. The paths are bounded, so $\tau_R=T$ for $R$ large, and $M^i$, $N^{ij}$ are continuous local martingales. Comparing $N^{ij}$ with It\^o's product rule for $\bX^i\bX^j$ shows that $\langle M^i,M^j\rangle_t-\int_0^t(\Sigma\Sigma^\top)_{ij}(r,\bX_r)\dd r$ is a continuous local martingale of finite variation starting at $0$, hence identically zero; compare \cite[Prop.~5.4.6]{KS91}.

\emph{Brownian motions.} $\Sigma$ is invertible, with $\det\Sigma=\sqrt{1-\rho^2}\sqrt{g/\eta}\,\sY>0$ and $\Sigma^{-1}$ globally bounded by the uniform upper and lower bounds on the volatilities and $|\rho|<1$. Thus $\tilde W_t:=\int_0^t\Sigma^{-1}(r,\bX_r)\dd M_r$ is a continuous local martingale with $\langle\tilde W^i,\tilde W^j\rangle_t=\delta_{ij}t$, hence a planar Brownian motion by L\'evy's characterisation \cite[\S3.3]{KS91}, and $\dd M=\Sigma\dd\tilde W$. Put $W:=\tilde W^1$ and $B:=\rho\tilde W^1+\sqrt{1-\rho^2}\tilde W^2$. These are Brownian motions with $\langle W,B\rangle_t=\rho t$, and
\[
\dd Z_t=\sqrt{g(\zeta_t)/\eta(t,Z_t)}\dd W_t+\Big(a-\frac{g(\zeta_t)c}{2\eta(t,Z_t)}\Big)\dd t,\qquad\dd\zeta_t=\bY(\zeta_t)\dd t+\sY(\zeta_t)\dd B_t .
\]
So $(Z,\zeta)$ solves the transformed system of \cref{lem:change} with $\hat\eta:=\eta$, because $\eta(t,Z_t)=\E[g(\zeta_t)|Z_t]$ a.s.\ for every $t\in(0,T]$ by Step 1. This proves the assertions about $\bX$ and $\eta$.

\emph{Step 4: the conclusions of \cref{thm:log}.} \emph{Back to the original variables.} By \cref{lem:change}, $X_t=\Lambda_t^{-1}(Z_t)$, $Y_t=\Psi^{-1}(\zeta_t)$ solve the system of \cref{thm:log}, with leverage denominator $\eta(t,x):=\hat\eta(t,\Lambda_tx)$. The initial law is the given one.

\emph{Convergence.} The function $(t,z)\mapsto\Lambda_t^{-1}(z)$ is continuous, hence uniformly continuous on compacts, and so is $\Psi^{-1}$. So the map which sends a path $(z_t,\zeta_t)_{t\le T}$ to $(\Lambda_t^{-1}(z_t),\Psi^{-1}(\zeta_t))_{t\le T}$ is continuous on $D([0,T];\R^2)$, and it maps $\bX^n$ to $(X^n,Y^n)$ and $\bX$ to $(X,Y)$. Hence the laws of $(X^n,Y^n)$ are tight, by \cref{lem:tight}, and $(X^n,Y^n)\to(X,Y)$ in law along the subsequence. With the change of variables $z=\Lambda_tx$, $\dd z=\dd x/\sigma(t,x)$, and $|\Lambda_tx|\le|x|/\sigma_-$, for $0<t_0<T$ and $R>0$,
\[
\int_{t_0}^T\!\!\int_{-R}^R\big|\bar\eta^n(t,\Lambda_tx)-\hat\eta(t,\Lambda_tx)\big|\dd x\dd t\le\sigma_+\int_{t_0}^T\!\!\int_{-R/\sigma_-}^{R/\sigma_-}\big|\bar\eta^n-\hat\eta\big|(t,z)\dd z\dd t\to0 .
\]

\emph{Calibration.} By \ref{L1}, the coefficients of \eqref{eq:LV} are Lipschitz in $x$, uniformly in $t$, so pathwise uniqueness and hence uniqueness in law hold for \eqref{eq:LV}, as for $\tilde Z$ in \cref{sec:densities}. The process $\bar X_t:=\Lambda_t^{-1}(\tilde Z_t)$ solves \eqref{eq:LV}, by the computation in the proof of \cref{lem:change} with $s\equiv1$, and $\bar X_0\sim X_0$. By Step 1, $\Law(Z_t)=\Law(\tilde Z_t)$, hence $\Law(X_t)=\Law(\bar X_t)$ for every $t\in[0,T]$.

\emph{Density.} For $t>0$, $\Law(X_t)$ has the density $x\mapsto\tilde q(t,\Lambda_tx)/\sigma(t,x)$, which is continuous and strictly positive by \cref{prop:dupire}(ii),(iii).
\end{proof}

\begin{proof}[Proof of \cref{lem:consist}]
For the base chain,
\[
\LL^n\phi(z,\zeta)=\sum_{k,\iota}\big(s\alpha^\iota_k+\beta^\iota\1_{k=1}\big)\big[\phi(z+\iota kh,\zeta)-\phi(z,\zeta)\big]+\sum_{l,\iota}u^\iota_l\big[\phi(z,\zeta+\iota l\delta)-\phi(z,\zeta)\big].
\]
If $|z|>P/4$ or $|\zeta|>\PY/4$, all values of $\phi$ that occur vanish and both sides of the claim are $0$. Otherwise $c_n=c$ and $a_n=a$ at $z$, and $g_n=g$ at $\zeta$, so that $s=g(\zeta)/\eta$, and:
\begin{itemize}
\item \emph{Spot part.} By Taylor's formula, $\phi(z+\iota kh)-\phi(z)=\iota kh\phi_z+\frac12k^2h^2\phi_{zz}+E_3$ with $|E_3|\le\frac16k^3h^3\|\phi\|_{C^3}$. By \eqref{eq:spot-moments},
\[
\sum_{k,\iota}s\alpha^\iota_k\big(\iota kh\phi_z+\tfrac12k^2h^2\phi_{zz}\big)=-\tfrac12sc\,\phi_z+\tfrac12s\,\phi_{zz},
\] and, by \eqref{eq:alpha-ref}, $\sum_{k,\iota}s\alpha^\iota_kk^3h^3\le2GK_1h$. For the drift part, $\sum_\iota\beta^\iota(\phi(z+\iota h)-\phi(z))=a\phi_z+E_4$ with $|E_4|\le\frac12h|a|\|\phi_{zz}\|_\infty$, by \eqref{eq:spot-moments} and $|\beta^+|+|\beta^-|=|a|/h$ \eqref{eq:beta-bounds}, and $|a|\le C(1+R_\phi)$ on $\supp\phi+[-K_1h,K_1h]$, where $\supp\phi\subset[-R_\phi,R_\phi]^2$. So the spot part equals $\frac12s\phi_{zz}+(a-\frac12sc)\phi_z+O(h)$.
\item \emph{Factor part.} For $(z,\zeta)$ within distance $L_1\delta$ of $\supp\phi$, Taylor's formula gives $b^{Y,n}\phi_\zeta+\frac12a^{Y,n}\phi_{\zeta\zeta}+O(\delta)$; otherwise both this part and the factor terms of $\cA^\eta_t\phi$ vanish. Hence the factor part equals $\bY\phi_\zeta+\frac12\aY\phi_{\zeta\zeta}+O(\delta+\epsilon^Y_n)$.
\end{itemize}
Adding the two parts gives $\cA^\eta_t\phi+O(h+\delta+\epsilon^Y_n)$ for $\rho=0$, and $\delta=c_\delta h$. The convergence $\epsilon^Y_n\to0$ is \cref{lem:factor}(iv). The joint moves for $\rho\ne0$ are treated in \cref{lem:consist-corr}.
\end{proof}

\subsection{Monotone stencils}
\begin{proof}[Proof of \cref{lem:designs}]
Let $0<|\rho|<1$. Fix $\pi_\circ\in(\rho^2,1)$, $w_\circ,\varkappa_0\in(0,\frac12)$ and integers $L_1>L_0\ge3\sqrt G/\varkappa_0$; they will be chosen below. Put
\[
\cL:=\{1\}\cup([L_0,L_1]\cap\N),\qquad v_1:=w_\circ,\qquad v_l:=\frac{1-w_\circ}{l\,S_\cL}\ (l\ge L_0),\qquad S_\cL:=\sum_{l=L_0}^{L_1}\frac1l,
\]
\[
c_\delta:=\frac{\varkappa_0\pi_\circ(1-w_\circ)\sqrt{g_-}}{|\rho|},\qquad\hat\varkappa(\eta):=\frac{|\rho|c_\delta}{\pi_\circ(1-w_\circ)\sqrt\eta}=\varkappa_0\sqrt{g_-/\eta}\in\big[\varkappa_0/\sqrt G,\varkappa_0\big].
\]
Let $K_0:=\lfloor\varkappa_0L_0/\sqrt G\rfloor\ge3$ and $K_1:=\lceil\varkappa_0L_1\rceil$, and put
\[
\cK:=\{1\}\cup([K_0,K_1]\cap\N),\qquad w_1:=w_\circ,\qquad w_k:=\frac{1-w_\circ}{k\,S_\cK}\ (k\ge K_0),\qquad S_\cK:=\sum_{k=K_0}^{K_1}\frac1k .
\]
With $\tri(x):=(1-|x|)^+$, set for $l\ge L_0$ and $k\ge K_0$
\[
\fj_{lk}(\eta):=h\delta\,\pi_\circ\,\bar u_l\,\tri\big(\hat\varkappa(\eta)l-k\big),
\]
and $\fj_{lk}:=0$ if $l=1$ or $k=1$. Since $h\delta\bar u_l=v_l/(2l^2c_\delta)$, $\fj_{lk}$ does not depend on $n$, and it is Lipschitz in $\eta$ because $\tri$ and $\hat\varkappa$ are.

\emph{Interpolation identities.} For $x\in[K_0,K_1]$, $\sum_{k=K_0}^{K_1}\tri(x-k)=1$ and $\sum_{k=K_0}^{K_1}k\,\tri(x-k)=x$: the functions $\tri(\cdot-k)$ are the hat functions of piecewise linear interpolation at the integers, which reproduces constants and the identity. For $l\in[L_0,L_1]$ we have $\hat\varkappa l\in[\varkappa_0L_0/\sqrt G,\varkappa_0L_1]\subset[K_0,K_1]$.

\emph{(D3).} Using the two identities, $\sum_{l\ge L_0}v_l=1-w_\circ$ and $\bar u_ll^2=v_l/(2\delta^2)$,
\[
\sum_{l,k}\cJ_{lk}\,kl=\pi_\circ\sum_{l\ge L_0}\bar u_l\,l\sum_kk\,\tri(\hat\varkappa l-k)=\pi_\circ\hat\varkappa\sum_{l\ge L_0}\bar u_ll^2=\frac{\pi_\circ\hat\varkappa(1-w_\circ)}{2\delta^2}=\frac{|\rho|c_\delta}{2\delta^2\sqrt\eta}=\frac{|\rho|}{2h\delta\sqrt\eta}.
\]

\emph{(D2).} For $l\ge L_0$, $\sum_k\cJ_{lk}g_n=\pi_\circ\bar u_lg_n\le\pi_\circ(1-Cl\delta^{1/2})^{-1}u^\pm_l$ by \cref{lem:factor}(ii); for $l=1$ the sum is $0$. So (D2) holds with $\bpi:=\frac12(1+\pi_\circ)$ for $n$ large.

\emph{(D1).} For $k=1$ and for $k\notin[K_0,K_1]$, $\omega^\iota_k=0$. For $k\ge K_0$, $\alpha^\iota_k=(1-w_\circ)/(2k^3h^2S_\cK)$ and $\sum_l\cJ_{lk}=\pi_\circ\frac{1-w_\circ}{2\delta^2S_\cL}\sum_l\frac{\tri(\hat\varkappa l-k)}{l^3}$, so
\[
\omega^\iota_k=\pi_\circ\frac{\eta h^2}{\delta^2}\,\frac{S_\cK}{S_\cL}\,k^3\sum_l\frac{\tri(\hat\varkappa l-k)}{l^3}
=\frac{\rho^2}{\pi_\circ(1-w_\circ)^2}\frac{S_\cK}{S_\cL}\,k^3\sum_l\frac{\tri(\hat\varkappa l-k)}{\hat\varkappa^2l^3},
\]
where we used $\eta h^2/\delta^2=\eta/c_\delta^2=\rho^2/(\pi_\circ^2(1-w_\circ)^2\hat\varkappa^2)$, which is the definition of $\hat\varkappa$. On the support of $\tri(\hat\varkappa l-k)$ we have $\hat\varkappa l>k-1$, so $k/(\hat\varkappa l)<k/(k-1)\le K_0/(K_0-1)$ and $k^3/(\hat\varkappa^2l^3)\le\hat\varkappa(K_0/(K_0-1))^3$. For a function $F$ of bounded variation and a step $\hat\varkappa>0$, $|\hat\varkappa\sum_{l\in\Z}F(\hat\varkappa l)-\int F|\le\hat\varkappa\,\mathrm{TV}(F)$, because on each interval $[\hat\varkappa l,\hat\varkappa(l+1))$ the integrand differs from $F(\hat\varkappa l)$ by at most the variation of $F$ there. With $F=\tri(\cdot-k)$, $\int F=1$ and $\mathrm{TV}(F)=2$, this gives $\hat\varkappa\sum_l\tri(\hat\varkappa l-k)\le1+2\varkappa_0$. Hence
\[
\omega^\iota_k\le\frac{\rho^2}{\pi_\circ}\,\Omega,\qquad\Omega:=\frac{S_\cK}{S_\cL}\,\frac{1+2\varkappa_0}{(1-w_\circ)^2}\Big(\frac{K_0}{K_0-1}\Big)^3 .
\]
\emph{Choice of parameters.} Comparing the sums with integrals,
\[
S_\cK\le\log\frac{K_1}{K_0-1}\le\log\frac{\varkappa_0L_1+1}{\varkappa_0L_0/\sqrt G-2},\qquad S_\cL\ge\log\frac{L_1+1}{L_0}.
\]
So $S_\cK/S_\cL\le1+\big(\log\sqrt G+o(1)\big)/\log(L_1/L_0)$ as $L_0\to\infty$, and $\limsup\Omega\le(1+2\varkappa_0)/(1-w_\circ)^2$ as $L_0\to\infty$ and $L_1/L_0\to\infty$. Since $\pi_\circ/\rho^2>1$, first choose $\varkappa_0,w_\circ$ so small that $(1+2\varkappa_0)/(1-w_\circ)^2<\pi_\circ/\rho^2$, and then $L_0$ and $L_1/L_0$ so large that $\bomega:=\rho^2\Omega/\pi_\circ<1$.
\end{proof}

\section{Further numerical results}\label{app:numerics}

This appendix contains the figures for the tests of \cref{sec:numerics} which are not shown there: the calibrated leverage functions of the four examples (\cref{fig:leverage,fig:leverage2,fig:leverage3,fig:leverage4}), the errors against the mesh width for Examples 2 to 4 (\cref{fig:conv-app}), the errors of the implied volatilities for $h=0.05$ (\cref{fig:iv-app}), and the implied volatilities of Examples 2 and 4 (\cref{fig:fit-app}).

\begin{figure}[htp]
\centering
\includegraphics[width=\textwidth]{figs/fig_leverage.pdf}
\caption{Example 1: the calibrated leverage function $\ell=\sigma_{\rm Dup}/\sqrt{\eta^S}$ (centred scheme, $h=0.0125$), between the $0.1\%$ and $99.9\%$ quantiles of $S_t$.}
\label{fig:leverage}
\end{figure}

\begin{figure}[htp]
\centering
\includegraphics[width=\textwidth]{figs/fig_leverage_const.pdf}
\caption{Example 2 (constant local volatility): the calibrated leverage function, as in \cref{fig:leverage}.}
\label{fig:leverage2}
\end{figure}

\begin{figure}[htp]
\centering
\includegraphics[width=\textwidth]{figs/fig_leverage_H.pdf}
\caption{Example 3: the calibrated leverage function, as in \cref{fig:leverage}.}
\label{fig:leverage3}
\end{figure}

\begin{figure}[htp]
\centering
\includegraphics[width=\textwidth]{figs/fig_leverage_V.pdf}
\caption{Example 4 (larger vol-of-vol): the calibrated leverage function, as in \cref{fig:leverage}. The local volatility is that of Example 1.}
\label{fig:leverage4}
\end{figure}

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{figs/fig_conv_app.pdf}
\caption{Errors against the mesh width $h$ for Examples 2, 3 and 4, as in \cref{fig:conv}: $E_{\rm IV}$ (left), $E_1$ (middle), and differences of the leverage functions for $h$ and $h/2$ in $L^1$ (right), for the scheme of \cref{sec:scheme} with $\theta=0$ and $\theta=0.9$ and, in Examples 3 and 4, for the modifications A and B of \cref{sec:num-mod}. The dashed and dotted lines have slopes one and two.}
\label{fig:conv-app}
\end{figure}

\begin{figure}[htp]
\centering
\includegraphics[width=\textwidth]{figs/fig_iv_app.pdf}
\caption{Differences between the implied volatilities of the chain with $h=0.05$ and of the local volatility model, on the sets $I_T$: Example 3 with (a) $\theta=0$, (b) $\theta=0.9$ and (c) the modification B; (d) Example 2; Example 4 with (e) $\theta=0.9$ and (f) the modification B.}
\label{fig:iv-app}
\end{figure}

\begin{figure}[htp]
\centering
\includegraphics[width=\textwidth]{figs/fig_fit_app.pdf}
\caption{Implied volatilities of the local volatility model (lines) and of the calibrated chain with $h=0.05$ (dots), as in \cref{fig:iv}: (a) Example 2, with $\theta=0.9$; (b) Example 4, with the modification B.}
\label{fig:fit-app}
\end{figure}

\FloatBarrier

\section{Notation}\label{app:notation}

{\small
\begin{longtable}{p{3.3cm}p{9.2cm}p{2.3cm}}
\toprule
symbol & meaning & defined in\\\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{l}{\emph{Model and data}}\\
$\sigma_{\rm Dup},\sigma_\pm$ & Dupire local volatility and its bounds & \ref{A1}\\
$\sigma$ & local volatility in the log-price, $\sigma(t,x)=\sigma_{\rm Dup}(t,e^x)$ & \S\ref{sec:change}, \ref{L1}\\
$f,f_\pm,g,g_\pm,G$ & volatility function, its bounds, $g=f^2$, $G=g_+/g_-$ & \ref{A2}\\
$b,\xi,\xi_\pm$ & factor drift, factor volatility and its bounds & \ref{A3}\\
$U,c_U,C_U,C_b$ & factor potential $\int_0^y2b/\xi^2$ and constants in \ref{A3} & \ref{A3}\\
$\rho$, $\varsigma$ & correlation, $\varsigma=\sgn\rho$ ($\varsigma=1$ if $\rho=0$) & \ref{A3}, \S\ref{sec:designs}\\
$\varrho^{\log}_0$, $\gamma^Y_\infty$; $\varrho_0,J_0$ & density of $\log S_0$, stationary law of the factor; density of $\Lambda_0X_0$ and its $\chi^2$ shift constant & \ref{B2}, \ref{B3}; \S\ref{sec:regular}\\
$S^n,Y^n,\ell^n$ & Markov chain approximation in the original variables, its leverage function & \eqref{eq:orig-chain}\\
$\eta^S$, $\ell$ & leverage denominator $\E[g(Y_t)|S_t]$, leverage function $\sigma_{\rm Dup}/\sqrt{\eta^S}$ & \cref{thm:main}\\
$X$, $\eta(t,x)$ & log-price $X=\log S$, leverage denominator $\E[g(Y_t)|X_t=x]$ & \S\ref{sec:change}, \cref{thm:log}\\
\multicolumn{3}{l}{\emph{Change of variables}}\\
$\Lambda_t$, $Z$ & Lamperti transform, $Z=\Lambda_t(X)$ & \S\ref{sec:change}\\
$a,c,C_a$ & spot drift coefficients, $|a|\le C_a|z|$ & \cref{lem:spotcoef}\\
$\Psi,\Psi'_\pm$ & factor transform $\Psi'=f/\xi$, bounds on $\Psi'$ & \eqref{eq:Psi-bounds}\\
$\ftil,\zeta$ & $\ftil=f\circ\Psi^{-1}$, transformed factor $\zeta=\Psi(Y)$ & \S\ref{sec:change}\\
$\sY,\aY,\bY$ & transformed factor volatility, diffusion, drift & \S\ref{sec:change}\\
$V,c_\star$ & factor potential and its Gaussian decay constant & \eqref{eq:V-def}, \eqref{eq:V-bounds}\\
$\cA^\eta_t$, $\cA^Z_t$, $\cA^Y$ & generators of the transformed system, of the Dupire diffusion, of the factor & \eqref{eq:A-eta}, \S\ref{sec:dupire}\\
$\tilde Z$, $\tilde q_t$, $\tilde q$ & Dupire diffusion, its law, its density & \cref{prop:dupire}\\
$x_i(t)$ & moving mesh in the log-spot, $x_i(t)=\Lambda_t^{-1}(ih)$ & \S\ref{sec:num-mesh}\\
\multicolumn{3}{l}{\emph{Lattices and coefficients}}\\
$h,\delta,c_\delta$ & spot and factor mesh, $\delta=c_\delta h$ & \S\ref{sec:parameters}\\
$N,P,\T$ & $N=\lceil h^{-2}\rceil$, period $P=2Nh$, spot torus $h\Z/P\Z$ & \S\ref{sec:parameters}\\
$N_Y,\PY,\Y$ & $N_Y=\lceil\delta^{-3/2}\rceil$, period $\PY=2N_Y\delta$, factor torus $\delta\Z/\PY\Z$ & \S\ref{sec:parameters}\\
$\chi$, $c_n,a_n$, $M$ & cut-off, cut-off coefficients, their Lipschitz constant & \cref{lem:cutoff}\\
$g_n,V_n$; $c'_\star$ & periodised factor coefficients; Gaussian decay constant of $V_n$ & \cref{lem:cutoffY}\\
$\Sst,\Delta_\Sst$ & state space $\T\times\Y$, probability vectors on it & \S\ref{sec:nonlinear}\\
\multicolumn{3}{l}{\emph{Rates}}\\
$\iota$ & sign of a move, $\iota\in\{+1,-1\}$ & \S\ref{sec:conventions}\\
$\cK,w_k,K_1$; $\cL,v_l,L_1$ & spot and factor step sets, weights, maxima & \S\ref{sec:spotrates}, \S\ref{sec:factorchain}\\
$\alpha^\iota_k,\beta^\iota,\lambda^\iota_k,\alpha^{\rm ref}_k$ & spot rates, drift rates, total linear rates, reference rates & \S\ref{sec:spotrates}\\
$\theta$; $\bar a$, $a^{\rm c},a^{\rm u}$ & centring parameter; cap, centred and upwind parts of the drift $a_n$ & \eqref{eq:abar}, \eqref{eq:abar-corr}\\
$\alpha_*,\alpha^\circ_*$ & minimal unit spot rate, and its part not used by joint moves & \S\ref{sec:spotrates}, \eqref{eq:alpha-circ}\\
$\gbar$ & stationary law of $\LL^Y$, $\gbar\propto e^{V_n}$ on $\Y$ & \cref{lem:factor}\\
$u^\iota_l,\bar u_l$ & factor rates, reference factor rates & \S\ref{sec:factorchain}\\
$b^{Y,n},a^{Y,n}$ & discrete factor drift and diffusion & \S\ref{sec:factorchain}\\
$\cR_\zeta$ & factor rate profile & \cref{lem:factor}\\
$\fj_{lk},\cJ_{lk}$ & joint-rate functions of the stencil, $\cJ_{lk}=\fj_{lk}/(h\delta)$ & \cref{def:design}\\
$\omega^\iota_k,\omega_{lk},\bomega$; $\bpi$ & spot positivity ratios and bound; factor positivity bound & \cref{def:design}\\
$C_\cJ,C'_\cJ$ & bounds on $\cJ_{lk}$ & \eqref{eq:J-bounds}\\
$\pi_\circ,w_\circ,\varkappa_0,\hat\varkappa,L_0,K_0$ & parameters of the wide stencil & \cref{lem:designs}\\
$S_\cK,S_\cL,\Omega,\tri$ & harmonic sums, constant of the wide stencil, hat function & \cref{lem:designs}\\
$\Gamma_{lk}$ & joint rates $\cJ_{lk}(\eta)g_n$ & \S\ref{sec:corrchain}\\
\multicolumn{3}{l}{\emph{Chains and laws}}\\
$\LL^n_t[p]$, $\LL^Z_t$, $\LL^Y$, $\hat\LL$ & nonlinear generator, linear spot chain, factor chain, product & \S\ref{sec:nonlinear}\\
$p,q,\gamma_z,\pi_t$ & joint law, spot marginal, conditional law of the factor, factor marginal & \S\ref{sec:nonlinear}\\
$\eta_p(z),\eta(z),s$ & discrete conditional expectation of $g_n$ computed from $p$, $s=g_n/\eta$ & \S\ref{sec:nonlinear}\\
(T1)--(T3) & structural properties of the rates: regularity, positivity, totals & \S\ref{sec:nonlinear}\\
$\bX^n=(\bar Z^n,\bar\zeta^n)$, $\zeta^n$, $\bar Z^{\circ,n}$ & lifted nonlinear chain, $\zeta^n=\bar\zeta^n\bmod\PY$, lifted linear spot chain & \S\ref{sec:lift}\\
$D^Z,\Sigma^Z$ & spot drift and second-moment rate & \cref{lem:lift}\\
$\varrho^n,\hat\varrho^n,\bar\varrho^n$ & lattice density $q^n/h$, its piecewise linear and constant interpolations & \eqref{eq:interpolants}\\
$d_{BL}$ & bounded-Lipschitz metric & \cref{prop:dupire}\\
$\bar\eta^n$ & piecewise constant interpolation of $\eta^n$ & \S\ref{sec:lift}\\
$\partial^\pm_h,\partial^0_h$; $\nabla_h$ & forward, backward and centred difference quotients; difference in the spot variable & \S\ref{sec:spotrates}; \cref{lem:compact}\\
\multicolumn{3}{l}{\emph{Entropy}}\\
$\cI^{(k),\iota},\bI$; $C_\bI$ & lattice Fisher informations; constant in their bound & \S\ref{sec:dupire}; \cref{lem:riccati}\\
$\chi^2(\mu|\nu)$ & $\chi^2$-distance $\sum(\mu-\nu)^2/\nu$ & \S\ref{sec:dupire}\\
$\Upsilon,\upsilon$ & $\chi^2$-distance to the shift, density ratio & \cref{lem:riccati}\\
$\mu,r,\cH$ & reference measure $q\otimes\gbar$, ratio $p/\mu$, relative entropy & \S\ref{sec:entropy}\\
$\Phi,\psi$ & $\Phi(x,y)=x\log(x/y)-x+y$, $\psi(u)=e^u-1-u$ & \S\ref{sec:entropy}\\
$e,\alpha_e,\beta_e,d_e$; $\nu_z$ & spot edge, its rates, log-ratio of $\eta$; size-biased conditional law & \S\ref{sec:entropy}\\
$\alpha^\circ_e,\mathfrak s_e$; $\omega_e$ & rate and shift of the pure spot move along $e$; share of joint moves & \eqref{eq:shift}, \eqref{eq:shift-corr}\\
$\nu^e_z,\nu^e_{z'},\tilde d_e$ & tilted conditional laws and tilted log-ratio & \eqref{eq:tilted}\\
$D_{KL},D_\beta,D_Y$; $D^{\rm red}_Y$ & dissipations; reduced factor dissipation & \S\ref{sec:entropy}; \S\ref{sec:corr}\\
$\mathsf R_\beta$; $\mathsf E$ & drift remainder; energy of the leverage denominator & \eqref{eq:Rbeta}; \eqref{eq:energy}\\
$\mathrm{dfc},\mathrm{jnt},\Lin$ & deficit, joint and linear correlation terms & \S\ref{sec:corr}\\
$C_G$ & Pinsker constant $(G-1)/((1-\theta)\sqrt2)$ & \cref{lem:edge}\\
$\fb_l$ & backward factor difference, a lattice version of $2\bY$ & \cref{lem:xlin}\\
$\fr_z,\bar\fr_z,e_z,\cU_z,\cU'_z$ & quantities in the joint-convexity estimate & \cref{lem:jc}\\
$\MI$ & mutual information & \cref{rem:weakfactor}\\
$D_{Y,z},A_z$ & factor dissipation of the conditional law $\gamma_z$, quantity in the coercivity estimate & \cref{lem:coercive}\\
$\gbar_\infty$ & stationary law of $\cA^Y$, with density $e^V/\int e^V$ & \S\ref{sec:regular}\\
$\Theta_Z,\Theta_Y,\hat\gamma_n$ & rounding maps to $\T$ and $\Y$, image of $\gbar_\infty$ under $\Theta_Y$ & \cref{prop:regular}\\
\multicolumn{3}{l}{\emph{Parameters of estimates}}\\
$\varepsilon$ & parameter in Young's inequality & \S\ref{sec:entropy}\\
$\epsilon,\phi^z_\epsilon$ & mollifier width and mollifier & \cref{prop:dupire}\\
$t_0,R,\cD,c_\cD$ & time and space cut-offs, compact set, lower density bound & \S\ref{sec:compact}\\
\end{longtable}
}

\end{document}